\newif\ifsubmit 

\newif\ifeprint
\newif\ifconference
\newif\ifproceedings

\submitfalse 

\eprinttrue

\conferencefalse

\proceedingsfalse

\ifproceedings
\documentclass[runningheads]{llncs}
\fi
 
\ifconference
\documentclass{llncs}
\fi

\ifeprint
\documentclass[11pt]{article} 
\fi

\usepackage[utf8]{inputenc}

\ifproceedings
\usepackage[T1]{fontenc}
\fi

\ifeprint
\usepackage[pdftex,left=1in,top=1in,bottom=1in,right=1in]{geometry}
\usepackage{amsthm}
\fi

\usepackage{amsmath,amssymb,dsfont,mathrsfs}

\usepackage{braket}
\usepackage{physics}
\usepackage{mathtools}

\usepackage{xcolor}
\usepackage[framemethod=tikz]{mdframed}
\usepackage{graphicx}
\usepackage{caption}
\usepackage{bm}

\usepackage{verbatim} 
\usepackage{enumitem}

\usepackage[colorlinks=true,citecolor=blue,linkcolor=blue]{hyperref}
\usepackage[nameinlink, noabbrev, capitalize]{cleveref}

\hypersetup{
    colorlinks,
    linkcolor={red!50!black},
    citecolor={blue!50!black},
    urlcolor={blue!80!black}
}

\ifeprint
\usepackage{tocloft}

\fi

\definecolor{darkgreen}{rgb}{0,0.5,0}
\definecolor{darkblue}{rgb}{0,0,0.6}

\allowdisplaybreaks

\usepackage{tabularx}

\DeclareMathAlphabet{\mathpzc}{OT1}{pzc}{m}{it}

\newcommand{\varr}[1]{\mathrm{{#1}}} 
\newcommand{\algo}[1]{\mathsf{#1}} 

\newcommand{\samp}{\leftarrow} 
\newcommand{\eps}{\varepsilon}

\newcommand{\F}{\mathds{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathds{E}}

\newcommand{\zo}{\{0,1\}}
\newcommand{\poly}{\mathsf{poly}}

\newcommand{\herm}{\dagger} 

\newcommand{\io}{i\mathcal{O}}

\newcommand{\pk}{\varr{pk}}
\newcommand{\sk}{\varr{sk}}

\newcommand{\ct}{\varr{ct}}

\newcommand{\enc}{\algo{Enc}}
\newcommand{\dec}{\algo{Dec}}
\newcommand{\setup}{\algo{Setup}}
\newcommand{\ver}{\algo{Ver}}

\newcommand{\gen}{\algo{Gen}}

\ifeprint
\newtheorem{theorem}{Theorem}
 
 \newtheorem{claim}{Claim}
 \newtheorem{lemma}{Lemma}
 
 \newtheorem{corollary}{Corollary}
 
 \newtheorem{definition}{Definition}

\fi

\ifeprint
  \hypersetup{bookmarksdepth=2}
\fi

\newcommand{\SampBQP}{\mathsf{SampBQP}}
\newcommand{\SD}{\mathsf{SD}}
\newcommand{\LWE}{\mathsf{LWE}}
\newcommand{\CCZ}{\mathsf{CCZ}}
\providecommand{\pass}{\mathsf{pass}}        
\providecommand{\ind}{\mathds{1}}            
\providecommand{\spec}{\mathsf{spec}}        
\providecommand{\desc}{\mathsf{desc}}        
\providecommand{\Resample}{\mathsf{Resample}}
\providecommand{\Sim}{\mathsf{Sim}}
\providecommand{\tape}{\mathsf{tape}}

\crefname{experiment}{Experiment}{Experiments}
\crefname{construction}{Construction}{Constructions}
\Crefname{experiment}{Experiment}{Experiments}
\Crefname{construction}{Construction}{Constructions}
\newenvironment{numberedbox}[5]{%
  \begin{mdframed}[linewidth=.6pt,nobreak=true,innerleftmargin=9pt,
    innerrightmargin=9pt,innertopmargin=7pt,innerbottommargin=7pt]
  \normalfont\refstepcounter{#1}\label{#4}%
  \noindent\textbf{#2~\csname the#1\endcsname. #3}\hfill $#5$\par
  \smallskip\hrule\smallskip
}{\end{mdframed}}
\newenvironment{experimentbox}[3]{%
  \begin{numberedbox}{experiment}{Experiment}{#1}{#2}{#3}%
}{\end{numberedbox}}
\newenvironment{constructionbox}[3]{%
  \begin{numberedbox}{construction}{Construction}{#1}{#2}{#3}%
}{\end{numberedbox}}

\newcommand{\kw}[1]{\textbf{#1}}

\newenvironment{continuationbox}[3]{%
  \begin{mdframed}[linewidth=.6pt,nobreak=true,innerleftmargin=9pt,
    innerrightmargin=9pt,innertopmargin=7pt,innerbottommargin=7pt]
  \normalfont\noindent\textbf{Construction~\ref{#1} (continued). #2}\hfill $#3$\par
  \smallskip\hrule\smallskip
}{\end{mdframed}}

\newenvironment{routinebox}[2]{%
  \begin{mdframed}[linewidth=.6pt,nobreak=true,innerleftmargin=9pt,
    innerrightmargin=9pt,innertopmargin=7pt,innerbottommargin=7pt]
  \normalfont\noindent\textbf{#1}\hfill $#2$\par
  \smallskip\hrule\smallskip
}{\end{mdframed}}

\newtheorem*{informallemma}{Lemma}
\newtheorem*{informaltheorem}{Theorem}

\crefname{claim}{Claim}{Claims}
\Crefname{claim}{Claim}{Claims}

\newenvironment{boxsteps}{%
  \begin{enumerate}[label=\arabic*.,ref=\arabic*,leftmargin=1.7em,itemsep=1.5pt,topsep=2pt,parsep=0pt]%
}{\end{enumerate}}
\newenvironment{boxsubsteps}{%
  \begin{enumerate}[label=(\alph*),ref=(\alph*),leftmargin=1.9em,itemsep=1pt,topsep=1pt,parsep=0pt]%
}{\end{enumerate}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\prv}{\cP^{*}}                    
\newcommand{\regD}{\mathsf{D}}                
\newcommand{\regR}{\mathsf{R}}                
\newcommand{\tp}{\top}                        
\newcommand{\Tout}{\cT_{\mathrm{out}}}        
\newcommand{\Dt}{\widetilde{\cD}}             

\newcommand{\OSP}{\mathsf{OSP}}
\newcommand{\algQuery}{\mathsf{Query}}
\newcommand{\algRespond}{\mathsf{Respond}}
\newcommand{\algDecode}{\mathsf{Decode}}
\newcommand{\GenQ}{\mathsf{GenQ}}
\newcommand{\Prove}{\mathsf{Prove}}
\newcommand{\LossyGen}{\mathsf{LossyGen}}
\newcommand{\ek}{\varr{ek}}
\newcommand{\dk}{\varr{dk}}

\newcommand{\alsec}{\alpha_{\mathrm{sec}}}
\newcommand{\epscorr}{\eps_{\mathrm{corr}}}
\newcommand{\epsosp}{\eps_{\mathrm{osp}}}
\newcommand{\epssamp}{\eps_{\mathrm{samp}}}
\newcommand{\epsav}{\eps_{\mathrm{av}}}
\newcommand{\epshon}{\eps_{\mathrm{hon}}}
\newcommand{\qosp}{q_{\mathrm{osp}}}
\newcommand{\kosp}{k_{\mathrm{osp}}}
\newcommand{\rosp}{r_{\mathrm{osp}}}
\newcommand{\aosp}{a_{\mathrm{osp}}}
\newcommand{\rhoosp}{\rho_{\mathrm{osp}}}
\newcommand{\sosp}{s_{\mathrm{osp}}}
\newcommand{\tosp}{t_{\mathrm{osp}}}
\newcommand{\senc}{s_{\mathrm{enc}}}
\newcommand{\predsz}{p_{\mathrm{red}}}
\newcommand{\pprf}{p_{\mathrm{prf}}}
\newcommand{\nin}{n_{\mathrm{in}}}
\newcommand{\nout}{n_{\mathrm{out}}}
\newcommand{\wprf}[1]{w^{\mathrm{prf}}_{#1}}
\newcommand{\blab}{b_{\mathrm{lab}}}
\newcommand{\thash}{t_{\mathrm{hash}}}
\newcommand{\jhash}{j_{\mathrm{hash}}}
\newcommand{\Xseed}{X_{\mathrm{seed}}}
\newcommand{\stot}{s_{\mathrm{tot}}}

\newcommand{\kdec}{k_{\mathrm{dec}}}
\newcommand{\rans}{r_{\mathrm{ans}}}
\newcommand{\ccal}{c_{\mathrm{cal}}}
\newcommand{\Ical}{I_{\mathrm{cal}}}
\newcommand{\Ncub}{N_{\mathrm{cub}}}
\newcommand{\Scub}{S_{\mathrm{cub}}}
\newcommand{\Lcub}{L_{\mathrm{cub}}}
\newcommand{\Bcub}{B_{\mathrm{cub}}}
\newcommand{\Ccub}{C_{\mathrm{cub}}}
\newcommand{\tcub}{t_{\mathrm{cub}}}
\newcommand{\bcub}{b_{\mathrm{cub}}}
\newcommand{\ocub}{o_{\mathrm{cub}}}
\newcommand{\hcub}{h_{\mathrm{cub}}}
\newcommand{\Acub}[1]{A^{\mathrm{cub}}_{#1}}
\newcommand{\daux}{d_{\mathrm{aux}}}
\newcommand{\chigate}{\chi_{\mathrm{gate}}}
\newcommand{\bsnd}{b_{\mathrm{snd}}}
\newcommand{\brcv}{b_{\mathrm{rcv}}}
\newcommand{\Piplus}{\Pi_{+}}

\newcommand{\zpr}{z_{\mathrm{pr}}}
\newcommand{\xpr}{x_{\mathrm{pr}}}
\newcommand{\lseq}{\ell_{\mathrm{seq}}}
\newcommand{\bidx}{b_{\mathrm{idx}}}
\newcommand{\Amax}{A_{\max}}
\newcommand{\Rmax}{R_{\max}}
\newcommand{\Daddr}{D_{\mathrm{addr}}}
\newcommand{\pbasis}{p_{\mathrm{basis}}}
\newcommand{\din}[1]{d^{\mathrm{in}}_{#1}}
\newcommand{\Daff}[1]{D^{\mathrm{aff}}_{#1}}
\newcommand{\vaff}[1]{v^{\mathrm{aff}}_{#1}}
\newcommand{\Spr}[1]{S^{\mathrm{pr}}_{#1}}

\newcommand{\lpriv}{\lambda_{\mathrm{priv}}}
\newcommand{\dN}{d_N}
\newcommand{\pcc}{p_{\mathrm{cc}}}
\newcommand{\Scc}{S_{\mathrm{cc}}}
\newcommand{\baux}{b_{\mathrm{aux}}}
\newcommand{\hinit}{h_{\mathrm{init}}}
\newcommand{\rX}{r_X}
\newcommand{\rZ}{r_Z}
\newcommand{\qsym}{q_{\mathrm{sym}}}
\newcommand{\Rcap}{R_{\mathrm{cap}}}
\newcommand{\rsign}{r_{\mathrm{sign}}}
\newcommand{\ssign}{s_{\mathrm{sign}}}
\newcommand{\Ymat}{Y_{\mathrm{mat}}}
\newcommand{\bunif}{\beta_{\mathrm{unif}}}
\newcommand{\rgate}{r_{\mathrm{gate}}}
\newcommand{\drot}{d_{\mathrm{rot}}}
\newcommand{\sunif}{s_{\mathrm{unif}}}
\newcommand{\dcomp}{\delta_{\mathrm{comp}}}
\newcommand{\sgate}{s_{\mathrm{gate}}}
\newcommand{\bP}{\mathbf{P}}                  

\newcommand{\mlwe}{m_{\mathrm{lwe}}}
\newcommand{\Alwe}{A_{\mathrm{lwe}}}
\newcommand{\slwe}{s_{\mathrm{lwe}}}
\newcommand{\elwe}{e_{\mathrm{lwe}}}
\newcommand{\vlwe}[1]{v^{\mathrm{lwe}}_{#1}}
\newcommand{\Nkey}{N_{\mathrm{key}}}
\newcommand{\Bkey}{B_{\mathrm{key}}}
\newcommand{\Rkey}{R_{\mathrm{key}}}
\newcommand{\renc}{r_{\mathrm{enc}}}
\newcommand{\act}{a_{\mathrm{ct}}}
\newcommand{\tct}{t_{\mathrm{ct}}}
\newcommand{\Uhash}{U_{\mathrm{hash}}}
\newcommand{\vhash}{v_{\mathrm{hash}}}
\newcommand{\dcol}{d_{\mathrm{col}}}
\newcommand{\chihat}{\widehat{\chi}}

\title{Non-Interactive Classical Verification of Quantum Sampling with Negligible Statistical Error}
\author{Alper Cakan\thanks{Carnegie Mellon University. \texttt{alpercakan98@gmail.com}}}
\date{}

\begin{document}
\maketitle

\ifproceedings
\section{Introduction}\label{sec:1}
Suppose that a classical party wants a sample from the output distribution of a quantum circuit. It has no quantum computer, and so the sample must be generated by an untrusted quantum device. The classical party would like to check, with classical means only, that the string it receives is indeed distributed as the circuit prescribes.

For decision problems, this task is well understood. Mahadev~\cite{Mah18} gave a four-message protocol, secure under the learning with errors ($\LWE$) assumption, in which a classical verifier checks the outcome of any efficient quantum computation. Sampling is different, because there is no single right answer. In particular, it is not enough to recognize the support of the distribution. For instance, if the circuit outputs a fair coin, then a prover that always answers heads returns a possible output every time, and yet its output is far from a sample.

Chung, Lee, Lin and Wu~\cite{CLLW22} gave the first verification protocol for Aaronson's class $\SampBQP$~\cite{Aar14}. Their four-message protocol assumes $\LWE$. Replacing an accepted output by a fresh sample changes the acceptance probability of any efficient test by at most an inverse polynomial. The concurrent and independent works of Chung, Cojocaru, Lee, Lin and Malavolta~\cite{CCLLM26} and of Kalai, Khurana and Raizes~\cite{KKR26} achieved negligible computational soundness error for a prescribed sampler. Their interactive protocols rely on quantum-secure trapdoor claw-free functions and the quantum hardness of $\LWE$, respectively.

\paragraph{The Non-Interactive Setting.} In this work, we consider non-interactive verification in the plain model. The verifier produces a public key $\pk$ and a secret key $\sk$ by itself, with no trusted setup, as soon as a polynomial bound on the size of the circuits is known. The prover sees $\pk$, chooses a circuit $C$ within the bound, and sends $(C, \pi)$ for a classical proof $\pi$. The verifier uses $\sk$ and either rejects or returns a string $o$. Throughout, there is one proof per public key.

\paragraph{Adaptive Soundness.} Since the prover chooses the circuit after it sees the key, we compare two experiments for an arbitrary efficient quantum prover.
\begin{itemize}
    \item The first experiment records the joint distribution of the circuit, the verdict and the output of the verifier.
    \item The second experiment has the same circuit and verdict. However, if the verifier accepts, its output is replaced by a fresh independent sample from the output distribution of $C$. On rejection, both experiments give the same rejection symbol.
\end{itemize}
We say that the protocol has \emph{statistical error} at most $\eps$ if the statistical distance between the two joint distributions is at most $\eps$, for each prover of the allowed kind. Consequently, $\eps$ bounds the change in the probability of every event, also of events that have no efficient test.

\paragraph{The Earlier Non-Interactive Protocol.} An earlier non-interactive protocol for sampling in the plain model is due to Cakan~\cite{Cakan}. Its guarantee is statistical, with an adjustable parameter $\delta$. For a fixed circuit that is accepted with probability $a > 0$, the distance of the accepted sample from the target is at most $\delta + 2^{-\lambda}/a$, and the term $\delta$ remains even if $a = 1$. The cost of that protocol is polynomial in $1/\delta$, for two reasons. First, other copies of a computation history are tested, and the conclusion is transferred to the copy that gives the sample. Second, the history is lengthened so that a random reading of the clock is likely to show a finished computation. The number of copies and the length of the history both grow with the accuracy. Hence, a negligible error would need a superpolynomial cost. Thus, we ask the following question.

\begin{center}
\emph{Can quantum sampling be verified non-interactively in the plain model,\\ with negligible statistical error?}
\end{center}

\paragraph{Private Computations.} Our second motivation is a setting in which the verifier offers a collection of computations, the prover selects one of them by an index, and the computations themselves stay private. For example, the index could choose the inputs to a sampling circuit that contains secret data. In this setting, the prover specifies an index without knowing the circuit that it selects.

\subsection{Our Results}\label{sec:1-1}
In this work, we answer the question above affirmatively, and we extend our protocol to private computations.

\paragraph{The Primitives.} Our results are stated from three primitives, whose precise requirements are given in \cref{sec:3}.
\begin{itemize}
    \item \emph{Two-round oblivious state preparation} ($\OSP$), introduced by Bartusek and Khurana~\cite{BK25}, lets a classical sender make a quantum receiver prepare a qubit while the choice of its basis stays hidden.
    \item \emph{Short lossy encryption} is an encryption scheme with a second way of generating keys. Under such a key, a ciphertext, even a short one, carries statistically little information about the plaintext.
    \item \emph{Indistinguishability obfuscation} ($\io$) is for classical circuits, and it preserves their functionality exactly.
\end{itemize}
We need these primitives because, in our protocol, later measurements depend on earlier outcomes. We need subexponential security because our reductions add up distinguishing advantages over exponentially many outcomes.

\begin{theorem}[Informal, \cref{thm:5}]\label{thm:1}
Assume the existence of subexponentially secure two-round oblivious state preparation, short lossy encryption and indistinguishability obfuscation. Then there is a non-interactive classical verification protocol for $\SampBQP$ in the plain model that satisfies adaptive soundness with negligible statistical error.
\end{theorem}

In more detail, the statistical error of our protocol is at most $2^{-\lambda}$. For a fixed circuit that is accepted with probability $a$, the conditional error is at most $2^{-\lambda}/a$, with no term $\delta$. The factor $1/a$ appears because the joint distribution weighs the accepted executions by their true probability (\cref{sec:4-1}), and the bound can be vacuous when $a$ is very small.

For the honest prover, our protocol satisfies \emph{simultaneous completeness}. That is, with overwhelming probability over the setup, one key pair is good for every circuit within the bound. For such a key pair, the honest proof is accepted with overwhelming probability, and given acceptance, the sample is negligibly close to the distribution of the circuit. We note that the error of approximating a desired distribution by a circuit is a separate matter, which we discuss in \cref{sec:5-2}.

\paragraph{The Private Setting.} The private computation of the verifier is an efficient classical circuit $D$ that maps a valid index $u$ to a sampling circuit $D(u)$. The size bounds, the set of valid indices and the common output length are public. The statistical guarantee is as before, where the index $u$ replaces the circuit and the fresh sample is drawn from $D(u)$.

For privacy, note that the sample itself can leak information about $D$, for instance when the output bits of two candidate computations always differ. Thus, we consider the \emph{view} of the prover, which consists of the public key, the message that it sent and the qubits that it retained. A simulator receives the public parameters and access to the prover, and it produces a view and a verdict. On acceptance, a challenger takes the index $u$ from the message and adds an independent sample from $D(u)$. The distinguisher is an efficient quantum test that sees the verdict and the sample before it measures the retained qubits. We require that its advantage is negligible.

\begin{theorem}[Informal, \cref{thm:10}]\label{thm:2}
Under the assumptions of \cref{thm:1}, quantum sampling has a non-interactive, classically verifiable protocol in the plain model that satisfies adaptive soundness with negligible statistical error and in which the computation of the verifier is computationally private.
\end{theorem}

The statistical error and the distinguishing advantage in \cref{thm:2} are both at most $2^{-\lambda}$. We note that Cakan~\cite{Cakan} simulates an honest proof given the randomness of the setup. Here, in contrast, the view of a possibly dishonest prover is simulated without knowing the computation.

\paragraph{Instantiation.} Our primitives other than obfuscation follow from a single lattice assumption.

\begin{corollary}[Informal, \cref{cor:3,cor:9}]\label{cor:1}
Assume the subexponential hardness of $\LWE$ with a polynomial modulus and the existence of subexponentially secure indistinguishability obfuscation. Then both protocols above exist.
\end{corollary}

Indeed, the same $\LWE$ assumption gives two-round $\OSP$, by the work of Cakan~\cite{Cakan}, and short lossy encryption, as we show in \cref{sec:3-4,sec:A}.

\paragraph{Technical Contributions.} Our protocols rest on two new tools.
\begin{itemize}
    \item The first is a hidden joint measurement of commuting symmetric real Pauli observables, which hides which observables were chosen (\cref{sec:7}).
    \item The second is a way for the prover to carry out a whole sequence of measurements, each of which depends on earlier outcomes, with a single message. The instructions and the decoded outcomes stay secret with the verifier (\cref{sec:9}).
\end{itemize}
Together, they ensure that the register that is checked is the register that gives the sample.

\subsection{Organization}\label{sec:1-2}
In \cref{sec:2}, we give a technical overview of the paper, which ends with a discussion of related work. In \cref{sec:3}, we give the preliminaries and state our assumptions. The rest of the paper has four parts and an appendix.
\begin{itemize}
    \item In Part I, we define the verification of quantum sampling (\cref{sec:4}), and we give our protocol and state our main theorem (\cref{sec:5}).
    \item In Part II, we recall hidden cubic phase measurements (\cref{sec:6}), and we build joint Pauli measurements from them (\cref{sec:7}).
    \item In Part III, we define the adaptive measurement problem (\cref{sec:8}), give our construction (\cref{sec:9}) and prove its security (\cref{sec:10}).
    \item In Part IV, we analyze the honest prover (\cref{sec:11}), compare two computations (\cref{sec:12}) and prove privacy (\cref{sec:13}).
    \item In \cref{sec:A}, we construct short lossy encryption from $\LWE$.
\end{itemize}

\paragraph{Use of AI.} The results of this work were obtained with the help of interaction with ChatGPT 6.2 and 6.3 Astra over a long period of time. ChatGPT and Claude were also used for drafting the text.

\section{Technical Overview}\label{sec:2}
In this section, we give an overview of our techniques, and at the end of the section, we discuss related work. Formal definitions, constructions and proofs can be found in the relevant sections (see \cref{sec:1-2} for the organization).

\paragraph{The Goal.} The prover chooses a circuit after it sees the public key. We want to keep the circuit and the verdict while we swap an accepted output for a fresh sample, at the cost of only a negligible statistical distance. As a running example, consider the circuit that applies a Hadamard gate to $\ket{0}$ and measures, so that the output should be a fair bit. A prover that always answers $0$ gives a possible answer each time. Moreover, even a prover that holds the right state could look at the outcome before it chooses its proof. Hence, the check on the single message must be tied to the very measurement that gives the sample.

\paragraph{Organization of the Overview.} In \cref{sec:2-1}, we explain how a qubit that is stored by the prover can be checked. In \cref{sec:2-2}, we teleport a whole computation through such checks. In \cref{sec:2-3,sec:2-4}, we explain how a classical verifier makes the prover perform the required measurements, first a single one and then an adaptive sequence. We put the pieces together in \cref{sec:2-5}, we discuss privacy in \cref{sec:2-6}, and we review related work in \cref{sec:2-7}.

\subsection{Checking One Qubit}\label{sec:2-1}
We start with a simpler problem, in which the verifier is quantum but has no memory of its own.

\paragraph{The Storage Problem.} Suppose that the verifier holds the output qubit of the computation in a state $\ket{\psi}$, which it wants to measure later, and that it must store this qubit with the prover in the meantime. We may assume that $\ket{\psi}$ is real, because real gates are enough. Indeed, one extra qubit can carry the real and the imaginary parts of all amplitudes, and the output distribution on the original wires is unchanged. With a trusted memory, the verifier would measure and obtain $v$ with probability $|\braket{v}{\psi}|^2$.

\paragraph{A First Attempt.} The verifier appends $t \geq 1$ qubits in the state $\ket{0}$ before it hands the register over. When it gets the register back, it measures the first qubit to obtain $v$ and the rest to obtain $w$, and it keeps $v$ only if $w = 0^t$. We call this test the \emph{zero check}. Of course, this does not work as it is, since the prover can replace the first qubit by $\ket{0}$ and leave the rest untouched.

\paragraph{Hiding the Check.} The problem is that the prover knows which qubits are checked. Recall that the real Paulis are the tensor products of $I$, $X$, $Z$ and $XZ$ up to sign, and that the real Cliffords are the orthogonal matrices that permute the signed real Paulis under conjugation. Following the idea of Clifford authentication~\cite{ABE10}, the verifier samples a uniformly random secret real Clifford $G$ on $N = 1 + t$ qubits. It applies $G$ before it hands the register over, and it undoes $G$ afterwards.

\paragraph{The Prover as a Linear Map.} Since all our states and measurements are real, only the real part of the action of the prover matters. Thus, we model the prover as a real linear map $\cA$ on matrices. On average over $G$, the verifier sees the averaged map
\begin{equation*}
    \overline{\cA}(\rho) = \E_G\left[ G^\tp\, \cA\left( G \rho\, G^\tp \right) G \right].
\end{equation*}

\begin{informallemma}[Informal, \cref{lem:6}, see also~\cite{HFGW18}]
For every real linear map $\cA$, the averaged map $\overline{\cA}$ acts as one scalar on the identity and as a second scalar on all traceless real symmetric matrices.
\end{informallemma}

The reason is that conjugation by a real Clifford fixes the identity and is transitive, up to sign, on the non-identity symmetric real Paulis.

\paragraph{Ideal Plus Uniform.} We apply the lemma to the state $\ket{\psi}\ket{0^t}$, whose projector we split into $I/2^N$ and a traceless part. It follows that the readout $(v, w)$ has probability
\begin{equation*}
    p(v, w) = \alpha\, |\braket{v}{\psi}|^2 \cdot \ind[w = 0^t] + \bunif \cdot 2^{-N}
\end{equation*}
for two real numbers $\alpha$ and $\bunif$. That is, whatever the prover does, the readout is a combination of the ideal law and the uniform law. Later, we apply this to signed combinations of maps, for which $\alpha$ and $\bunif$ need not be probabilities. For this reason, we bound $\bunif$ only through observed probabilities.

\paragraph{Bounding the Uniform Term by Rejection.} For $w \neq 0^t$, the ideal term is $0$. So the verifier rejects with probability $(1 - 2^{-t})\,\bunif$, which is at most $1$. On the other hand, the uniform term contributes only $2^{-t}\,\bunif$ to acceptance. Now, replacing an accepted bit by a fresh measurement of $\ket{\psi}$ keeps the ideal term. Thus, the statistical distance changes by at most the accepted uniform mass, which is at most $1/(2^t - 1)$. We stress that this is a statement about the joint distribution of the verdict and the bit, on average over the secret $G$.

\paragraph{Towards a Classical Verifier.} A classical verifier can neither apply $G$ nor measure. Asking the prover to decode and measure fails, since the prover would have to be told how to decode. What we need is that the prover performs the readout while its basis stays secret. Our starting point is that a measurement on one half of a maximally entangled pair leaves an encoded state on the other half. Moreover, the decoding can be absorbed into the next teleportation measurement, where the Bell parities tell the verifier the correction. This leads to the following three steps.
\begin{enumerate}
    \item We express the computation, including the encoding and the readout, as a sequence of measurements on maximally entangled pairs (\cref{sec:2-2}).
    \item We let a classical verifier make the prover perform one such measurement without revealing it (\cref{sec:2-3}).
    \item We let the prover perform the whole sequence, in which later measurements depend on earlier outcomes, with a single message (\cref{sec:2-4}).
\end{enumerate}

\subsection{Teleporting the Computation}\label{sec:2-2}
We now explain how a computation on encoded data is carried out by measurements alone.

\paragraph{One Pair.} Let $N$ be the number of data and check qubits, and consider two registers $B$ and $A$ in the state $\ket{\Phi} = 2^{-N/2}\sum_w \ket{w}_B\ket{w}_A$. Measuring $B$ in the basis $\{G\ket{h}\}_h$ leaves $A$ in the state $G\ket{h}$, which is the encoding of $\ket{0^N}$ by the Clifford $G X^h$. We call the Clifford that relates the actual state of the second half to the intended state the \emph{frame}. Thus, the basis and the outcome determine the frame.

\paragraph{The Next Pair.} Suppose that $A$ holds $F\ket{\psi}$ for a frame $F$, and that we want to apply a real Clifford gate $U$. We take a fresh pair $(B', A')$. We undo $F$ on $A$, apply $U$ and then a fresh secret real Clifford $G'$, and perform a Bell measurement on the corresponding qubits of $A$ and $B'$. For each pair of qubits, this measures $Z \otimes Z$ and $X \otimes X$ with signs $(-1)^r$ and $(-1)^s$, which calls for the correction $X^r Z^s$ up to a global sign. With $P$ the tensor product of these corrections, $A'$ holds $P G' U \ket{\psi}$. Hence, the next frame is $P G'$.

\paragraph{Toffoli Gates.} We use the universal gate set of Hadamard and Toffoli gates~\cite{Shi03}. A Toffoli gate is a $\CCZ$ gate conjugated by a Hadamard gate on the target, where $\CCZ\ket{x} = (-1)^{p(x)}\ket{x}$ with $p(x) = x_1 x_2 x_3$. The difficulty is that conjugating a Pauli by $\CCZ$ need not give a Pauli. For instance, $X$ on the first qubit picks up a controlled phase. To overcome this, we use three auxiliary qubits in the state $\CCZ\ket{+}^{\otimes 3}$, which will be prepared inside the hidden measurement. After the frame is undone, the three data bits are added modulo $2$ into the auxiliary register, which is then measured in the standard basis. The outcome $b$ is uniform, and it leaves on $\ket{x}$ the sign
\begin{equation*}
    (-1)^{p(x + b)} = (-1)^{p(x)} \cdot (-1)^{p(x + b) + p(x)}.
\end{equation*}
The first factor is the gate. The second has degree at most $2$ in $x$, and so it is a real Clifford $S$. We apply $G'$ and perform the Bell measurement at once, and we leave $S$ to the next instruction, so that the new frame is $P G' S$. Importantly, the Bell measurement does not depend on $b$.

\paragraph{Each Step Is One Joint Pauli Measurement.} Everything between the auxiliary preparation and the measurements is a real Clifford. Hence, conjugating the measured observables back through it gives one joint measurement of commuting real Paulis per step, and likewise for the final readout.

\begin{informallemma}[Informal, \cref{claim:frame}]
Suppose that the pairs are independent maximally entangled states and that the measurements are performed ideally as prescribed. Then, after every step, the second half of the new pair holds the intended state of the computation in the frame that is fixed by the earlier outcomes, and the unused pairs are independent and still in their initial state.
\end{informallemma}

It remains to have the prover perform these measurements without learning the observables.

\subsection{Joint Pauli Measurements}\label{sec:2-3}
We now describe how a classical verifier makes the prover perform one joint measurement of commuting real Paulis. We fix public bounds on the number of auxiliary qubits, observables and data qubits. Here, \emph{hiding} means that an efficient prover cannot tell apart the public queries for two choices within the bounds.

\paragraph{Two Parities from One Phase.} Consider the Bell measurement on two qubits with labels $\iota_1, \iota_2$. Measuring both qubits in the standard basis gives the sign of $Z \otimes Z$ but destroys $X \otimes X$. Indeed, the states $(\ket{00} \pm \ket{11})/\sqrt{2}$ have equal standard-basis statistics and opposite signs of $X \otimes X$. Instead, we append a qubit $\ket{+}$ with label $z$, apply the phase $(-1)^{z(\iota_1 + \iota_2)}$, and measure all three qubits in the Hadamard basis.
\begin{itemize}
    \item The third outcome gives $\iota_1 + \iota_2$, that is, the sign of $Z \otimes Z$.
    \item The parity of the first two outcomes gives $X \otimes X$, since a flip of both data bits does not change the phase.
    \item The parity of all three outcomes gives the product.
\end{itemize}
These three correlations fix the joint distribution of the two signs.

\paragraph{All Products.} In general, let $U_f\ket{w} = (-1)^{f(w)}\ket{w}$ for a binary polynomial $f$ of degree at most $3$. After $U_f$, the parity of the Hadamard outcomes that is selected by $\delta$ measures the observable $U_f X^\delta U_f$, where
\begin{equation*}
    U_f X^\delta U_f \ket{w} = (-1)^{f(w + \delta) + f(w)} \ket{w + \delta}.
\end{equation*}
Let the $i$-th observable be $X^{a_i} Z^{b_i}$ up to sign. We append one extra $\ket{+}$ qubit with label $z_i$ per observable, and we add the term $z_i\,(b_i \cdot w)$ to the phase polynomial. We then add the outcome for $z_i$ to the parity of the outcomes selected by $a_i$. This creates cross terms, since the flip $a_i$ changes $z_j\,(b_j \cdot w)$. However, commutation gives $a_i \cdot b_j = a_j \cdot b_i$. So one term $(a_i \cdot b_j)\, z_i z_j$ per pair removes the unwanted signs from both parities, and symmetry gives $a_i \cdot b_i = 0$. The cubic phase that prepares the auxiliary state of a Toffoli gate goes into the same polynomial, and the signs of signed observables are handled in the decoding.

\paragraph{Hidden Cubic Measurements.} To measure a hidden cubic phase, we use the cubic measurement protocol of Cakan~\cite{Cakan}, in which the gates of the phase are hidden by $\OSP$~\cite{BK25}. The verifier sends one query, the prover sends one classical reply, and the verifier recovers the Hadamard outcomes. In the Bell example with decoded bits $y_1, y_2, y_3$, the verifier reports $y_3$ and $y_1 + y_2$. The honest execution is correct up to a negligible error, also on data that is entangled with a reference.

\paragraph{Consistency across Queries.} For a dishonest prover, hiding alone is useless if its replies to different questions on the same data are unrelated. For example, the bit for a product must equal the parity of the bits for the factors. To this end, the protocol has a \emph{calibration}. The verifier decodes extra bits $l_i$ at calibration positions and $l_{ij}$ at pairs of positions, and it checks that $l_{ij} = l_i\, l_j$. We import the following two facts.
\begin{itemize}
    \item A parity observable sees the phase only through the derivative of the phase in the chosen direction. Before calibration, equal derivatives give nearly equal expected signs.
    \item With the product checks, the \emph{correlations}, which are the expected signs counted as $0$ on failure, are given by a single real symmetric matrix $W$ in place of the data state. The same $W$ serves all phases and directions, and it is not necessarily a density matrix.
\end{itemize}
Moreover, the responder may add a flag bit, in which case a sign counts as $0$ unless the flag is $1$ and the calibration succeeds. The matrix $W$ may depend on how the flag is produced. We use this freedom later to count an event about the other replies of a proof.

\paragraph{Eliminating $W$.} We call the operator $E_y$ with $\Pr[y \text{ on } \rho] = \tr(\rho E_y)$ the \emph{effect} of a joint outcome $y$. Expanding the indicator of $y$ in the products of the requested signs shows that the probability of $y$ with a successful calibration is approximately $\tr(W E_y)$. However, $W$ is not available in any experiment. Therefore, we expand $E_y = \sum_P e_y(P)\, P$ over one representative $P$ per symmetric real Pauli up to sign, including the identity. We call the hidden measurement of a single $P$, padded to the same public bounds, the \emph{probe} for $P$. Its expected sign is approximately $\tr(WP)$ with the same $W$. Hence, the probability above is the sum of the probe expectations weighted by $e_y(P)$. There are at most four choices per data qubit and $|e_y(P)| \leq 1$. So this sum is affordable when the error of the cubic measurements is small enough.

\begin{informaltheorem}[Informal, \cref{thm:6}]
Assume subexponentially secure two-round $\OSP$. Then there is a hidden joint measurement of commuting symmetric real Paulis, whose auxiliary qubits are plus states with a cubic phase, such that the following hold. The honest prover performs the joint measurement up to a negligible error, also with a reference. For every efficient prover and every outcome $y$, the probability that the calibration passes and the outcome is $y$ equals the sum, over the symmetric real Paulis $P$, of $e_y(P)$ times the probe expectation for $P$, up to an exponentially small error.
\end{informaltheorem}

We emphasize that the verifier only ever sends the query for the wanted measurement. The probes are a tool of the analysis, and $W$ is never computed.

\subsection{Adaptive Measurements}\label{sec:2-4}
We now turn to sequences of measurements in which later instructions depend on earlier outcomes.

\paragraph{Two Queries.} Consider the first two measurements of the teleportation. Only the verifier can decode the outcome $h$, which fixes the frame $G X^h$ and thus the second measurement. Publishing both candidate second queries for one unknown bit of $h$ does not tell the honest prover which one to answer. It cannot try both either, since the second measurement consumes the other half of the pair.

\paragraph{Programs.} Instead, we publish two programs. The first program decodes the first reply and encrypts $h$, also when the calibration fails. The second program decrypts and outputs the public query of the corresponding measurement. Both are obfuscated with $\io$~\cite{BGI01}, and their coins at each input come from pseudorandom functions. Thus, the prover obtains its next query locally, and the verifier can recompute this query and its secret decoding key from the first reply. For longer sequences, the whole prefix of decoded outcomes is encrypted.

\paragraph{The Last Query.} There is a difference between a query and a program that generates it. The prover can evaluate the program on many ciphertexts, and the verifier may end up checking any one of them. Fix outcomes $(y_1, y_2)$, and consider the event that both calibrations succeed with these outcomes, where $y_1$ fixes the second measurement. We analyze this event as follows.
\begin{itemize}
    \item \emph{One ciphertext at a time.} We split the event according to the ciphertext that the verifier rebuilds from the first reply of the submission. For each ciphertext, we supply the second query separately at that input, and we run the program elsewhere with a punctured PRF~\cite{SW14}.
    \item \emph{The responder.} The responder for that one query runs the prover. It raises its flag if and only if the first reply passes the calibration, gives $y_1$ and produces the chosen ciphertext. Note that it needs no secret key of the second measurement. At the selected ciphertext, we apply the probe comparison.
    \item \emph{The other inputs.} At the other inputs, nothing is required of the second outcome. So query hiding suffices to switch them to the same probe, where the query is once more supplied separately at the input that is being changed.
\end{itemize}
With the probe fixed, the distribution of the programs no longer depends on the singled-out ciphertext. Thus, summing over the ciphertexts removes the restriction. The error is additive per ciphertext. Hence, the precision of the hidden measurements must cover the number of ciphertexts, outcomes and probes.

\paragraph{Back to the First Query.} The second program now asks for a fixed probe and ignores the encrypted outcome, but the first program still holds the decoding key of the first reply. Here, we use lossy encryption~\cite{BHY09}. We switch to a lossy key, under which the ciphertexts of the outcome and of zeros are statistically close, and we replace the first program by one that encrypts zeros. The calibration of the first reply is still checked by the verifier outside the program. Then we apply the probe comparison to the first query, weighted by the sign of the second probe, which is a difference of two flag bits.

\paragraph{Short Ciphertexts and Re-Encryption.} The lossiness error is summed over inputs that contain a whole reply. On the other hand, the length of the ciphertext influences the precision of the next query, and thus the length of the reply. To escape this circularity, we encrypt the prefix with an accuracy that is sufficient for the long input, and we then re-encrypt it stage by stage. In this way, the next query receives only a short ciphertext. This is where we need short lossy encryption.

\paragraph{The Joint Guarantee.} In the final experiment, the programs ask for fixed probes $P, Q$ and pass encryptions of zeros. The verifier reconstructs both queries from the proof and multiplies the decoded signs, with $0$ if a calibration fails. Let $s(P, Q)$ be the expectation of this product. Then the probability of the original event is approximately
\begin{equation*}
    \sum_{P, Q} e_{y_1}(P)\, e_{y_2}(Q)\, s(P, Q),
\end{equation*}
where the second effect is taken for the instruction that $y_1$ selects. Note that $s(P, Q)$ is independent of the secret instructions, and that the expression is linear in each position. We use this later to average over a secret basis, register by register.

\begin{informaltheorem}[Informal, \cref{thm:7}]
Assume subexponentially secure two-round $\OSP$, short lossy encryption and $\io$. Then adaptive measurements on disjoint, possibly entangled registers can be verified with a single classical proof, such that the following hold. The honest prover performs the ideal measurements up to a negligible error. For every efficient prover, one multilinear form, linear in each effect, describes the probabilities of a successful calibration with the corresponding outcomes, up to a total error over the outcomes that is exponentially small. Moreover, the private input of the verifier is hidden, also on arbitrary submissions.
\end{informaltheorem}

\subsection{The Sampling Protocol}\label{sec:2-5}
We now put the pieces together. A rule $D$ is fixed at setup, and the prover picks a valid index $u$ after it sees the key. In the public case, $D$ is the identity and $u$ describes the circuit $C_u = D(u)$. A public specification bounds the sizes, and each circuit names its output wires. We add $t$ extra wires that are initialized to zero and never touched. They are teleported along with the computation, and their readout bounds the error as in the storage problem.

\paragraph{The Protocol.} Our protocol is as follows.
\begin{itemize}
    \item \emph{Setup.} The verifier samples an independent secret real Clifford per pair, and it publishes the adaptive measurement programs for teleporting $C_u$, which take an index $u$ and a string $\zpr$ of the prover as inputs.
    \item \emph{Proof.} The prover picks a fresh uniform string $\zpr$, prepares the pairs, and answers the successive queries for the same $(u, \zpr)$. It sends $u$, $\zpr$ and all replies in one message.
    \item \emph{Verification.} The verifier checks the syntax and the index, reconstructs the queries and decodes the replies. It accepts if and only if every calibration succeeds and the extra wires read zero, in which case it outputs the designated bits.
\end{itemize}
The analysis has three parts. These are the completeness under one key for all circuits, the reduction of an arbitrary prover to a combination of the ideal and the uniform law, and the conclusion through the zero check.

\paragraph{One Key for All Circuits.} The ideal execution passes the zero check and has the right distribution. The correctness of a single measurement includes the unmeasured registers as a reference. Thus, for each fixed index, the real distribution is close to the ideal one on average over the setup. Our goal is to exchange the quantifiers.

To this end, at each position, a separate secret random affine function of $\zpr$ is added to the pseudorandom coins of that query. In the honest analysis, we replace the obfuscated programs by their functions and fix the other setup coins. At two distinct strings, the values of the affine functions are independent and uniform. Hence, for a given index and outcome, we average pairwise independent probabilities whose mean corresponds to fresh coins, and the variance is inversely proportional to the number of strings. We take the length of $\zpr$ to be a large enough multiple of the sum of the index length, the outcome length and $\lambda$, and we conclude by a union bound over the indices and the outcome strings.

\paragraph{Averaging the Frames.} For soundness, the choice of $u$ is part of the event, and the flag checks $u$ and $\zpr$. Summing over $\zpr$ gives one multilinear form $\Lambda_u$ per index $u$. This form includes the probability of choosing $u$, so that no lower bound on that probability is ever needed. Consider now one summand with a given outcome string. We stress that this fixes the label of a term and does not condition the secrets. All corrections are then determined by the circuit and the outcomes, and independent uniform Cliffords multiplied by corrections are again independent uniform frames. Moreover, the form $\Lambda_u$ is common to all secret choices.

We expand the effects in Paulis. The two halves of a pair carry factors that see the same frame in opposite directions. One factor is an inner product with the encoded matrix, and the other is the matrix on which the frame gets undone. Together, they form a linear map between the encoding and the decoding, as in \cref{sec:2-1}. Averaging leaves the identity and the traceless parts, and the gate in between preserves the identity and maps each ideal state to its successor.

\begin{informallemma}[Informal, \cref{lem:7}]
Up to an exponentially small total error, for every valid index $u$ and every readout $(v, w)$, the probability that $u$ is chosen, all calibrations pass and the readout is $(v, w)$ equals
\begin{equation*}
    \alpha_u\, \Dt_{C_u}(v) \cdot \ind[w = 0^t] + \beta_u \cdot 2^{-N},
\end{equation*}
where $N$ is the number of wires including the checks, $\Dt_{C_u}$ is the ideal distribution on all data bits, and $\alpha_u, \beta_u$ are real coefficients that are the same for every rule $D$ with the given public bounds.
\end{informallemma}

\paragraph{Conclusion.} For $w \neq 0^t$, the ideal term vanishes. Hence, the rejected readouts bound $|\beta_u|$ up to the factor $1/(1 - 2^{-t})$ and the approximation error, and only a $2^{-t}$ fraction of the uniform term passes the check. Summing over the indices and keeping the designated bits gives adaptive soundness. Note that a prover may choose to be rejected on unfavourable outcomes. So the bound has to be on the joint distribution, and conditioning on a rare acceptance could blow up the error.

\subsection{Privacy}\label{sec:2-6}
Finally, we describe how we obtain privacy. Here, the output length is public and common to all circuits. The difficulty is that the retained qubits can be correlated with the decision and the sample, and a test that sees the sample can choose its measurement accordingly.

\paragraph{The Simulator.} Let $D_0$ be the dummy rule that always gives a circuit that outputs zeros. The simulator generates the keys with $D_0$, runs the prover once, and checks its message with the resulting secret key. It returns the verdict and the view, which consists of the public key, the message and the retained qubits, unmeasured. On acceptance, the challenger takes $u$ from the message and adds an independent sample from $D(u)$.

\paragraph{A Test of the View Alone.} Fix a test $B$ of the view. We put the event that $B$ outputs $1$ into the flag, and the same calculation as before gives two coefficients per index, which now depend on $B$. The corrections disappear into uniform frames, and the weights of the earlier outcomes agree for both computations. For example, a three-bit auxiliary outcome has probability $1/8$ also at an unused gate position, where three plus states are measured in the standard basis. Hence, for each valid $u$, the ideal coefficient is the same for $D$ and $D_0$. Summing the accepted readouts for $D_0$ gives this coefficient up to the small uniform part and the approximation error. This sum is the probability that $u$ is chosen, the verifier accepts and $B$ outputs $1$. We multiply by the output distribution of $D(u)$ and sum the errors over the indices.

\paragraph{A Test That Sees the Sample.} For each output string $o$, we define the view test $B_o$ that runs the original test on the view, the verdict of acceptance and $o$. On the event of acceptance with the output $o$, both tests behave identically. Thus, we add up the comparisons, where each execution measures the retained qubits once, and we pay for the number of strings by a larger internal security parameter.

\paragraph{Rejection.} Here, we give the test the verdict of rejection and the rejection symbol. The probability that the test outputs $1$ and the verifier rejects is the probability that the test outputs $1$ minus the probability that it outputs $1$ and the verifier accepts. The second term has already been compared. The first is handled by the hiding of the private input, which holds also for malformed messages.

\subsection{Related Work}\label{sec:2-7}
We now discuss related work on classical verification, on protocols with fewer messages, on the verification of sampling, and on privacy. We then discuss concurrent work.

\paragraph{Classical Verification.} Mahadev~\cite{Mah18} gave a four-message protocol for the classical verification of quantum computations, in which the prover commits before it receives a challenge. Cakan~\cite{Cakan} gave a non-interactive measurement protocol in the plain model, in which the verifier picks the standard or the Hadamard basis for each qubit before it receives anything. Our work uses the cubic measurements that underlie that protocol to obtain a joint measurement of commuting Paulis, such as the two Bell parities of one pair of qubits.

\paragraph{Protocols with Fewer Messages.} Protocols with fewer than four messages are known in the quantum random oracle model, starting with the works of Alagic, Childs, Grilo and Hung~\cite{ACGH20} and of Chia, Chung and Yamakawa~\cite{CCY20}, in other idealized models, and from the obfuscation of quantum circuits. In the quantum random oracle model, Mantri~\cite{Man26ver} gives publicly verifiable protocols with a single message for $\mathsf{BQP}$ and $\SampBQP$, and also for $\mathsf{QMA}$ when the honest prover has polynomially many copies of the witness. Relative to a classical oracle, Bartusek, Gupte, Mutreja and Shmueli~\cite{BGMS26} obtain a publicly verifiable non-interactive protocol for quantum computations from quantum fully homomorphic encryption with public verification. Further, Bartusek and Malavolta~\cite{BM22} obtain publicly verifiable non-interactive arguments for $\mathsf{QMA}$ in the common reference string model from the obfuscation of null quantum circuits. Gheorghiu, Gupte, Havl\'{\i}\v{c}ek and Liu~\cite{GGHL26} obtain two-message protocols for $\mathsf{BQP}$ in the plain model from indistinguishability obfuscation for quantum circuits, where the first message depends on the circuit. These obfuscation schemes for quantum circuits are not known to follow from standard assumptions in the plain model. In contrast, our protocol is in the plain model, and it uses obfuscation only for classical circuits.

\paragraph{A Black-Box Barrier.} Barhoush, Morimae, Nishimaki and Yamakawa~\cite{BMNY26} showed that, assuming a subexponential $\mathsf{QMA}$-$\mathsf{QCMA}$ gap problem, there is no quantum black-box reduction of the adaptive soundness of non-interactive classical verification of $\mathsf{QMA}$ to a falsifiable assumption. Their separation holds for $\mathsf{QMA}$ and not for $\mathsf{BQP}$. Our work is about sampling, where the prover has no witness, and thus it does not contradict this barrier. We refer to~\cite{Cakan} for a discussion of the barrier in the case of $\mathsf{QMA}$.

\paragraph{Sampling.} The three protocols discussed in \cref{sec:1} are interactive~\cite{CLLW22,CCLLM26,KKR26}. Kulpe et al.~\cite{KMSW26} also give interactive protocols based on nonlocal sampling games with two provers or, assuming oblivious state preparation or trapdoor claw-free functions, one prover. Mantri gives a publicly verifiable one-message protocol with inverse polynomial error in the quantum random oracle model~\cite{Man26ver} and a reusable privately verifiable protocol from post-quantum one-way functions relative to a classical oracle~\cite{Man26obf}. The latter fixes the sampler at setup and obfuscates a circuit that encrypts and authenticates its sample.

In the plain model, the non-interactive protocol of Cakan~\cite{Cakan} uses several copies of a history state, a superposition of the successive states of the computation indexed by a clock. It tests all but one randomly chosen copy and samples from the remaining copy. More copies improve the accuracy of the tests, and a longer history reduces the probability of observing an unfinished computation. Here, gate teleportation~\cite{GC99} lets us test the very computation that produces the sample.

\paragraph{Privacy and Simulation.} Broadbent, Fitzsimons and Kashefi~\cite{BFK09} showed how a client that prepares single qubits can hide its computation from a server through adaptive measurement instructions. Chung, Lee, Lin and Wu~\cite{CLLW22} compare the prover's views on inputs of equal length. Kalai, Khurana and Raizes~\cite{KKR26} observe that their protocol can hide the choice of distribution up to the size of the sampling circuit. Our privacy experiment also gives the test the verdict and any released sample. The $\mathsf{QMA}$ protocol of Cakan~\cite{Cakan} simulates an honest proof given the setup randomness. Here we simulate a possibly dishonest prover's view together with the verdict without knowing the computation.

\paragraph{Concurrent and Independent Work.} This work and our companion paper~\cite{Cakan} are concurrent with and independent of the papers by Chen, Cheng and Yu~\cite{CCY26}, Shmueli~\cite{Shm26}, Datta, Shmueli and Solomon~\cite{DSS26}, and Shmueli and Solomon~\cite{SS26}.

Our companion paper~\cite{Cakan} gives non-interactive classical verification of $\mathsf{QMA}$ and quantum sampling in the plain model. Its sampling protocol achieves inverse polynomial statistical error from subexponentially secure two-round $\OSP$. Here we obtain negligible statistical error by adding subexponentially secure short lossy encryption and classical indistinguishability obfuscation.

Shmueli and Solomon~\cite{SS26} obtain negligible statistical error for one-use sampling from the subexponential quantum hardness of polynomial-modulus $\LWE$ alone. In both protocols the prover chooses the circuit after seeing the key, and the statistical guarantee covers the circuit, verdict and output jointly. Their completeness bound holds for every key pair. They also prove computational soundness for a test given the proof and the prover's retained quantum state.

Their generic compiler uses polynomially secure one-shot signatures and subexponentially secure classical indistinguishability obfuscation to support any polynomial number of adaptive classical queries. The prover learns the verdicts and released samples. Its full view is computationally indistinguishable from its view in an ideal execution that preserves every verdict. The ideal verifier draws a fresh sample on the first accepted release for each label (serial number, circuit and inner proof) and returns that sample on subsequent accepted releases for the same label. For one designated release, even with adaptive decision queries, they also give a statistical guarantee for the serial number, circuit, verdict and output. Our protocol uses one proof per key. In our private variant (\cref{thm:10}), the prover chooses an index into a collection of circuits that remains hidden up to what the public parameters and the released sample reveal.

Both constructions teleport a computation of real Clifford and $\CCZ$ gates through Bell pairs. Both analyses fix the outcomes and replace the adaptive instructions in reverse order. Shmueli and Solomon extend the private commuting Pauli measurements of Datta, Shmueli and Solomon~\cite{DSS26} to adaptive measurements. Compact local decoding in programmable $\OSP$ lets a later program recover earlier outcomes to choose the next basis. We derive joint Pauli measurements from hidden cubic measurements~\cite{Cakan} and pass earlier outcomes between obfuscated programs under short lossy encryption.

For decision problems, Chen, Cheng and Yu~\cite{CCY26} give an adaptively sound non-interactive classical verification protocol for $\mathsf{BQP}$ and Datta, Shmueli and Solomon~\cite{DSS26} give a reusable one for $\mathsf{QMA}$. Both assume the subexponential quantum hardness of $\LWE$ with a polynomial modulus. The latter protocol uses polynomially many independent witness copies per proof and remains sound even with superposition access to the verifier. Shmueli~\cite{Shm26} gives a publicly verifiable non-interactive zero-knowledge proof of knowledge for $\mathsf{QMA}$ with a classical common reference string, a quantum proof and a quantum verifier, assuming subexponentially secure classical indistinguishability obfuscation and the subexponential quantum hardness of $\LWE$ with a polynomial modulus-to-noise ratio.

\clearpage
\section{Preliminaries}\label{sec:3}
In this section, we fix our notation and conventions. We describe measurements through real Pauli operators (\cref{sec:3-1}), we recall the cryptographic primitives that we use (\cref{sec:3-2,sec:3-3}), and we state our learning with errors assumption together with its consequences (\cref{sec:3-4}).

\paragraph{Security Parameters.} We write $\lambda$ for the security parameter of a verification protocol and $\kappa$ for the security parameter of an underlying primitive. The words \emph{polynomial} and \emph{negligible} refer to the corresponding parameter. A function is negligible if, for every polynomial $p$, its absolute value is eventually below $1/p$. The parameters of the primitives are polynomially bounded functions of $\lambda$. We choose them once the precision that we need from each primitive is known (\cref{sec:9-2}).

\paragraph{Sampling.} We write $x \samp S$ to mean that $x$ is sampled uniformly from the set $S$. We use the same arrow for running a randomized or quantum algorithm and assigning its result.

\subsection{Paulis and Measurements}\label{sec:3-1}
In this section, we recall real Pauli operators, and we fix how we describe a measurement on one register together with the state that it leaves on another register.

\paragraph{Setting.} We consider a data register $\regD$ and a reference register $\regR$ in a joint state $\rho_{\regD\regR}$. The two registers are measured one after the other. The outcome on $\regD$ may influence the state that remains on $\regR$, and it may also decide which measurement is made on $\regR$. Thus, we keep track of the probability of each outcome on $\regD$ together with the state that it leaves on $\regR$.

\paragraph{Real Operators Suffice.} Our sampling circuits use only real gates, namely Hadamard, Toffoli and identity gates. The auxiliary states and the observables of \cref{sec:7} are real as well. Hence, real symmetric operators describe all of our measurements, also when the measured state is complex. Note that this places no restriction on the operations of a prover or on its advice.

\paragraph{Real Paulis.} We treat bit strings as column vectors over $\F_2$, and all arithmetic on bits is over $\F_2$. For $a, b \in \F_2^m$, we define the \emph{real Pauli}
\begin{equation*}
    P(a,b) = X^a Z^b, \qquad P(a,b)\ket{x} = (-1)^{b \cdot x}\ket{x + a},
\end{equation*}
Thus, the phase flips $Z^b$ act first and the bit flips $X^a$ act second. Observe that $P(a,b)^\tp = Z^b X^a = (-1)^{a \cdot b} P(a,b)$. Hence, $P(a,b)$ is symmetric if and only if $a \cdot b = 0$, and we write
\begin{equation*}
    \cP_m = \left\{ P(a,b) \;:\; a, b \in \F_2^m,\ a \cdot b = 0 \right\}
\end{equation*}
for the set of symmetric real Paulis on $m$ qubits with this sign convention. Note that $\cP_m$ contains the identity $I$. All $4^m$ real Paulis have squared norm $2^m$ under the inner product $\tr(P^\tp Q)$. Moreover, the set $\cP_m$ is an orthogonal basis of the space of real symmetric $2^m \times 2^m$ matrices.\footnote{For two distinct labels, $P^\tp Q$ is a non-identity Pauli up to sign and thus has trace $0$. So the $4^m$ real Paulis form an orthogonal basis of the space of all real matrices. The map $Y \mapsto (Y + Y^\tp)/2$ is the orthogonal projection onto the symmetric matrices. It fixes exactly the elements of $\cP_m$ and sends every other basis element to $0$.}

\paragraph{Effects.} Our measurements consist of a preparation followed by a joint measurement of commuting observables. A label $g$ names the preparation, and $V_g$ denotes the corresponding isometry on the data register $\regD$. In \cref{sec:7}, the label $g$ will say which phase the auxiliary state appended to $\regD$ carries. After $V_g$, commuting observables $M_1, \dots, M_s$ with eigenvalues $\pm 1$ are measured, and the sign $(-1)^{y_i}$ of $M_i$ is recorded as the bit $y_i$. For an outcome $y = (y_1, \dots, y_s)$, we call
\begin{equation*}
    E_y = V_g^\herm \left( \prod_{i=1}^{s} \frac{I + (-1)^{y_i} M_i}{2} \right) V_g
\end{equation*}
the \emph{effect} of the outcome $y$ on the input. Thus, on an input state $\rho$, the outcome $y$ occurs with probability $\tr(\rho E_y)$.

\paragraph{The Reference Register.} Suppose that the measured system is discarded and only the reference register $\regR$ is kept. Then the outcome $y$ leaves the unnormalized state
\begin{equation*}
    \tr_{\regD}\left[ (E_y \otimes I)\, \rho_{\regD\regR} \right]
\end{equation*}
on $\regR$. The trace of this operator is the probability of $y$. Further, tracing it against the accepting effect of a test on $\regR$ gives the joint probability that the outcome is $y$ and the test passes.

\paragraph{Distances.} We compare two implementations of the measurement on $\regD$ through the joint state of the outcome $y$ and the register $\regR$. This joint state is block diagonal, with the operator above in the block of $y$. The trace distance between two such states is half the trace norm of their difference. If only the outcome $y$ is kept, the trace distance becomes the statistical distance $\SD$, that is, half the $\ell_1$ distance between the two laws of $y$.

\paragraph{Real Cliffords.} A \emph{real Clifford} is an orthogonal matrix $G$ such that the conjugation $P \mapsto G P G^\tp$ permutes the signed real Paulis $\{\pm P(a,b)\}$. We identify two real Cliffords that differ by a global sign, since this sign cancels under conjugation (\cref{sec:12-1}).

\subsection{Cryptographic Primitives}\label{sec:3-2}
In this section, we fix our conventions for security experiments, and we recall two-round oblivious state preparation, indistinguishability obfuscation and puncturable pseudorandom functions.

\paragraph{Role of the Primitives.} In our adaptive measurement protocol (\cref{con:3}), the prover computes each classical query on its own, measures a register accordingly and records a classical reply. The verifier later decodes an outcome from each reply with a secret key. Now, a query may hide the measurement while the outcome still reveals it. For instance, on the state $\ket{0}$, the sign of the outcome distinguishes $Z$ from $-Z$ with certainty. Hence, the published programs decode the replies internally and output only encrypted outcomes. The prover feeds these into the generation of the next query without seeing the outcomes.

\paragraph{Experiments and Adversaries.} We define our security notions through experiments. A classical field of a quantum state is a register that is diagonal in the computational basis. Our adversaries are non-uniform quantum circuits, and the size of an adversary counts its gates and its advice qubits. The advice is the same in all branches of an experiment, and it is independent of the fresh coins of the experiment.

\paragraph{Advantage.} \Cref{exp:1,exp:2,exp:3,exp:4,exp:5} below take a bit $b$ and a distinguisher $\cT$, and they return the output bit of $\cT$. The \emph{advantage} of $\cT$ is
\begin{equation*}
    \left| \Pr[\cT = 1 \mid b = 0] - \Pr[\cT = 1 \mid b = 1] \right|.
\end{equation*}
We say that a bound on the advantage holds \emph{through a given size} if it holds for all distinguishers of at most that size, at the parameters considered. We use the same convention for distinguishing two states and for the two branches of any other experiment. In a reduction, the size bound counts the adversary together with the operations of the reduction.

\paragraph{Subexponential Advantage.} Throughout the paper, we fix a constant $\alsec > 0$. An experiment with parameter $\kappa$ satisfies the \emph{subexponential advantage convention} if, for any polynomial size bound and all sufficiently large $\kappa$, the advantage through that size is at most $2^{-\kappa^{\alsec}}$. The threshold on $\kappa$ may depend on the polynomial, whereas the exponent may not. When we use several primitives, we lower their exponents to a common positive constant. Finally, when a proof sums the advantages of many distinguishers whose sizes obey one polynomial bound, a single threshold serves all terms of the sum.

\paragraph{Oblivious State Preparation.} We use two-round oblivious state preparation in the formulation of Cakan~\cite{Cakan}. It hides the gates of the phase measurements of \cref{sec:6}.

\begin{definition}[Two-Round Oblivious State Preparation]\label{def:1}
A \emph{two-round oblivious state preparation} ($\OSP$) scheme consists of three polynomial-time algorithms, and both of its messages are classical.
\begin{itemize}
    \item \emph{Sender.} On input $(1^\kappa, b)$, where $b = 0$ stands for the standard basis and $b = 1$ for the Hadamard basis, the randomized classical sender outputs a message $\qosp$ and a secret $\kosp$.
    \item \emph{Receiver.} Given only $\qosp$, the quantum receiver sends a reply $\rosp$ and keeps a qubit, whose state conditioned on the transcript we denote by $\rhoosp$.
    \item \emph{Decoding.} The deterministic classical decoder returns a bit $\aosp$ on every pair $(\kosp, \rosp)$.
\end{itemize}
We require the following two properties.
\begin{itemize}
    \item \emph{Correctness.} There is a negligible function $\epscorr$ such that, for each $b \in \zo$, on average over the honest execution,
    \begin{equation*}
        \E\left[ \bra{\aosp} H^b \rhoosp H^b \ket{\aosp} \right] \geq 1 - \epscorr(\kappa).
    \end{equation*}
    \item \emph{Basis hiding.} \Cref{exp:1} satisfies the subexponential advantage convention at parameter $\kappa$.
\end{itemize}
\end{definition}

\begin{experimentbox}{Hiding the basis}{exp:1}{(1^\kappa, b, \cT)}
\begin{boxsteps}
    \item Run the sender on $(1^\kappa, b)$ to obtain a message $\qosp$ and a secret $\kosp$.
    \item \kw{Return} $\cT(\qosp)$.
\end{boxsteps}
\end{experimentbox}

Note that the distinguisher $\cT$ of \cref{exp:1} receives only the message $\qosp$. Since the sender sends nothing further, $\cT$ can redo the computation of any efficient receiver. Thus, the basis is hidden also from a receiver that chooses how to reply. Note also that correctness says nothing about the qubit that a dishonest receiver holds, or about the bit that its reply decodes to.

\paragraph{Indistinguishability Obfuscation.} \Cref{con:3} publishes two kinds of programs. A \emph{query program} outputs a measurement query, and an \emph{update program} outputs an encryption of the outcomes obtained so far. Both are obfuscated with an indistinguishability obfuscator $\io$. This is a randomized classical polynomial-time algorithm for Boolean circuits, whose output length is any fixed public polynomial. We require \emph{exact functionality}, that is, every possible obfuscation $\io(1^\kappa, C)$ computes the output of the circuit $C$ on every input.

\begin{experimentbox}{Obfuscating equivalent circuits}{exp:2}{(1^\kappa, b, C_0, C_1, \cT)}
\begin{boxsteps}
    \item For the fixed circuits $C_0, C_1$ of equal size that agree on every input, compute $\widetilde{C} \samp \io(1^\kappa, C_b)$.
    \item \kw{Return} $\cT(\widetilde{C})$.
\end{boxsteps}
\end{experimentbox}

We require the bound of the subexponential advantage convention in \cref{exp:2} uniformly over all pairs of equivalent circuits of equal size, for each polynomial size bound. We note two points about this requirement.
\begin{itemize}
    \item \emph{Uniformity.} The setup randomness of \cref{con:3} determines which circuits are compared in \cref{sec:10}. Uniformity allows us to average over these choices and to sum over the inputs at which the programs are changed.
    \item \emph{Agreement on every input.} The prover can evaluate a published program at inputs that an honest prover never uses. In a typical application, we compare a program that computes a query with a program that has this very query stored at one input.
\end{itemize}

\paragraph{Puncturable Pseudorandom Functions.} A puncturable pseudorandom function (PRF) $F_k : \zo^{\nin} \to \zo^{\nout}$ comes with classical polynomial-time algorithms for key generation, puncturing and deterministic evaluation. Let $k$ be a supported key, and let $k_{\setminus \tau}$ be a key obtained by puncturing $k$ at a point $\tau$. Then the punctured key evaluates to $F_k(x)$ at all $x \neq \tau$. For security, we require the bound of the subexponential advantage convention in \cref{exp:3}, uniformly over the puncture $\tau$.

\begin{experimentbox}{The value at a puncture}{exp:3}{(1^\kappa, b, \tau, \cT)}
\begin{boxsteps}
    \item For the fixed point $\tau \in \zo^{\nin}$, generate a fresh key $k$ at parameter $\kappa$.
    \item Puncture $k$ at $\tau$ to obtain $k_{\setminus\tau}$.
    \item Set $\wprf{0} = F_k(\tau)$, and sample $\wprf{1} \samp \zo^{\nout}$ independently.
    \item \kw{Return} $\cT(k_{\setminus\tau}, \wprf{b})$.
\end{boxsteps}
\end{experimentbox}

We emphasize that the puncture $\tau$ of \cref{exp:3} is fixed \emph{before} the key is generated. Indeed, a point that is picked once the published programs are known can depend on the key $k$, and \cref{exp:3} says nothing about such a point. Therefore, the proof in \cref{sec:10} fixes one candidate input at a time and counts the event that the prover selects it. Every comparison then has a predetermined puncture, and we sum the resulting bounds over the candidates afterwards.

\begin{theorem}[Puncturable PRFs from $\OSP$ \cite{Cakan}]\label{thm:3}
Suppose that a two-round $\OSP$ scheme as in \cref{def:1} exists. Then there exist puncturable PRFs with any polynomially bounded input and output lengths. More precisely, for any such lengths and any $\OSP$ scheme, there is a polynomial $p$ such that the following holds. If $\epsosp(\kappa)$ bounds the advantage in \cref{exp:1} through size $\sosp(\kappa)$, then for all sufficiently large $\kappa$, all punctures $\tau$ and all distinguishers $\cT$ with $|\cT| + p(\kappa) \leq \sosp(\kappa)$, the advantage of $\cT$ in \cref{exp:3} is at most
\begin{equation*}
    p(\kappa) \left( \epsosp(\kappa) + 2^{-\Omega(\kappa)} \right).
\end{equation*}
\end{theorem}

Observe that only the basis-hiding advantage $\epsosp$ appears in the bound of \cref{thm:3}. The correctness of the $\OSP$ scheme is used only for a constant bound on an entropy, as we explain at the end of this section.

\paragraph{Choosing the Precision.} We illustrate how we choose the parameter of a primitive. In \cref{sec:10}, we sum advantages over strings of some length $\blab = \poly(\lambda)$, and we want the sum to be at most $2^{-\lambda}$. For this, it suffices that $\kappa$ is above the common threshold and that $2^{\blab}\, 2^{-\kappa^{\alsec}} \leq 2^{-\lambda}$, that is, $\kappa^{\alsec} \geq \blab + \lambda$. Now, $\blab$ is fixed before $\kappa$ is chosen, and $\alsec$ is a positive constant. Hence, some $\kappa \geq \lambda$ that is polynomial in $\lambda$ suffices.

\subsection{Short Lossy Encryption}\label{sec:3-3}
In this section, we define short lossy encryption. This is a bit encryption scheme with short ciphertexts and with a second way of generating public keys, under which ciphertexts carry almost no information.

\paragraph{Two Kinds of Keys.} The algorithm $\gen$ outputs a real public key $\ek$ together with a decryption key $\dk$. These are the keys of the protocol. The algorithm $\LossyGen$ outputs a lossy public key, which is used only in the proofs. Under a lossy key, fresh encryptions of $0$ and of $1$ have small statistical distance in expectation over the key.

\begin{experimentbox}{Real and lossy encryption keys}{exp:4}{(1^h, b, \cT)}
\begin{boxsteps}
    \item If $b = 0$, sample $(\ek, \dk) \samp \gen(1^h)$.
    \item Otherwise, sample $\ek \samp \LossyGen(1^h)$.
    \item \kw{Return} $\cT(\ek)$.
\end{boxsteps}
\end{experimentbox}

\begin{definition}[Short Lossy Encryption]\label{def:2}
A \emph{short lossy encryption} scheme consists of classical polynomial-time algorithms $\gen$, $\LossyGen$, a randomized bit encryption algorithm $\enc$ and a deterministic decryption algorithm $\dec$ such that the following hold for all sufficiently large $h$.
\begin{itemize}
    \item \emph{Key hiding.} \Cref{exp:4} satisfies the subexponential advantage convention at parameter $h$.
    \item \emph{Length.} Ciphertexts of both modes have one fixed bit length, which is at most $h$.
    \item \emph{Correctness.} For every $(\ek, \dk)$ in the support of $\gen(1^h)$, every bit $b$ and every encryption tape $\renc$, we have $\dec_{\dk}(\enc_{\ek}(b; \renc)) = b$.
    \item \emph{Lossiness.} With fresh encryption coins,
    \begin{equation*}
        \E_{\ek \samp \LossyGen(1^h)}\ \SD\left( \enc_{\ek}(0),\, \enc_{\ek}(1) \right) \leq 2^{-h^2}.
    \end{equation*}
\end{itemize}
\end{definition}

We now comment on the four requirements.

\paragraph{Why the Ciphertexts Are Short.} In \cref{con:3}, an encrypted string of outcomes is carried from one measurement to the next. Each bit is encrypted separately, and the ciphertexts are inputs to a public program. Now, one more input bit doubles the number of inputs that the proof in \cref{sec:10-2} has to handle. Thus, we require that each ciphertext has at most $h$ bits at parameter $h$, and a shorter ciphertext is padded to $h$ bits.

\paragraph{Key Hiding.} The distinguisher $\cT$ of \cref{exp:4} receives only the public key. Thus, \cref{exp:4} can be invoked only once the programs that read the corresponding ciphertexts can be generated without the decryption key.

\paragraph{Encryption Coins.} Correctness is required for every encryption tape, whereas lossiness needs fresh coins. In \cref{con:3}, a puncturable PRF supplies the encryption tape, so that the same input always leads to the same ciphertext. Hence, in \cref{sec:10-2} we first use \cref{exp:3} to exchange the PRF value at one full input for uniform coins, and we then appeal to lossiness. Here, the input of the program that appends an outcome consists of the current query input and the reply. A re-encrypting program instead receives the whole incoming block of ciphertexts as its input.

\paragraph{Lossiness on Average.} We now explain the bound $2^{-h^2}$. By the choice of parameters in \cref{sec:9-2}, a program that encrypts at parameter $h$ has at most $h^2/4$ input bits. Hence, the plaintext may be changed at up to $2^{h^2/4}$ inputs under the same key. In the proof, we first sum the statistical distances at a fixed key, and we then average over the key. Thus, the bound $2^{-h^2}$ on the mean survives the multiplication by the number of inputs and by the polynomial number of bits that are encrypted at each input.

\subsection{Learning with Errors}\label{sec:3-4}
In this section, we state the learning with errors assumption that we use, and we show that it gives two-round $\OSP$ and short lossy encryption (\cref{cor:2}).

\paragraph{Parameters.} We use the parameters of the $\OSP$ construction of Cakan~\cite{Cakan}, and we reuse them for our encryption scheme in \cref{sec:A}. Let $k \geq 2$ be the dimension of the secret. We consider matrices with $k$ columns and $\mlwe$ rows over $\Z_q$, where
\begin{equation*}
    \ell_q = \lceil 10 \log_2 k \rceil, \qquad q = 2^{\ell_q}, \qquad \mlwe = (2k+1)\ell_q + 4k + 1.
\end{equation*}
The error law $\chi$ samples an integer $z$ with probability proportional to $\exp(-\pi z^2 / k^4)$ and reduces it modulo $q$, independently for each row. All uniform choices below are independent of each other and of the errors.

\begin{experimentbox}{Decisional learning with errors}{exp:5}{(1^k, b, \cT)}
\begin{boxsteps}
    \item Sample $\Alwe \samp \Z_q^{\mlwe \times k}$, $\slwe \samp \Z_q^{k}$ and $\vlwe{1} \samp \Z_q^{\mlwe}$.
    \item Sample $\elwe \samp \chi^{\mlwe}$ and set $\vlwe{0} = \Alwe \slwe + \elwe$.
    \item \kw{Return} $\cT(\Alwe, \vlwe{b})$.
\end{boxsteps}
\end{experimentbox}

\paragraph{The LWE Assumption.} Throughout the paper, the \emph{$\LWE$ assumption} states that \cref{exp:5} satisfies the subexponential advantage convention at parameter $k$. Note that the modulus $q$ is polynomial in $k$.

\begin{theorem}[$\OSP$ from $\LWE$ \cite{Cakan}]\label{thm:4}
Under the $\LWE$ assumption, there is a two-round $\OSP$ scheme as in \cref{def:1} with $\kappa = k$ and $\epscorr(k) \leq 4^{-k}$. Moreover, there are a polynomial $p$ and a constant $c > 0$ such that, for all sufficiently large $k$ and every distinguisher $\cT$, the advantage of $\cT$ in \cref{exp:1} is at most the maximum advantage in \cref{exp:5} through size $|\cT| + p(k)$, plus $2^{-ck}$.
\end{theorem}

\begin{corollary}[Primitives from $\LWE$]\label{cor:2}
Under the $\LWE$ assumption, there exist a two-round $\OSP$ scheme in the sense of \cref{def:1} and a short lossy encryption scheme in the sense of \cref{def:2}.
\end{corollary}

In \cref{cor:3}, we use \cref{cor:2} for both primitives, and \cref{thm:3} then gives the puncturable PRFs. Indistinguishability obfuscation in the sense of \cref{exp:2} is still assumed for the query programs and the update programs. Before we prove \cref{cor:2}, we record the two calculations behind it.

\paragraph{Puncturable PRFs from LWE.} Let $\pprf$ be the polynomial of \cref{thm:3} for the PRF lengths that we need. A puncture test of size $|\cT|$ requires basis hiding through size $|\cT| + \pprf(k)$. By \cref{thm:4}, the further increase in size is polynomial. Hence, the $\LWE$ assumption applies for every polynomial bound on $|\cT|$, and the advantage in \cref{exp:3} is at most
\begin{equation*}
    \pprf(k) \left( 2^{-k^{\alsec}} + 2^{-ck} + 2^{-\Omega(k)} \right),
\end{equation*}
Here, the second term comes from basis hiding and the third from puncturing. For large $k$, any fixed exponent strictly between $0$ and $\min(1, \alsec)$ absorbs both additive losses and the polynomial factor.

\paragraph{Lossy Encryption from LWE.} In \cref{sec:A-3}, we bound the advantage in \cref{exp:4} for the scheme of \cref{thm:11} by $2^{-k^{\alsec}} + 2^{-\Omega(k)}$. The first term comes from the $\LWE$ assumption. The second term comes from approximating the noise and from replacing subset sums by uniform columns. Since the scheme uses $k = \lceil h^{2/3} \rceil$, this sum is at most $2^{-h^{\beta}}$ for any fixed $0 < \beta < (2/3)\min(1, \alsec)$ and all sufficiently large $h$.

\begin{proof}[Proof of \cref{cor:2}]
The $\OSP$ scheme is the one of \cref{thm:4}. Its correctness error is negligible. Further, its basis-hiding advantage is at most $2^{-k^{\alsec}} + 2^{-ck}$ for every polynomial size bound and all sufficiently large $k$. This satisfies the subexponential advantage convention once the exponent is lowered. The short lossy encryption scheme is the one of \cref{thm:11}, which we prove in \cref{sec:A}, again with the exponent lowered to the common constant.
\end{proof}

\subsection*{From OSP to Puncturable PRFs}
In this section, we explain why \cref{def:1} needs only a negligible correctness error, although the advantage in \cref{thm:3} can be subexponentially small. The construction is due to Cakan~\cite{Cakan}. We recall it only to locate the single place where correctness enters, which is the entropy bound of \cref{eq:entropy-margin}.

\paragraph{Overview.} The core of the construction is a pseudorandom generator that stretches its seed by one bit. Its analysis has the following steps.
\begin{enumerate}
    \item A first hash extracts the entropy that the seed retains once the message and the basis are known.
    \item Basis hiding replaces each recorded basis bit by a fresh bit, which gains almost one bit of entropy per copy.
    \item A second hash extracts a uniform string that is longer than the seed. This step needs the entropy bound, and only this bound uses correctness.
    \item The right length of the first hash is not known, and so the generator combines one candidate for each length.
\end{enumerate}

\paragraph{The Generator.} Let $\Xseed$ be a uniform $s$-bit string that consists of a basis bit $b$ and the coins of the sender. Thus, $\Xseed$ determines the message $\qosp$ and the bit $b$. By correctness, an unbounded observer predicts $b$ from $\qosp$ with negligible error. For an efficient observer, however, basis hiding allows us to replace a copy of $b$ that is recorded next to $\qosp$ by an independent fair bit. This gains almost one bit of entropy. Before we can use this gain, we must handle a loss, namely that the message and the basis may not determine the seed. To this end, the generator takes $\thash = 256\,\kappa s^2$ independent seeds and applies two independent random binary affine maps.
\begin{itemize}
    \item The \emph{first hash} is applied to the whole tuple of seeds.
    \item The \emph{second hash} is applied to the messages, the recorded basis bits and the output of the first hash.
\end{itemize}
For the analysis, the output of the first hash must be nearly uniform given the messages and the bases. It can then be supplied without the coins of the sender when the bases are compared.

\paragraph{Step 1: The First Hash.} There is one candidate generator for every length of the first hash output between $0$ and $s \cdot \thash$. The analysis singles out the length
\begin{equation*}
    \jhash = \max\left\{ 0,\ \left\lfloor \thash \left( H(\Xseed \mid \qosp, b) - \tfrac{1}{4} \right) \right\rfloor \right\},
\end{equation*}
where $H$ denotes the Shannon entropy in bits. If $\jhash = 0$, there is nothing to show, so suppose that $\jhash > 0$. Given any message and basis, the seed is uniform on their common preimage. Hence, the logarithm of the size of this preimage lies in $[0, s]$ and has mean $H(\Xseed \mid \qosp, b)$. For the tuple, the logarithm of the preimage size is a sum of $\thash$ independent such terms. By Hoeffding's inequality, it is more than $\thash/8$ below its mean with probability at most $\exp(-8\kappa)$. Outside this exceptional set, the tuple of seeds is uniform on a preimage with at least $2^{\jhash + \thash/8}$ elements. Thus, by the leftover hash lemma, the description of the first hash together with its output is within statistical distance $\frac{1}{2} \cdot 2^{-\thash/16}$ of the description together with $\jhash$ uniform bits. In total, replacing the output of the first hash by uniform bits costs at most $\exp(-8\kappa) + \frac{1}{2} \cdot 2^{-\thash/16}$.

\paragraph{Step 2: Replacing the Basis Bits.} After the first step, the recorded basis bits can be replaced one by one, and for each of them it suffices to compare the laws of the messages. Indeed, whatever the value of a recorded bit, the message conditioned on it has the law of the sender in that basis. If an independent fair bit is recorded instead, the message has the equal mixture of the two laws. The recorded bit is uniform in either case. Now, for each fixed value of the recorded bit, the reduction supplies this bit, the uniform hash output and all other copies by itself. The change in the acceptance probability for this value is then half the absolute difference between the two basis cases of \cref{exp:1}.

\paragraph{Step 3: The Entropy Bound.} After all replacements, the second hash receives the messages together with two independent uniform strings. These are $\thash$ fresh bits in place of the recorded bases and $\jhash$ bits in place of the first hash output. To extract more than $s \cdot \thash$ nearly uniform bits from this input, we need
\begin{equation}\label{eq:entropy-margin}
    H(\qosp) + H(\Xseed \mid \qosp, b) \geq s - \tfrac{1}{8}.
\end{equation}
Since the seed determines the message and the basis, the chain rule shows that the left-hand side equals $s - H(b \mid \qosp)$. Therefore, correctness is needed only to guarantee that $H(b \mid \qosp) \leq 1/8$, which we show next.

\paragraph{Correctness Gives the Entropy Bound.} Fix a message $\qosp$ and run the honest receiver on it. Consider the optimal probability of guessing, from the message and the reply, the result of measuring the qubit of the receiver in the basis $H^b$, that is,
\begin{equation*}
    v_b(\qosp) = \E_{\rosp \mid \qosp}\ \max_{a \in \zo} \bra{a} H^b \rhoosp H^b \ket{a}.
\end{equation*}
The receiver knows only the message, and so the distribution of the reply and the state of the qubit are the same for both bases. Since the optimal guess is at least as good as the decoding of the sender, correctness gives $\E_{b, \qosp}[1 - v_b(\qosp)] \leq \epscorr(\kappa)$. Now, for each reply, the two maximizers are one computational and one Hadamard basis vector, whose overlap is $1/\sqrt{2}$. Thus, the sum of the two projectors has largest eigenvalue $1 + 1/\sqrt{2}$, and hence $v_0(\qosp) + v_1(\qosp) \leq 1 + 1/\sqrt{2}$ for every message.

Consider the unbounded observer that guesses the basis with the larger value $v_b(\qosp)$, and guesses $0$ on ties. If its guess is wrong, then the true basis $b$ has $v_b(\qosp) \leq (1 + 1/\sqrt{2})/2$. Hence, Markov's inequality gives
\begin{equation*}
    \Pr[\text{wrong guess}] \leq \frac{\E[1 - v_b(\qosp)]}{(1 - 1/\sqrt{2})/2} \leq \frac{2\,\epscorr(\kappa)}{1 - 1/\sqrt{2}}.
\end{equation*}
Finally, the message together with the event that the guess is wrong determines $b$. Thus, $H(b \mid \qosp)$ is at most the binary entropy of the error probability, which tends to $0$ and is eventually at most $1/8$.

\paragraph{Step 3, Continued: The Second Hash.} Each message has probability at least $2^{-s}$. So $-\log_2$ of the probability of a message lies in $[0, s]$ and has mean $H(\qosp)$. By Hoeffding's inequality, the sum of these quantities over the $\thash$ messages is more than $\thash/8$ below its mean with probability at most $\exp(-8\kappa)$. The two uniform strings add $\thash + \jhash$ bits. Therefore, outside the exceptional set, every input $x$ of the second hash satisfies
\begin{equation*}
    -\log_2 \Pr[x] \;\geq\; \thash \left( H(\qosp) - \tfrac{1}{8} \right) + \thash + \jhash \;\geq\; s \cdot \thash + \tfrac{\thash}{2} - 1,
\end{equation*}
where the second inequality uses \cref{eq:entropy-margin} and the rounding in the definition of $\jhash$. We discard the exceptional inputs without renormalizing. The sum of the squares of the remaining probabilities is at most their maximum, which is at most $2^{-s\thash - \thash/2 + 1}$. Now consider a binary affine hash to $s \cdot \thash + 1$ bits. By pairwise independence, the expected sum of the squared deviations from an equal share of the retained mass is at most the same quantity. Hence, the Cauchy--Schwarz inequality bounds half the expected $\ell_1$ deviation by
\begin{equation*}
    \tfrac{1}{2} \sqrt{ 2^{s\thash + 1} \cdot 2^{-s\thash - \thash/2 + 1} } = 2^{-\thash/4}.
\end{equation*}
Restoring the discarded mass adds at most $\exp(-8\kappa)$, and this remains true when both hash descriptions are public. Since the descriptions are part of the seed and of the output, the candidate stretches its seed by one bit.

\paragraph{One Application.} We combine the three steps. A test that fits the size bound $\sosp(\kappa)$ distinguishes one application of the candidate at length $\jhash$ from uniform with advantage at most
\begin{equation*}
    \left( e^{-8\kappa} + \tfrac{1}{2} \cdot 2^{-\thash/16} \right) + \thash \cdot \epsosp(\kappa) + \left( e^{-8\kappa} + 2^{-\thash/4} \right),
\end{equation*}
where the three terms account for the first hash, the recorded bases and the second hash. With $\thash = 256\,\kappa s^2$, the statistical errors are $2^{-\Omega(\kappa)}$. This holds also when the first hash output is empty.

\paragraph{Step 4: Combining the Candidates.} The generator does not know $\jhash$, and thus it runs all candidates. Each candidate receives an independent uniform seed, and we let $\stot$ be the sum of the seed lengths. Each candidate runs $2\stot$ iterations, where an iteration outputs the last bit of the current output and keeps the other bits as the next seed. The output of the generator is the bitwise exclusive or of the strings of length $2\stot$ that the candidates produce.

To analyze the generator, we consider the candidate at length $\jhash$, and we exchange its outputs for uniform ones, one iteration at a time, starting from the first. At each replacement, this candidate starts the iteration with a uniform seed. Indeed, this holds by construction at the first iteration. At iteration $i > 1$, after the first $i - 1$ outputs have been replaced, the seed is the replacement string of iteration $i - 1$ without its last bit. This string is uniform and independent of all bits emitted so far. A test for one application then proceeds as follows.
\begin{itemize}
    \item It samples the previously emitted bits uniformly, and it inserts its challenge as the whole output of the current iteration.
    \item It computes the remaining iterations from the prefix of the challenge, and it generates the other candidates by itself.
    \item It runs the distinguisher on the exclusive or.
\end{itemize}
Its overhead is polynomial and is covered by the size allowance of \cref{thm:3}. After $2\stot$ replacements, the selected candidate emits a uniform string that is independent of the others, and hence the exclusive or is uniform. The total advantage is at most $2\stot$ times the bound for one application.

\paragraph{From the Generator to the Function.} The puncturable PRF is obtained from this length-doubling generator by the tree construction, as in~\cite{Cakan}, which leads to the bound of \cref{thm:3}. We conclude that correctness enters the argument only through the entropy bound of \cref{eq:entropy-margin}.

\clearpage
\part{Verification of Sampling}
\section{Verification of Quantum Sampling}\label{sec:4}
In this section, we define non-interactive classical verification of quantum sampling. We first fix the circuits, the syntax of a protocol and the sampling experiment. We then define completeness and adaptive soundness (\cref{sec:4-1}) and the privacy of the computation (\cref{sec:4-2}).

\paragraph{Public and Private Sampling.} In our setting, the verifier publishes a key, and the prover then picks an index and submits it together with one classical proof. In \emph{public sampling}, the index is a description of the circuit to be sampled. In \emph{private sampling}, the index is an input to a computation that the verifier chooses at setup and keeps to itself. Throughout, provers are non-uniform quantum circuits with polynomially many gates and advice qubits (\cref{sec:3-2}).

\paragraph{Sampling Circuits.} We fix a polynomial $n = n(\lambda)$ that bounds both the number of wires and the number of gates. By padding with unused wires and identity gates, every sampling circuit $C$ has exactly $n$ wires and $n$ gate positions. A description of $C$ consists of the following.
\begin{itemize}
    \item A computational basis input.
    \item At each gate position, a Hadamard, Toffoli or identity gate together with its wires.
    \item The output wires, as an ordered list without repetition.
\end{itemize}
The \emph{target distribution} $\cD_C$ of the circuit $C$ is obtained by applying the gates in order to the input and measuring the listed wires in the computational basis. The bits are reported in the listed order.

We emphasize that the target is the output distribution of the circuit itself. If the circuit only approximates a sampling problem, then its approximation error adds to the error of the verification. The restriction to Hadamard and Toffoli gates loses no generality. Indeed, in \cref{sec:5-2} we show that one extra qubit turns complex amplitudes into real ones, and that compilation to our gate set keeps the accuracy with polynomial overhead.

\paragraph{Computations and Specifications.} A \emph{computation} is a classical circuit $D$ that maps an \emph{index} $u$ to the description of a sampling circuit $C_u = D(u)$. A public \emph{specification} $\spec$ fixes a polynomial index length $\bidx$ and a polynomial-time validity predicate on $\zo^{\bidx}$. It also fixes polynomial bounds on the size of $D$ and, for the sampling circuits, on their size, on the length of their descriptions and on their output length.
\begin{itemize}
    \item In \emph{public sampling}, the computation $D$ is the identity map, and the valid indices are the descriptions of padded circuits. The validity predicate checks the input bits, the gates and the ordered list of distinct output wires.\footnote{A variable output length is encoded as the length followed by $n$ binary fields of fixed width for the wire numbers $1, \dots, n$, where the unused fields are $0$.}
    \item In \emph{private sampling}, the computation $D$ is supplied secretly at setup.
\end{itemize}
We call a computation $D$ \emph{admissible} if it meets its own size bound and if, for each valid index $u$, the circuit $D(u)$ respects the bounds on sampling circuits. For privacy, the specification $\spec$ additionally fixes the output length exactly. This length is the same for all valid indices and for all the computations that are compared.

\paragraph{Protocol Syntax.} A protocol consists of three polynomial-time algorithms that all receive the specification $\spec$ as a common input.
\begin{itemize}
    \item $\setup(1^\lambda, D)$ is a randomized classical algorithm that outputs a public key $\pk$ for the prover and a secret key $\sk$ for the verifier.
    \item $\Prove(\pk, u)$ is a quantum algorithm that, for a valid index $u$, outputs a classical proof $\pi$. The prover sends $(u, \pi)$.
    \item $\ver(\sk, u, \pi)$ is a deterministic classical algorithm that outputs a pair $(d, O)$. It accepts by outputting the verdict $d = 1$ together with a string $O$, and it rejects by outputting $d = 0$ and $O = \bot$.
\end{itemize}
Invalid indices and malformed proofs are rejected. Note that an accepted string of the wrong length has target probability $0$, and thus it counts towards the error.

\paragraph{The Sampling Experiment.} We now describe the execution of a protocol with an arbitrary efficient quantum prover $\prv$. The prover sends an arbitrary classical string $M$ and keeps a quantum register $R$. We call $R$ the \emph{residual register} and $V = (\pk, M, R)$ the \emph{view} of the prover. The parsed index $U$ consists of the first $\bidx$ bits of $M$, when these are present, and $\pi$ denotes the rest of $M$. Further, there is a public, deterministic and polynomial-time syntax check on $(1^\lambda, \spec, \pk, U, \pi)$, so that malformed proofs are recognized without the secret key. The experiment records the tuple $(U, V, d, O)$, and we use it both for soundness and for privacy.

\begin{experimentbox}{Sampling after setup}{exp:6}{(1^\lambda, \spec, D, \prv)}
\begin{boxsteps}
    \item Sample $(\pk, \sk) \samp \setup(1^\lambda, D)$.
    \item Run $(M, R) \samp \prv(\pk)$ and set $V = (\pk, M, R)$.
    \item Let $U$ be the first $\bidx$ bits of $M$ if they are present, and let $U = \bot$ otherwise. Let $\pi$ be the rest of $M$.
    \item If $U = \bot$, or $U$ is invalid under $\spec$, or $\pi$ fails the public syntax check, \kw{return} $(U, V, 0, \bot)$.
    \item Compute $(d, O) = \ver(\sk, U, \pi)$.
    \item If $d = 0$, set $O = \bot$. \kw{Return} $(U, V, d, O)$.
\end{boxsteps}
\end{experimentbox}

Note that the parsed index $U$ is kept even when it is invalid, and that $U = \bot$ occurs only when the index field is incomplete.

\subsection{Completeness and Adaptive Soundness}\label{sec:4-1}
In this section, we define the completeness and the adaptive soundness of a verification protocol for quantum sampling (\cref{def:3}). Soundness compares the real execution with an execution in which the accepted output is replaced by a fresh sample.

\paragraph{Resampling.} The algorithm $\Resample(D, U, d)$ returns $\bot$ when $d = 0$. When $d = 1$, it returns a fresh sample from $\cD_{D(U)}$ that is independent of the execution given $U$ and $d$. In particular, $\Resample$ never evaluates the computation $D$ on an invalid index.

\begin{experimentbox}{Replacing the accepted sample}{exp:7}{(1^\lambda, \spec, D, \prv, b)}
\begin{boxsteps}
    \item Obtain $(U, V, d, O)$ from \cref{exp:6} on $(1^\lambda, \spec, D, \prv)$.
    \item If $b = 1$, replace $O$ by $\Resample(D, U, d)$.
    \item \kw{Return} $(U, d, O)$.
\end{boxsteps}
\end{experimentbox}

\begin{definition}[Verification of Quantum Sampling]\label{def:3}
Consider the sampling circuits and a specification $\spec$ as above. A protocol $(\setup, \Prove, \ver)$ is a \emph{verification protocol for quantum sampling with statistical error at most $\epssamp(\lambda)$} if the following hold for every admissible computation $D$. Here, the target at a valid index $u$ is the distribution $\cD_{D(u)}$ of the designated output bits.
\begin{itemize}
    \item \emph{Simultaneous completeness.} There is a negligible function $\nu$ such that, with probability at least $1 - \nu(\lambda)$ over $\setup(1^\lambda, D)$, the key pair $(\pk, \sk)$ satisfies the following simultaneously for every valid index $u$. When the honest prover runs on this key pair with the index $u$, the verifier rejects with probability at most $\nu(\lambda)$, and conditioned on acceptance the output is within statistical distance $\nu(\lambda)$ of $\cD_{D(u)}$.
    \item \emph{Adaptive soundness.} For every efficient quantum prover $\prv$ with advice and all sufficiently large $\lambda$, the outputs of the two branches $b = 0$ and $b = 1$ of \cref{exp:7} are within statistical distance $\epssamp(\lambda)$.
\end{itemize}
\end{definition}

\paragraph{The Resampling Comparison.} Our soundness notion follows the resampling comparison of Cakan~\cite{Cakan}, with an index in place of the circuit. We note three points about \cref{exp:7}.
\begin{itemize}
    \item The experiment records only the index, the verdict and the output. This is the triple $(U, 0, \bot)$ when the verifier rejects, and the view $V$ is discarded.
    \item Each branch uses fresh setup coins, whereas the prover and its advice are identical in both branches.
    \item Resampling preserves the probability of the event $\{U = u,\, d = 1\}$ for each index $u$. Since the index is kept in the triple, a deviation at one index cannot offset a deviation at another.
\end{itemize}

\paragraph{One Key Pair for All Indices.} Simultaneous completeness implies ordinary completeness for each fixed index, since the exceptional keys add at most their probability to the error. The converse fails. Indeed, consider a protocol in which each public key names one bad index, which is uniform in an exponentially large set. Any fixed index is then bad with negligible probability, but a prover that sees the key finds the bad index. We achieve simultaneous completeness in \cref{sec:9-1,sec:11-1}, where we compare the honest execution with ideal measurements for all indices at once.

Note that the adaptive soundness clause also applies to the honest prover, but only on average over the setup. Simultaneous completeness is the stronger honest guarantee, since it holds conditioned on acceptance and for each good key.

\paragraph{Conditioning on Acceptance.} We now make the soundness clause explicit. Fix a prover, and for a valid index $u$ and a string $o$, let
\begin{equation*}
    a_u(o) = \Pr[U = u,\ d = 1,\ O = o], \qquad a_u = \sum_{o} a_u(o) = \Pr[U = u,\ d = 1].
\end{equation*}
The resampled branch assigns the mass $a_u \cdot \cD_{C_u}(o)$ to the triple $(u, 1, o)$, also when $a_u = 0$, and rejection contributes nothing to the difference. Hence, the statistical error of this prover is
\begin{equation*}
    \frac{1}{2} \sum_{u, o} \left| a_u(o) - a_u\, \cD_{C_u}(o) \right|,
\end{equation*}
where the sum is over the valid indices and all outputs, and the distributions are extended by $0$. Observe that the event $U = u$ stays inside the probabilities. Thus, we never divide by a mass that could be zero.

Now, let $S$ be a set of indices such that the event that the verifier accepts and $U \in S$ has probability $a_{\mathrm{evt}} > 0$. Restricting the sum to $u \in S$ keeps the bound $\epssamp(\lambda)$, and both branches give this event the same probability. Therefore, conditioned on this event, the statistical distance for the pair $(U, O)$, and hence for the sample, is at most $\epssamp(\lambda)/a_{\mathrm{evt}}$.\footnote{For example, $\epssamp(\lambda) = 2^{-\lambda}$ and $a_{\mathrm{evt}} \geq 2^{-\lambda/2}$ give a conditional distance of at most $2^{-\lambda/2}$.}

\subsection{Privacy of the Computation}\label{sec:4-2}
In this section, we define the privacy of the computation $D$ against a prover that learns the verdict and the accepted sample (\cref{def:4}). Privacy compares the real execution with a simulated one, in which a simulator that does not know $D$ produces the view and the verdict.

\paragraph{The Output Test.} We compare computations for which the specification $\spec$ fixes a common output length $\ell \leq n$ at every valid index. An efficient quantum \emph{output test} $\Tout$ receives the view, the verdict and the output. The prover $\prv$ and the output test may share quantum advice of polynomial size that depends on $D$. This advice is the same in the real branch $b = 0$ and in the simulated branch $b = 1$, and it is independent of the fresh setup coins.

\begin{experimentbox}{Privacy of the computation}{exp:8}{(1^\lambda, \spec, D, \prv, \Tout, b)}
\begin{boxsteps}
    \item If $b = 0$, obtain $(U, V, d, O)$ from \cref{exp:6} on $(1^\lambda, \spec, D, \prv)$.
    \item Otherwise, run $(V, d) \samp \Sim^{\prv}(1^\lambda, \spec)$, read $U$ from the message in $V$ by the parsing rule of \cref{exp:6}, and sample $O \samp \Resample(D, U, d)$.
    \item In either branch, \kw{return} $\Tout(V, d, O)$.
\end{boxsteps}
\end{experimentbox}

\begin{definition}[Private Verification of Quantum Sampling]\label{def:4}
A verification protocol for quantum sampling in the sense of \cref{def:3} is \emph{private} if there is a single efficient quantum simulator $\Sim$ such that the following hold for every admissible private computation $D$ with the common public output length $\ell$.
\begin{itemize}
    \item \emph{Simulated execution.} The simulator $\Sim$ receives only $(1^\lambda, \spec)$ and access to the prover. It chooses a public key $\pk$, invokes $\prv(\pk)$ once to obtain $(M, R)$, and returns the view $V = (\pk, M, R)$ together with a verdict $d$. It runs the public checks of \cref{exp:6}, so that malformed messages and invalid indices are all rejected, and it does not act on $R$.
    \item \emph{Indistinguishability.} For every efficient quantum prover $\prv$, every efficient output test $\Tout$ and every family of shared advice of polynomial size, the difference
    \begin{equation*}
        \left| \Pr[\Tout = 1 \mid b = 0] - \Pr[\Tout = 1 \mid b = 1] \right|
    \end{equation*}
    in \cref{exp:8} is negligible in $\lambda$. Here, the advice may depend on $D$, it is fixed across the two branches, and it is independent of the fresh setup coins.
\end{itemize}
\end{definition}

We prove in \cref{thm:10} that our protocol is private with the simulator of \cref{con:5}.\footnote{The simulator runs the setup with a dummy computation whose circuit returns $0^\ell$ on $n$ zero wires with identity gates, where the first $\ell$ wires are designated as outputs. Both setups reserve the maximum of the public bound on the size of $D$ and the size of this constant map, and they share an internal security parameter $\lpriv$. Thus, the public dimensions are fixed by $\spec$ and $\lambda$. In \cref{sec:13}, the parameter $\lpriv$ is chosen from $\lambda$ and $\ell$ so as to cover the $2^\ell$ possible samples.} Two aspects of \cref{exp:8} are important.
\begin{itemize}
    \item \emph{The verdict comes first.} The simulator fixes the verdict $d$ \emph{before} the challenger resamples. Hence, it cannot choose the verdict in order to suppress particular samples.
    \item \emph{The view contains the residual register.} The simulated view must contain the residual register $R$ of the actual invocation of the prover. Hence, the output test may wait for $(d, O)$ before it chooses how to measure $R$.
\end{itemize}

\paragraph{Why the Residual Register Matters.} We close this section with an example that shows why the view in \cref{exp:8} must include the residual register $R$. Consider a prover that always picks one fixed index and is never rejected. Suppose that the sample at this index consists of two independent fair bits $(o_1, o_2)$, and that the register $R$ of this prover holds a qubit in the state $H^{o_1}\ket{o_2}$. Now, consider the following output test. It returns $0$ unless the verifier accepts at this index. In that case, it measures the qubit in the basis $H^{o_1}$ and returns $1$ if and only if the result is $o_2$.
\begin{itemize}
    \item In the real execution, this test returns $1$ with certainty.
    \item With a resampled output, the fresh sample is independent of $R$ given acceptance at this index. Hence, the test returns $1$ with probability $1/2$.
\end{itemize}
In particular, a simulator that accepts at this index with probability $p$ makes the test return $1$ with probability $p/2 \leq 1/2$, also when $p = 0$. Note that resampling preserves the law of the classical triple $(U, d, O)$. Thus, the example concerns only the correlation of the sample with $R$ for one particular prover. It does not contradict soundness, which constrains only the triple $(U, d, O)$.

\clearpage
\section{The Sampling Protocol}\label{sec:5}
In this section, we give our protocol for the verification of quantum sampling (\cref{con:1}), and we state our main theorem. In the protocol, the prover measures maximally entangled pairs of registers and sends one classical proof. The verifier checks that certain hidden auxiliary wires are still at zero, and if so, it returns the designated bits of the computation.

\begin{theorem}[Verification of $\SampBQP$]\label{thm:5}
Assume that there exist a two-round $\OSP$ scheme (\cref{def:1}), a short lossy encryption scheme (\cref{def:2}) and an indistinguishability obfuscator (\cref{exp:2}), all with the security convention of \cref{sec:3-2}. Then, for any polynomial bounds on the public parameters, \cref{con:1} is an efficient, non-interactive and classically verifiable protocol that satisfies \cref{def:3}. More precisely, the following hold for every admissible computation $D$.
\begin{enumerate}
    \item \emph{Simultaneous completeness.} With all but negligible probability over the setup, for all valid indices simultaneously, the honest prover is rejected with negligible probability, and conditioned on acceptance the output is negligibly close to the target distribution.
    \item \emph{Adaptive soundness.} For every efficient quantum prover $\prv$ with advice and all sufficiently large $\lambda$, the statistical error in \cref{exp:7} is at most $\epssamp(\lambda) = 2^{-\lambda}$. That is, with $a_u(o) = \Pr[U = u,\, d = 1,\, O = o]$ in \cref{exp:6} and $a_u = \sum_o a_u(o)$,
    \begin{equation*}
        \frac{1}{2} \sum_{u, o} \left| a_u(o) - a_u\, \cD_{C_u}(o) \right| \leq 2^{-\lambda}.
    \end{equation*}
\end{enumerate}
\end{theorem}

The sum in the second item is over the valid indices $u$ and the output strings $o$. Restricting the sum to a set of indices keeps the bound. Conditioning on acceptance at an index in this set divides the bound by the probability of this event (\cref{sec:4-1}), which can make it vacuous for rare events. Note also that the theorem covers private computations $D$.

The two items differ for the following reason. A dishonest prover may force a rejection whenever the sample is unfavourable to it. Thus, the theorem guarantees an accurate sample conditioned on acceptance only for the honest prover. For arbitrary provers, it compares the joint laws of the index, the verdict and the output.

\begin{corollary}[Verification of $\SampBQP$ from $\LWE$]\label{cor:3}
Under the $\LWE$ assumption of \cref{sec:3-4}, and assuming indistinguishability obfuscation as in \cref{exp:2}, the conclusion of \cref{thm:5} holds.
\end{corollary}
\begin{proof}
By \cref{cor:2}, the $\LWE$ assumption gives a two-round $\OSP$ scheme and a short lossy encryption scheme, and thus \cref{thm:5} applies.
\end{proof}

The section is organized as follows. We first give the protocol. Then, in \cref{sec:5-1}, we prove both items of \cref{thm:5} from the results of \cref{sec:11,sec:12}. Finally, in \cref{sec:5-2}, we extend the guarantee to other finite gate sets.

\paragraph{Main Idea.} The computation is carried out by teleportation through gates (\cref{con:4}), and the verifier tests it with extra wires.
\begin{itemize}
    \item \emph{The zero check.} Recall that our circuits are padded to $n$ wires and $n$ gate positions. We add $t$ wires that are initialized to $0$ and are idle in the logical circuit. We call the final bits on these wires the \emph{check string}, and the verifier accepts only if the check string equals $0^t$.
    \item \emph{Hiding the checked wires.} If the prover knew which wires are checked, it could alter only a computation wire. Thus, while the number $t$ is public, all $n + t$ wires are teleported jointly, and each step uses its own fresh secret real Clifford. As a consequence, which observables test the extra wires depends on the secret Cliffords.
    \item \emph{Adaptive measurements.} A teleportation may need a correction that is determined by earlier outcomes. Since the prover sends only one proof, we use the adaptive measurement protocol of \cref{con:3}. There, public programs generate each query, and the earlier replies are decoded inside the programs, which hand on only encrypted outcomes.
\end{itemize}

\paragraph{Parameters.} Let $N$ be the logical width including the check wires, let $L$ be the number of gate positions, and let $J$ be the number of measurements in \cref{con:4}. We set
\begin{equation*}
    t = \lambda + 4, \qquad N = n + t, \qquad L = 3n + 1, \qquad J = L + 2.
\end{equation*}
These choices have the following reasons.
\begin{itemize}
    \item \emph{Check wires.} In \cref{sec:12}, we write the joint probability of a successful calibration and a readout as a signed combination of an ideal law and a uniform law, plus a small error. The ideal term cancels in the resampling comparison, and each check wire halves the fraction of the uniform term that survives the zero check. The four extra wires in $t = \lambda + 4$ leave room for the approximation errors (\cref{sec:5-1}).
    \item \emph{Gate positions.} The first gate position writes the computational basis input onto the $n$ computation wires. Each padded gate then receives a Clifford position, a $\CCZ$ position and another Clifford position. Here, $\CCZ\ket{x_1, x_2, x_3} = (-1)^{x_1 x_2 x_3}\ket{x_1, x_2, x_3}$, and a Hadamard on the target on both sides turns $\CCZ$ into a Toffoli gate. A Hadamard gate uses only the first Clifford position, and unused positions are identities.
    \item \emph{Measurements.} There is one measurement per gate position, in addition to the initial measurement, which prepares an encoded all-zero state, and the final readout.
\end{itemize}

\paragraph{Instruction Circuits.} For each measurement instruction $i$ of \cref{con:4}, there is a public classical circuit $\cM_i$ that outputs an auxiliary preparation together with a list of observables. The instruction $i = 1$ initializes, the instruction $i = J$ reads out, and each instruction $1 < i < J$ implements the gate position $j = i - 1$. The circuit $\cM_i$ has the following inputs.
\begin{itemize}
    \item A private string $\theta = (D, G_1, \dots, G_{L+1})$, which consists of the computation and the secret real Cliffords. Here, $G_1$ encodes the initial state, every gate position consumes one more Clifford for its output, and $G_{L+1}$ acts just before the final readout.
    \item The index $u$. For a valid index, a universal circuit evaluates $C_u = D(u)$ within the public bounds. For an invalid index, $\cM_i$ uses one fixed padded circuit with the all-zero input.
    \item The preceding outcomes $y_{<i}$.
\end{itemize}
The circuit $\cM_i$ is constructed from the public size bounds alone. Moreover, the rules of \cref{con:4} define a valid measurement also on a prefix of outcomes that has probability $0$ in the ideal execution. Thus, the circuits $\cM_i$ are fixed before any input is known. They form the public description $\desc$ that is given to the adaptive protocol (\cref{sec:8}).

\paragraph{Public Dimensions.} Each instruction has a data width $m_i$, a bound $\bar{r}_i$ on the auxiliary qubits, a bound $\bar{s}_i$ on the number of observables and an outcome length $\ell_i$. These are
\begin{equation*}
    (m_i, \bar{r}_i, \bar{s}_i, \ell_i) =
    \begin{cases}
        (N, 0, N, N) & \text{at an endpoint,} \\
        (2N, 0, 2N, 2N) & \text{at a Clifford position,} \\
        (2N, 3, 2N+3, 2N+3) & \text{at a $\CCZ$ position.}
    \end{cases}
\end{equation*}
At an endpoint, there is one observable per wire on one register of $N$ qubits. A gate position acts on two registers and performs a Bell measurement on each pair of corresponding wires, which gives the signs of $Z \otimes Z$ and $X \otimes X$. A $\CCZ$ position has three more observables, one for each auxiliary qubit. We keep these three observables also when the $\CCZ$ position is idle, in order to hide where the Toffoli gates are.

\paragraph{The Algorithms.} We now give the three algorithms of the protocol. The honest prover prepares $L + 1$ maximally entangled pairs $(B_{j-1}, A_j)$, each with two halves of $N$ qubits, and it measures them with the prover of \cref{con:3}.

\begin{constructionbox}{Setting up sampling}{con:1}{\setup(1^\lambda, D)}
\begin{boxsteps}
    \item Draw $L + 1$ independent hidden real Cliffords $G_1, \dots, G_{L+1}$ on $N$ wires with the sampler of \cref{lem:5}.
    \item Set $\theta = (D, G_1, \dots, G_{L+1})$. Run the setup of \cref{con:3} on $(1^\lambda, \desc, \theta)$ with the public dimensions above, and let $(\pk', \sk')$ be its output.
    \item \kw{Return} the public key $\pk = \pk'$ and the secret key $\sk = (\sk', \spec, \theta)$.
\end{boxsteps}
\end{constructionbox}

\begin{continuationbox}{con:1}{Producing a sampling proof}{\Prove(\pk, u)}
\begin{boxsteps}
    \item For $j = 1, \dots, L + 1$, prepare independently on $(B_{j-1}, A_j)$ the state $2^{-N/2} \sum_{x \in \zo^N} \ket{x, x}$.
    \item Run the prover of \cref{con:3} on $(\pk, u)$ and on the registers $B_0$, $(A_1, B_1)$, \dots, $(A_L, B_L)$ and $A_{L+1}$, in this order. Extract the fresh coins $\zpr$ and the replies $r_1, \dots, r_J$ from its message.
    \item \kw{Return} the proof $\pi = (\zpr, r_1, \dots, r_J)$, which is sent together with $u$.
\end{boxsteps}
\end{continuationbox}

\begin{continuationbox}{con:1}{Verifying and reading the sample}{\ver(\sk, u, \pi)}
\begin{boxsteps}
    \item Check $u$ with $\spec$. Parse the proof as $\pi = (\zpr, r_1, \dots, r_J)$, where the field lengths and the reply formats are those of \cref{con:3}. If the index is invalid or the parsing fails, \kw{return} $(0, \bot)$.
    \item With the secret key $\sk'$ of \cref{con:3}, verify $(u, \zpr, r_1, \dots, r_J)$. That is, reconstruct the addresses, decode the replies, and obtain the bit $\pass$, which is the conjunction of all calibration checks, together with the whole outcome string.
    \item Let $(v, w) \in \zo^n \times \zo^t$ be the last outcome. If $\pass = 0$ or $w \neq 0^t$, \kw{return} $(0, \bot)$.
    \item Compute $C_u = D(u)$ with the computation $D$ from $\theta$. Let $o$ consist of the bits of $v$ on the output wires listed by $C_u$, in the listed order. \kw{Return} $(1, o)$.
\end{boxsteps}
\end{continuationbox}

In the rest of this part, we explain three aspects of the construction, and we then show that it is efficient.

\paragraph{Addresses and Updates.} The public key $\pk$ contains $1^\lambda$, the description $\desc$ and the obfuscated query and update programs of \cref{con:3}. We call the input of a query program an \emph{address}. The first address is $(u, \zpr)$, where $\zpr$ is a uniformly random string that the prover picks. From this address and the first reply, the update programs compute an encrypted first outcome, which is appended to $(u, \zpr)$ to form the second address. In general, after any measurement $i < J$, the updates encrypt all outcomes through position $i$. In the notation of \cref{con:3}, the public levels of updates run from $K$ down to $0$. The update at level $K$ decodes an outcome from the reply $r_i$ and appends it to the preceding outcomes, which form the empty string at $i = 1$. The other updates shorten the ciphertext until it fits into the next address. For this, the encryption is short in the sense of \cref{def:2}, that is, the ciphertext of each bit is no longer than the encryption parameter.

\paragraph{The Proof.} The honest prover obtains one classical reply $r_i$ per measurement. The proof consists of the coins $\zpr$ and exactly one reply for each query, with the public formats and lengths that \cref{con:3} prescribes and no extra bits. The prover does not send the ciphertexts, since the verifier can redo the updates. The verifier decodes all replies and checks the \emph{calibration} at each measurement, which is a consistency check on auxiliary results that we introduce in \cref{sec:6}. Thus, a well-formed proof at a valid index is accepted if and only if all calibrations succeed and the check string is zero.

\paragraph{Decoding the Output.} The pair $(B_{j-1}, A_j)$ links instruction $j$, which measures $B_{j-1}$, to instruction $j + 1$, which acts on $A_j$, although the two instructions use disjoint registers. At the end of the ideal execution, the last gate position, which is a Clifford position, teleports the output to $A_{L+1}$. This register then differs from the desired output by the Clifford $G_{L+1}$ followed by a Pauli that is fixed by the final Bell outcome. Instruction $J$ undoes both before it reads the data string $v$ and the check string $w$.

Hence, the verifier needs the last Bell outcome. It takes this outcome from the prefix that it reconstructs from the submitted coins and replies. That is, starting at the address $(u, \zpr)$, it reruns the public updates on the replies that it received. At every address, the secret key gives back the instruction and the randomness of the query program (\cref{sec:9-1}). The verifier thus recovers the matching decoder, and it obtains $(v, w)$ without relying on outcomes that the prover reports.

\paragraph{Efficiency.} The width of the registers and the number of pairs are linear in the padded circuit size and in $\lambda$. Preparing a pair takes one Hadamard gate and one controlled bit flip per qubit of a half. The sampler of \cref{lem:5} and the instruction circuits of \cref{con:4} run in polynomial time, and the public dimensions are polynomially bounded. With the parameters of \cref{sec:9-2}, \cref{con:3} runs in polynomial time as well. Therefore, all three algorithms are efficient, and the proof has polynomial length.

\subsection{Proof of \texorpdfstring{\cref{thm:5}}{the Main Theorem}}\label{sec:5-1}
In this section, we prove \cref{thm:5}. Simultaneous completeness follows from \cref{thm:8}, which we prove in \cref{sec:11}, and adaptive soundness follows from the comparison theorem (\cref{thm:9}), which we prove in \cref{sec:12}.

\paragraph{Overview of the Proof.} For the honest prover, we compare the protocol with the ideal teleportation of \cref{con:4}. There, both checks always pass, and the designated bits of $v$ have the law $\cD_{C_u}$. By the simultaneous completeness of the adaptive measurements (\cref{def:6,thm:7}), outside one exceptional set of keys, the joint law of the calibration bit and of all outcomes is negligibly close to the ideal one for every valid index $u$. This is the content of \cref{thm:8}.

For an arbitrary efficient prover with its advice, we count the event that the prover picks a given index, every calibration succeeds, and the verifier decodes a given sequence of outcomes. The proof of \cref{thm:9} has the following steps.
\begin{enumerate}
    \item \emph{Uniform Cliffords.} We exchange the sampled Cliffords for independent uniform ones (\cref{lem:5}). We do this in the actual experiment, before we introduce the multilinear forms of \cref{def:6}. This order matters because those forms need not have bounded norm.
    \item \emph{One form per index.} We apply \cref{thm:7} with the constant view test $B \equiv 1$. For each valid index $u$, this gives one multilinear form $\Lambda_u$, which is the same for every choice of the secret Cliffords. Its value at the tuple of measurement effects is close to the joint probability. Here, the error is the total absolute error over all indices and outcome sequences, and every check string $w$ is retained in this sum. Each of the first two steps costs at most $1/32$ of the error bound of \cref{thm:5} (\cref{sec:12-2}).
    \item \emph{Two laws of the readout.} After the average over the uniform Cliffords and the sum over the earlier outcomes, each index is left with a signed combination of two laws of the readout (\cref{sec:12-2}). The \emph{ideal law} is given by the computation wires of $C_u$ together with $w = 0^t$. The \emph{uniform law} puts equal weight on every pair $(v, w)$.
    \item \emph{The zero check.} Resampling keeps the accepted mass of every index, and thus the ideal term cancels in the comparison. On the readouts with $w \neq 0^t$, only the uniform term and the approximation error are left, whereas the actual probability of those readouts is at most $1$. The fraction of uniform strings that fail the check is larger than $1/2$. Hence, the sum of the absolute uniform coefficients is less than $4$ (\cref{sec:12-3}). The fraction that passes the check is $2^{-t} = \frac{1}{16} \cdot 2^{-\lambda}$. Thus, the passing uniform terms contribute less than $1/4$ of the target error, and the approximation error adds at most $1/16$ of it.
\end{enumerate}

\begin{proof}[Proof of \cref{thm:5}]
The efficiency of \cref{con:1} was shown above, and the protocol is non-interactive and classically verifiable by construction. Fix an admissible computation $D$.

\emph{Simultaneous completeness.} We apply \cref{thm:8}. Its hypotheses hold, since the bounds in $\spec$ are polynomial, the honest prover prepares the same pairs independently of the setup, and the primitives are those assumed in \cref{thm:8}. Thus, with overwhelming probability over the setup, the key pair has the following property. Uniformly over the valid indices $u$, the honest rejection probability and the conditional distance of the output from $\cD_{C_u}$ are negligible.

\emph{Adaptive soundness.} We apply \cref{thm:9} with $D' = D$, the same specification, the same prover and advice in both executions, and the constant view test $B \equiv 1$. Note that the prover, the advice and the test fit one polynomial size bound. \Cref{thm:9} compares two computations $D, D'$ through a test $B$ of the view alone, in terms of the masses
\begin{equation*}
    a_D^B(u, o) = \Pr_D[U = u,\, d = 1,\, O = o,\, b_B = 1], \qquad a_{D'}^B(u) = \Pr_{D'}[U = u,\, d = 1,\, b_B = 1],
\end{equation*}
which refer to the first and the second execution, respectively. Dropping the constant bit $b_B = 1$ leaves exactly the two accepted masses $a_u(o)$ and $a_u$ of the second item. Hence, the first inequality of \cref{thm:9} gives the displayed bound for all sufficiently large $\lambda$.

It remains to observe that this bound is the whole statistical distance in \cref{exp:7}. Indeed, the two branches use the same computation and prover, and thus they have the same law of the parsed index and the verdict. Moreover, resampling preserves every rejected triple $(U, 0, \bot)$, including those with an invalid or missing index. Therefore, the left-hand side of the second item is the statistical distance between the two branches of \cref{exp:7}. Finally, taking $D$ to be the identity on valid circuit descriptions gives the case of public sampling.
\end{proof}

\subsection{Other Gate Sets}\label{sec:5-2}
In this section, we extend the sampling guarantee from Hadamard and Toffoli gates to an arbitrary fixed finite set of unitary gates with efficiently computable entries, while keeping the joint error $2^{-\lambda}$. The result is \cref{claim:compile}.

\paragraph{Overview.} It is well known that Hadamard and Toffoli gates are universal~\cite{Shi03}. We need something more specific, namely a classical compiler that is efficient, that reaches an exponentially small error, and that keeps the chosen index. The only property of the gates that we use is that a gate can be approximated to $b$ bits of precision in time $\poly(b)$. We proceed in three steps.
\begin{enumerate}
    \item We encode complex amplitudes on real wires (\cref{claim:real}), and we pad the resulting real gates to a common arity (\cref{claim:arity}).
    \item We synthesize the padded gates from reflections that Hadamard and Toffoli gates implement exactly (\cref{claim:reflections}). For this, we show that the products of pairs of these reflections are dense in the special orthogonal group (\cref{claim:dense}).
    \item We account for the two sampling errors, of the verification and of the compilation (\cref{claim:compile}).
\end{enumerate}

\paragraph{Step 1: Real Gates.} We first remove complex amplitudes with one extra qubit.

\begin{claim}[Encoding Complex Amplitudes on Real Wires]\label{claim:real}
Consider a circuit of unitary gates whose input is a computational basis state. Add one extra qubit that is initially $0$ and that is shared by all gates. Then every gate can be replaced by a real orthogonal matrix that acts on the wires of the gate and on the extra qubit. Measuring the designated outputs of the new circuit, while ignoring the extra qubit, gives exactly the original output distribution.
\end{claim}
\begin{proof}
We write the amplitude vector as two real blocks. The value $0$ of the extra qubit marks the real part, and the value $1$ marks the imaginary part. A computational basis input has zero imaginary part. A gate $A + iB$ with real matrices $A, B$ is replaced by the block matrix
\begin{equation*}
    \begin{pmatrix} A & -B \\ B & A \end{pmatrix},
\end{equation*}
This matrix is orthogonal because $A + iB$ is unitary. Further, it acts on the stacked vector of real and imaginary parts exactly as the complex gate acts on the amplitudes. Finally, ignoring the extra qubit adds the squares of the real and imaginary parts of each amplitude, which gives the original probabilities.
\end{proof}

\begin{claim}[Common Arity]\label{claim:arity}
For a fixed finite set of unitary gates that are represented as in \cref{claim:real}, one can add idle wires so that all the resulting real gates have a common arity $\rgate \geq 3$ that depends only on the gate set, and each padded gate has determinant $1$.
\end{claim}
\begin{proof}
Let $\rgate$ be the maximum of $3$ and one plus the largest arity among the real gates. Tensoring a real orthogonal gate with the identity on a single qubit squares its determinant, which thus becomes $1$ whatever its sign was, and further identity factors keep the determinant at $1$.
\end{proof}

\paragraph{Step 2: Reflections.} The padded gates act on a real space of dimension $\drot = 2^{\rgate}$. We generate rotations of this space from pairs of reflections that can be implemented exactly. Here, a reflection changes the sign of a single computational basis vector or of the uniform superposition.

\begin{claim}[Available Reflections]\label{claim:reflections}
Let $\rgate \geq 3$ and $\drot = 2^{\rgate}$, let $e_i$ be the computational basis vectors, and let $\sunif = \drot^{-1/2} \sum_i e_i$. For every $v \in \{e_i\}_i \cup \{\sunif\}$, the reflection $R_v = I - 2 v v^\tp$ is implemented exactly by Hadamard and Toffoli gates, with temporary basis bits that are restored at the end.
\end{claim}
\begin{proof}
We first consider the phase flip at one basis vector $e_i$. Whenever a bit flip $X$ is needed, we use two bits that are initialized to $1$ as the controls of a Toffoli gate. To test reversibly whether the data label equals $i$, we complement the bits at the zero positions of $i$. We then test for the all-ones string by a chain of Toffoli gates with fresh zero targets, which computes the conjunction. We apply $Z = HXH$ to the final target, where the central flip uses the same two controls, and we undo the chain and the complements. All temporary bits are restored, and only $e_i$ changes its sign.

For the reflection $R_{\sunif}$, we conjugate the reflection at the all-zero data label by Hadamard gates on the $\rgate$ data wires only. These gates map $\ket{0 \cdots 0}$ to $\sunif$, and they leave the controls and the workspace in their basis states.
\end{proof}

Each reflection has determinant $-1$, and thus the products of two reflections lie in the special orthogonal group. By \cref{claim:arity}, it suffices to approximate every element of $SO(\drot)$.

\begin{claim}[Density]\label{claim:dense}
For $\drot = 2^{\rgate}$ with $\rgate \geq 3$, the pairwise products of the reflections of \cref{claim:reflections} generate a dense subgroup of $SO(\drot)$.
\end{claim}
\begin{proof}
Let $\cG$ be the closure of the group of even products of these reflections. We show in three steps that $\cG = SO(\drot)$.

\emph{Rotations through the uniform vector.} The product $R_{e_i} R_{\sunif}$ rotates the plane spanned by $e_i$ and $\sunif$ and fixes its orthogonal complement. The inner product of $e_i$ and $\sunif$ is $1/\sqrt{\drot}$. Hence, by the double-angle formula, the rotation angle $\varphi$ satisfies $2\cos\varphi = 4/\drot - 2$, which is a rational number that is not an integer when $\rgate \geq 3$. Now, if $\varphi/\pi$ were rational, then $e^{i\varphi}$ would be a root of unity, and $e^{i\varphi} + e^{-i\varphi}$ would be an algebraic integer. However, a rational algebraic integer is an integer. Hence, $\varphi/\pi$ is irrational, and the powers of $R_{e_i} R_{\sunif}$ are dense in the circle of rotations of this plane.

\emph{Coordinate rotations.} For vectors $v, w$, let $A(v, w) = v w^\tp - w v^\tp$. The matrix $B_i = A(e_i, \sunif)$ is skew-symmetric, it is non-zero on the plane above and zero on its complement. By the previous step, $\exp(t B_i) \in \cG$ for all real $t$. Now, the set of skew-symmetric matrices $B$ with $\exp(tB) \in \cG$ for all $t$ is a real vector space. Indeed, it is closed under scalar multiples by rescaling $t$. It is closed under sums by the product formula $\exp(t(B + C)) = \lim_{p \to \infty} \left( \exp(tB/p)\exp(tC/p) \right)^p$ and the closedness of $\cG$. Moreover, conjugation by a single reflection $R_{e_j}$ with $j \neq i$ maps even products to even products and thus preserves $\cG$. So the conjugated generator $R_{e_j} B_i R_{e_j}$ lies in this space as well. Observe that $R_{e_j}$ fixes $e_i$ and maps $\sunif$ to $\sunif - 2e_j/\sqrt{\drot}$. Hence, the space contains
\begin{equation*}
    B_i - R_{e_j} B_i R_{e_j} = A(e_i, \sunif) - A\left(e_i,\ \sunif - \tfrac{2}{\sqrt{\drot}}\, e_j\right) = \tfrac{2}{\sqrt{\drot}}\, A(e_i, e_j),
\end{equation*}
and thus $\cG$ contains every rotation of the plane spanned by $e_i$ and $e_j$.

\emph{Eliminating columns.} It remains to recall that coordinate rotations generate $SO(\drot)$. Given a matrix in $SO(\drot)$, we multiply it from the left by coordinate rotations, and we reduce its columns one after the other to the standard basis. Once the first $i - 1$ columns are $e_1, \dots, e_{i-1}$, the $i$-th column is supported on the axes $i, \dots, \drot$ by orthogonality. For each $j > i$, a rotation in the plane of the axes $i$ and $j$ moves the two corresponding entries to their norm and $0$. The earlier columns and the entries that were eliminated before remain unchanged. This gives $e_i$ in column $i$ for all $i < \drot$, and the determinant $1$ then forces the last column.
\end{proof}

\paragraph{Synthesis.} We now invoke the algorithmic Solovay--Kitaev theorem for connected semisimple real Lie groups~\cite{Kup23}. The group $SO(\drot)$ qualifies for the fixed dimension $\drot \geq 8$. The generating set of \cref{claim:dense} is finite, closed under inverses and has efficiently computable entries. By density and compactness, a finite net of words that is accurate to the constant required by the theorem can be fixed once and for all. Thus, for a target gate with efficiently computable entries, an operator-norm error $\eps$ is reached in time $\poly(\log(1/\eps))$. Moreover, each letter of the resulting word has an exact implementation of constant size by \cref{claim:reflections}.

\paragraph{Step 3: Verification after Compilation.} We split the error budget equally between verification and compilation. Let $\dcomp = 2^{-\lambda - 1}$. For a circuit with $\sgate > 0$ gates, we approximate each padded real gate up to operator-norm error $\dcomp/\sgate$, and we leave the empty circuit as it is.

\begin{claim}[Error after Compilation]\label{claim:compile}
Assume the primitives of \cref{thm:5}. Consider the model of \cref{sec:4} with one change: the gate alphabet of the sampling circuits is a fixed finite set of unitary gates with efficiently computable entries. Identity gates are allowed for padding, and the indices, the public validity predicate and the output conventions are kept. Then, for every admissible computation $D$, there is a polynomial-time compilation to Hadamard, Toffoli and identity gates, index by index, with the following property. Running the verification of \cref{con:1} on the compiled circuits at security parameter $\lambda + 1$ satisfies \cref{def:3} for the original circuits, with joint statistical error at most $2^{-\lambda}$.
\end{claim}
\begin{proof}
We bound the accuracy at a fixed index, we then verify the compiled circuits, and finally we return to the original circuits.

\emph{Accuracy at a fixed index.} Replacing one orthogonal gate by its approximation moves the state vector by at most $\dcomp/\sgate$ in Euclidean norm, since the other gates have norm $1$. By a telescoping sum over the $\sgate$ gates, the final state vectors differ by at most $\dcomp$. This bounds the trace distance between the two pure states, and hence the statistical distance between the laws of the designated outputs. For the empty circuit, the distance is $0$.

\emph{Verification of the compiled circuits.} At this precision, the compilation runs in polynomial time, and all padded compilations fit one polynomial size bound. The map that sends an index $u$ to the compilation of $D(u)$ has polynomial size, since it evaluates $D$ and then compiles. We keep the original index $u$ even when two circuits compile to the same circuit. Indeed, after merging indices, opposite discrepancies in the two accepted distributions could cancel without being seen. The compiled map is admissible for the gate set of Hadamard, Toffoli and identity gates. Hence, \cref{thm:5} at parameter $\lambda + 1$ gives a joint error of at most $2^{-\lambda - 1}$ relative to the compiled targets.

\emph{The error for the original circuits.} We now replace the compiled targets by the original ones in the resampling branch of \cref{exp:7}. This changes neither the verdict nor the index. At an index $u$, it costs at most $a_u \cdot \dcomp$, where $a_u = \Pr[U = u,\, d = 1]$ in the compiled execution. Since the events for different indices are disjoint, the triangle inequality bounds the total error by
\begin{equation*}
    2^{-\lambda - 1} + \sum_u a_u\, \dcomp \leq 2^{-\lambda - 1} + \dcomp = 2^{-\lambda}.
\end{equation*}
For completeness, on the same good keys the honest rejection probability is unchanged. The conditional distance grows by at most $\dcomp$ at each valid index. Thus, both remain negligible.
\end{proof}

\paragraph{Sampling Problems with an Accuracy Parameter.} The target in \cref{claim:compile} is the distribution of the requested circuit. Suppose that, at an index $u$, this circuit approximates a desired distribution within $\delta_u \leq \delta$. Then replacing the target by the desired distribution on resampling costs at most $\sum_u a_u \delta_u$. Since the total accepted mass is at most $1$, the joint error is at most $2^{-\lambda} + \delta$. This holds also when the index is chosen after the setup.

\clearpage
\part{Hidden Measurements}
\section{Hidden Cubic Measurements}\label{sec:6}
In this section, we present the hidden cubic measurement. In this protocol, a classical verifier makes a quantum prover measure a cubic phase that stays hidden from the prover. The protocol and the core of its analysis are due to Cakan~\cite{Cakan}. Here, we package them at fixed public dimensions, we bound the running time of a search in the query generation, and we choose the parameters (\cref{lem:1}).

\paragraph{The Ideal Cubic Measurement.} We label a computational basis state by $\omega = (\iota, x) \in \F_2^m \times \F_2^r$, where $\iota$ consists of $m$ data bits and $x$ of $r$ auxiliary bits. Let $f$ be a multilinear polynomial of degree at most $3$ in these $m + r$ bits. The \emph{cubic phase} of $f$ is the diagonal operator
\begin{equation*}
    U_f \ket{\omega} = (-1)^{f(\omega)} \ket{\omega}.
\end{equation*}
The ideal measurement appends $r$ copies of $\ket{+} = H\ket{0}$ to the data, applies $U_f$, and measures all $m + r$ qubits in the Hadamard basis. It returns an outcome $Y \in \F_2^{m+r}$ together with a bit $\pass = 1$. In the protocol below, this bit records whether a consistency test on the reply succeeds. We allow an arbitrary joint input $\rho_{\regD\regR}$ of the data register $\regD$ and a reference register $\regR$. Let $V_+$ be the isometry $\ket{\psi} \mapsto \ket{\psi} \otimes \ket{+}^{\otimes r}$, let $\Piplus = \dyad{+}$, and let $\ket{y_H} = H^{\otimes (m+r)}\ket{y}$. Then the ideal measurement returns
\begin{equation}\label{eq:cub-ideal}
    (\pass, Y) = (1, y) \quad \text{with effect} \quad E_y = V_+^\herm\, U_f \dyad{y_H}\, U_f\, V_+,
\end{equation}
and the unnormalized state that it leaves on $\regR$ at the output $(1, y)$ is $\tr_{\regD}[(E_y \otimes I)\rho_{\regD\regR}]$.

\paragraph{Parities.} A \emph{direction} $\delta \in \F_2^{m+r}$ selects a subset of the outcome bits. The sign $(-1)^{\delta \cdot Y}$ is the outcome of $Z^\delta$ after the final Hadamard gates, that is, the outcome of $X^\delta$ just before them. Hence, on the data and the appended plus qubits, this sign is the outcome of the observable
\begin{equation}\label{eq:cub-parity}
    U_f X^\delta U_f = X^\delta\, U_{\Delta_\delta f}, \qquad \Delta_\delta f(\omega) = f(\omega + \delta) + f(\omega).
\end{equation}
Thus, only the derivative $\Delta_\delta f$ of $f$ matters for a given direction $\delta$. In particular, a constant that is added to $f$ has no effect, whereas the constant term of $\Delta_\delta f$ fixes the overall sign of the observable.

\paragraph{Queries and Replies.} We use the following syntax, which is shared with \cref{sec:7}. A private measurement description $\cM$, which here is the polynomial $f$, is fixed together with public parameters. These consist of the dimensions, the security parameter $\lambda$ and a precision $\eta$, which governs the accuracy of the hiding and of the parity bounds. We leave the public parameters implicit in the algorithms.
\begin{itemize}
    \item $\algQuery(\cM)$ is a randomized classical algorithm that outputs a public query $q$ and a private decoding key $\kdec$.
    \item $\algRespond(q, \regD)$ is the algorithm of the honest prover, which acts on the data register $\regD$ and outputs a classical reply $\rans$.
    \item $\algDecode(\kdec, \rans)$ is a deterministic classical algorithm that outputs a calibration bit and an outcome.
\end{itemize}
From the reply, the verifier thus decodes an outcome, and it tests the consistency of certain decoded bits. We call this test the \emph{calibration}.

\paragraph{The Two Experiments.} The first experiment concerns a distinguisher $\cT$ that sees only the query. The second concerns a responder $\cR$ that outputs a reply together with an extra bit $\beta$, which we call the \emph{flag}. The advice of $\cT$ is the same in the two branches of \cref{exp:9}, and the advice of $\cR$ is the same for all descriptions in \cref{exp:10}. All estimates hold uniformly over all sufficiently large $\lambda$, once a polynomial size bound is fixed.

\begin{experimentbox}{Hiding the measurement}{exp:9}{(\cM_0, \cM_1, b, \cT)}
\begin{boxsteps}
    \item For the descriptions $\cM_0, \cM_1$ with the same public parameters, sample $(q, \kdec) \samp \algQuery(\cM_b)$.
    \item \kw{Return} $\cT(q)$.
\end{boxsteps}
\end{experimentbox}

\begin{experimentbox}{Decoding a flagged reply}{exp:10}{(\cM, \cR)}
\begin{boxsteps}
    \item Sample $(q, \kdec) \samp \algQuery(\cM)$.
    \item Run $(\rans, \beta) \samp \cR(q)$.
    \item If $\rans$ fails the public format check of \cref{sec:6-1}, replace every field of $\rans$ by zeros of the prescribed width and set $\beta = 0$.
    \item Compute $(\pass, Y) = \algDecode(\kdec, \rans)$.
    \item \kw{Return} $(\pass, Y, \beta)$.
\end{boxsteps}
\end{experimentbox}

The advantage in \cref{exp:9} is $|\Pr[\cT = 1 \mid b = 0] - \Pr[\cT = 1 \mid b = 1]|$. The two descriptions must have the same public dimensions, because the length of the query $q$ may depend on them. We note three points about \cref{exp:10}.
\begin{itemize}
    \item The field lengths and the padding of the reply are checked publicly before decoding, and the verifier never needs the flag $\beta$.
    \item A malformed reply has its flag cleared. Hence, it contributes $0$ to every expectation that is weighted by the flag.
    \item A well-formed reply that fails the calibration keeps both its flag and its outcome $Y$. This allows us to compare parity signs before the calibration check is imposed.
\end{itemize}

\paragraph{The Four Guarantees.} We now list four properties of a protocol $(\algQuery, \algRespond, \algDecode)$ that we use here and in \cref{sec:7}. In all of them, the measured data is discarded and the reference is kept.
\begin{enumerate}
    \item\label{it:cub-honest} \emph{Honest execution with a reference.} For any input that is possibly entangled with an arbitrary reference $\regR$, in the honest execution the state of $(\pass, Y, \regR)$ is negligibly close in trace distance to the ideal one. The bound is uniform over the inputs and the descriptions.
    \item\label{it:cub-lengths} \emph{Fixed lengths of query and reply.} The length of the query $q$ and the prescribed length of the reply $\rans$ depend only on the public dimensions, on $\lambda$ and on $\eta$.
    \item\label{it:cub-total} \emph{Total decoding.} The decoder is deterministic, and on each reply of the prescribed format it outputs a calibration bit and a complete outcome, also when $\pass = 0$. The replacement rule of \cref{exp:10} extends it to malformed replies.
    \item\label{it:cub-hiding} \emph{Query hiding.} The advantage in \cref{exp:9} is at most $2^{-\eta}$ for all efficient quantum distinguishers and all pairs of descriptions that obey the same public bounds.
\end{enumerate}

\paragraph{Correlations.} For a responder in \cref{exp:10}, we count a parity sign as $0$ unless the flag is $1$ and the calibration succeeds. We call the expectation of the resulting quantity a \emph{correlation}. The following lemma states that, once the public parameters are fixed, a single real symmetric matrix on the data predicts every correlation through the ideal observable of \cref{eq:cub-parity}.

\begin{lemma}[Hidden Cubic Measurements \cite{Cakan}]\label{lem:1}
Assume that a two-round $\OSP$ scheme exists. Fix a data width $m \geq 1$, an auxiliary width $r \geq 0$ and a precision $\eta > 0$, all polynomially bounded in $\lambda$. Then there is an efficient protocol for the ideal cubic measurement of every multilinear $f : \F_2^{m+r} \to \F_2$ of degree at most $3$ such that the following hold.
\begin{enumerate}
    \item The protocol satisfies the four guarantees above.
    \item For each polynomial size bound and all sufficiently large $\lambda$, for every responder $\cR$ with a bit flag in \cref{exp:10} whose size, including its fixed advice, is within that bound, there is a single real symmetric $2^m \times 2^m$ matrix $W$ such that, for every such $f$ and every direction $\delta \in \F_2^{m+r}$,
    \begin{equation}\label{eq:cub-common}
        \left| \E_f\left[ \beta \cdot \ind\{\pass = 1\} \cdot (-1)^{\delta \cdot Y} \right] - \tr\left[ \left( W \otimes \Piplus^{\otimes r} \right) U_f X^\delta U_f \right] \right| \leq 2^{-\eta},
    \end{equation}
    where $\E_f$ denotes the expectation in \cref{exp:10} with the description $f$.
\end{enumerate}
\end{lemma}

\begin{corollary}[Hidden Cubic Measurements from $\LWE$]\label{cor:4}
Under the $\LWE$ assumption of \cref{sec:3-4}, there is a hidden cubic measurement protocol that satisfies the four guarantees and the common matrix bound of \cref{lem:1}.
\end{corollary}
\begin{proof}
The $\OSP$ scheme is supplied by \cref{thm:4}.
\end{proof}

We make three remarks on \cref{lem:1}.
\begin{itemize}
    \item \emph{The matrix depends only on the responder.} The matrix $W$ may vary with the responder and its advice, but it depends neither on the polynomial nor on the direction.
    \item \emph{The matrix need not be a state.} In \cref{sec:7}, we expand the effect of a joint outcome into Paulis on the data, which is a linear combination. Tracing both sides against $W$ then expresses the predicted weight of the outcome through the predictions for single signs. This removes $W$ altogether.
    \item \emph{The public dimensions are fixed.} Suppose that two auxiliary blocks of widths $\bar{r}$ and $\bar{s}$ are reserved for a family of polynomials. Then $V_+$ appends $\bar{r} + \bar{s}$ plus states even for a polynomial that ignores one of the blocks. Hence, all the measurements of the family are compared with the same matrix.
\end{itemize}

The section is organized as follows. In \cref{sec:6-1}, we describe the protocol and state the three facts that we import from~\cite{Cakan}. In \cref{sec:6-2}, we prove \cref{lem:1}.

\subsection{The Measurement Protocol}\label{sec:6-1}
In this section, we describe the hidden cubic measurement protocol. We proceed in three parts. First, we recall how one gate is hidden (\cref{clm:cub-gate}). Second, we specify the phase that is implemented, and we give the three algorithms. Third, we state the two bounds on parities (\cref{clm:cub-before,clm:cub-after}).

\subsubsection*{Part 1: The Encrypted Gate}

\paragraph{Main Idea.} It is public which triples of qubits are used by gates. What is hidden for each triple is whether a $\CCZ$ gate is applied. That is, the phase $(-1)^{\sigma v_1 v_2 v_3}$ is applied to the label $v \in \F_2^3$ of the triple, for a secret control bit $\sigma$. The encrypted $\CCZ$ protocol of Cakan~\cite{Cakan} encodes $\sigma$ in the bases in which two further triples of qubits are measured.
\begin{itemize}
    \item If $\sigma = 0$, the first triple is measured in the computational basis and the second in the Hadamard basis.
    \item If $\sigma = 1$, the two bases are interchanged.
\end{itemize}

\paragraph{Keys.} To hide these bases, the verifier makes six independent runs of the $\OSP$ sender at parameter $\kappa$, one per position. It uses the basis $\sigma$ at the first three positions and the basis $1 - \sigma$ at the last three. The six messages form the \emph{evaluation key} of the prover, which thus obtains one $\OSP$ qubit per position. The decoding key consists of $\sigma$ and the six $\OSP$ secrets. The public field widths are the same for both values of $\sigma$.

\paragraph{The Initial Phase.} Let $\chigate(z) = (z_2 z_3,\, z_1 z_3,\, z_1 z_2)$ for $z \in \F_2^3$. On an input label $v$, the prover applies the isometry
\begin{equation*}
    \ket{v} \mapsto 2^{-3/2} \sum_{z \in \F_2^3} (-1)^{v \cdot \chigate(z)} \ket{v}\ket{z}\ket{z + v},
\end{equation*}
which prepares a superposition of pairs $(z, z + v)$ on the two added triples. Let $t$ be the outcome of the computational-basis measurement. Then $z = t + \sigma v$, and the triple that is measured in the Hadamard basis holds $t + v$ for either value of $\sigma$. Thus, the Hadamard measurement contributes a phase that is linear in $v$ up to a constant. The cubic term comes from the initial phase, through the identity
\begin{equation*}
    v \cdot \chigate(t + v) + v \cdot \chigate(t) = v_1 v_2 v_3,
\end{equation*}
This identity holds because the terms that mix $v$ and $t$ cancel in pairs, and the cubic term in $v$ occurs three times.

\paragraph{The Gate Reply.} The prover runs the honest $\OSP$ receiver six times. It pairs every added qubit with its $\OSP$ qubit and performs a Bell measurement on each pair, while it keeps the input triple. For each position, it returns the $\OSP$ reply, then the sign bit of $Z \otimes Z$, and then the sign bit of $X \otimes X$, where $0$ stands for the sign $+1$.

\paragraph{Decoding a Gate.} At a position with basis $0$, the decoder adds the $Z \otimes Z$ bit to the bit of the $\OSP$ decoder, and at a position with basis $1$, it adds the $X \otimes X$ bit. Indeed, on an ideal $\OSP$ qubit $H^b\ket{s}$, the corresponding Pauli has the sign $(-1)^s$, and thus the sum recovers the outcome on its partner. The other Bell bit plays no role in the decoding, but it belongs to the reply. For each basis $b \in \zo$, the decoder collects the decoded outcomes of the three positions with basis $b$ in a triple $a^{(b)}$, in the order of the input qubits. The correction is
\begin{equation*}
    e = a^{(1)} + \chigate\left(a^{(0)}\right),
\end{equation*}
which is defined for arbitrary replies, since the $\OSP$ decoder always returns a bit. In the ideal case, $t = a^{(0)}$ fixes $z = t + \sigma v$. After accounting for $\CCZ^\sigma$, the initial phase contributes $v \cdot \chigate(t)$, and the Hadamard measurement contributes $a^{(1)} \cdot (t + v)$. Up to the constant $a^{(1)} \cdot t$, their sum is $e \cdot v$.

\paragraph{The Single-Use Guarantee.} We compare the evaluation by the honest prover with an ideal evaluation. The ideal evaluation samples a \emph{complete} gate reply, which consists of six receiver replies and twelve Bell bits. It then applies the selected gate, corrected as this reply dictates. We compare the joint states of the transcript, the keys, the output and a reference.

\begin{claim}[Encrypted $\CCZ$ \cite{Cakan}]\label{clm:cub-gate}
Assume a two-round $\OSP$ scheme with correctness error $\epscorr$ whose advantage in \cref{exp:1} is at most $\epsosp$ through size $\sosp$. Then the encrypted evaluation of $\CCZ^\sigma$ described above is efficient and satisfies the following.
\begin{enumerate}
    \item \emph{Decoding.} There is a private deterministic decoder that maps every reply in the public format, including the all-zero tuple, to a correction $e \in \F_2^3$.
    \item \emph{Honest evaluation.} Each key pair has a distribution of replies that does not depend on the input. One honest evaluation is within trace distance $6\sqrt{\epscorr}$ of sampling a reply from this distribution and applying $Z^e\, \CCZ^\sigma$ with its decoded correction $e$. This bound is on average over fresh keys, it covers the keys, the reply, the output and any reference, and it permits an input that depends on the keys.
    \item \emph{Hiding.} The evaluation keys for $\sigma = 0$ and for $\sigma = 1$ can be distinguished with advantage at most $\eps' = 6\,\epsosp$ through size $\sosp - 6\,\tosp$, where $\tosp$ is the overhead per $\OSP$ message.
\end{enumerate}
\end{claim}

We stress that the second item includes that the ideal reply is independent of the input. This would not follow from knowing the correction alone. We use the claim as follows.
\begin{itemize}
    \item \emph{Replacing evaluations site by site.} By the second item, the ideal reply can be drawn as soon as the keys are fixed, when the input of the gate is not yet known. Moreover, the trace-distance bound is an average over fresh keys, and it covers the reference. Thus, we can replace the evaluations one site at a time, each site with a fresh key, also when the input of the next gate is determined by earlier evaluations.
    \item \emph{Hiding the controls.} The third item hides each control bit. For concreteness, we recall the size accounting behind it.
\end{itemize}

\paragraph{Hiding of the Control.} For $0 \leq i \leq 6$, let $\cH_i$ be the distribution of evaluation keys in which the first $i$ bases are taken from the pattern $111000$ and the remaining ones from $000111$. Thus, $\cH_0$ and $\cH_6$ are the keys for the control bits $0$ and $1$. For each $i \geq 1$, a test for \cref{exp:1} proceeds as follows.
\begin{itemize}
    \item It takes its challenge as the sender message at position $i$, which is the only position where $\cH_{i-1}$ and $\cH_i$ differ.
    \item It generates the other positions independently, with the bases of $111000$ before $i$ and of $000111$ after $i$.
    \item It writes the six messages into the public fields, and it returns the bit of the gate-key distinguisher.
\end{itemize}
For $i \leq 3$, the challenge basis $0$ gives $\cH_{i-1}$ and the basis $1$ gives $\cH_i$. For $i > 3$, the roles are reversed, which leaves the same absolute gap. With the encoding counted in $\tosp$ per position, a gate distinguisher of size at most $\sosp - 6\,\tosp$ gives six $\OSP$ tests of size at most $\sosp$. Each gap is at most $\epsosp$, and the total is at most $6\,\epsosp$.

\subsubsection*{Part 2: The Phase and the Three Algorithms}

\paragraph{The Enlarged Register.} The parity bounds of~\cite{Cakan} concern a measurement on a larger register, which we now describe. Its coordinates are the following.
\begin{itemize}
    \item A block $\iota$ of $m \geq 1$ data bits.
    \item A block $x'$ of $r'$ auxiliary bits. Here, a public parameter $\Lcub \geq 1$ determines $r' = \max\{m,\, 3\Lcub + 1\}$, and it is chosen large enough for the requested auxiliary register.
    \item A block $\varrho$ of $\ccal \geq 4$ \emph{calibration bits}. More calibration bits lead to a smaller additive error in the correlation bound.
\end{itemize}
Together, these are $n_0 = m + r' + \ccal$ coordinates $(\iota, x', \varrho)$. We write $\Ical$ for the set of calibration positions among them, and $\varrho_i$ for the bit at $i \in \Ical$.

\paragraph{Labels.} A derivative of the phase has degree at most $2$. Hence, its value at any point follows from its constant term and from the values of all linear and quadratic monomials at that point. For this reason, there is a \emph{label register} $z$ that has a bit $z_i$ for each of the $n_0$ coordinates and a bit $z_{ij}$ for each pair $i < j$ of coordinates.\footnote{In the proof of the correlation lemma in~\cite{Cakan}, the decoded labels form a table of all these monomials.} The verifier checks only the part of this table that is indexed by calibration positions. Finally, a spare bit $x_0$ among the auxiliary bits serves to compare parities that involve a shift $\gamma \in \F_2^m$ of the data. The full label and its length are
\begin{equation*}
    w = (\iota, x_0, x', \varrho, z) = (\iota, v), \qquad \Ncub = n_0 + 1 + n_0 + \binom{n_0}{2},
\end{equation*}
where $v$ now denotes all coordinates other than the data.

\paragraph{The Role of the Spare Bit.} In the comparison, the monomials are evaluated at $(\iota + x_0\gamma, x', \varrho)$. This allows shifting $\iota$ by $\gamma$ and flipping $x_0$ together, while the evaluation point stays fixed. The bit $x_0$ is left out of the implemented phase. Indeed, for a phase that is independent of $x_0$, adding a flip of $x_0$ to any direction does not change the derivative. This is what makes the extra flip available.

\paragraph{Calibration.} For any cubic polynomial $f'(\iota, x')$ with $f'(0) = 0$, the implemented phase is
\begin{equation}\label{eq:cub-cal}
    F(w) = f'(\iota, x') + \sum_{i \in \Ical} z_i\, \varrho_i + \sum_{\substack{i < j \\ i, j \in \Ical}} z_{ij}\, \varrho_i \varrho_j.
\end{equation}
For a fixed value of $\varrho$, this phase maps each label qubit from $\ket{+}$ to $\ket{+}$ or $\ket{-}$ according to its coefficient. Hence, in the ideal measurement, the Hadamard measurement of $z_i$ for $i \in \Ical$ gives $\varrho_i$, the measurement of $z_{ij}$ gives $\varrho_i \varrho_j$, and all other labels give $0$.

\paragraph{The Choice of Gates.} A single encrypted gate for each monomial would suffice to implement the phase. However, the derivative comparison of~\cite{Cakan} needs more. It relies on the fact that two polynomials with equal derivatives in a direction differ by a polynomial that is invariant under translation in that direction. The comparison moves between two implementations through gates all \emph{three} of whose input forms are invariant. For such a gate, the shift does not change the inputs, and the linear corrections of the gate do not affect the compared parity. One gate per monomial does not provide such gates. For example, flipping $w_i$ and $w_j$ preserves $w_i + w_j$ but changes each of the two terms.

Therefore, the public \emph{gate sites} are all ordered triples of binary rows of length $\Ncub$ and weight one or two, enumerated in a fixed public order. For the site $j$, we let $\Acub{j}$ be the matrix of its three rows and $p_j(w)$ the product of the three entries of $\Acub{j} w$. Since rows may repeat, the number of sites is
\begin{equation*}
    \Scub = \left( \Ncub + \binom{\Ncub}{2} \right)^{3}.
\end{equation*}
Repeating a row realizes monomials of lower degree. Thus, every non-constant monomial of degree at most $3$ occurs among the polynomials $p_j$.

\paragraph{Masking.} The $\daux = \Ncub - m$ auxiliary coordinates $v$ are changed by an affine map that leaves the data coordinates $\iota$ unchanged. For an invertible binary matrix $\Bcub$ of order $\daux$, a matrix $\Ccub \in \F_2^{\daux \times m}$ and a vector $\tcub \in \F_2^{\daux}$, we let
\begin{equation*}
    \Phi w + \bcub = \left( \iota,\ \Bcub v + \Ccub \iota + \tcub \right), \qquad \bcub = (0, \tcub).
\end{equation*}
In addition, there is a random linear term $a \cdot w$ with $a \in \F_2^{\Ncub}$. We note two points.
\begin{itemize}
    \item \emph{Order.} The affine map, the linear mask and the decomposition into gate polynomials are all chosen \emph{before} any gate key is generated. Hence, a comparison that changes one gate can fix these choices independently of the fresh key of that gate.
    \item \emph{Sampling the matrix.} The honest measurement works for every invertible $\Bcub$, whereas both parity bounds are stated for $\Bcub$ exactly uniform among the invertible matrices. The actual generator makes a bounded number of attempts and falls back to the identity matrix. The probability of the fallback is charged to the two parity bounds in \cref{sec:6-2}, and it does not affect the honest error.
\end{itemize}

\paragraph{Message Formats.} Let $\bsnd(\kappa)$ bound the length of the sender message in both bases. A message is encoded as its length followed by a field that is padded to $\bsnd$ bits, so that the length of an evaluation key depends only on $\kappa$. For receiver replies of variable length, there is a polynomial bound $\brcv(\kappa)$ that holds whatever the sender message and the basis are. The all-zero tuple of \cref{exp:10} consists of zeros for a reply of fixed length, and of the empty string followed by padding for a reply of variable length.

\paragraph{The Algorithms.} We now give the three algorithms. The first generates the query for the enlarged phase, the second is the honest response, and the third decodes the reply and checks the calibration.

\begin{routinebox}{Generating the hidden phase query}{(1^\kappa, m, \Lcub, \ccal, f')}
\begin{boxsteps}
    \item Make up to $4(\ccal + 2)$ draws of independent uniform binary matrices of order $\daux$. Let $\Bcub$ be the first invertible draw, or the identity if all draws are singular. Draw $\Ccub$, $\tcub$ and $a$ independently and uniformly.
    \item Choose control bits $(\sigma_j)_j$ uniformly among the solutions of
    \begin{equation*}
        \sum_j \sigma_j\, p_j(w) = F(\Phi w + \bcub) + F(\bcub) + a \cdot w.
    \end{equation*}
    \item For each site $j$, independently generate a gate key pair for $\sigma_j$ at parameter $\kappa$. Encode each of the six public $\OSP$ messages as its length in $\lceil \log_2(\bsnd + 1) \rceil$ bits followed by the message, padded on the right with zeros to $\bsnd$ bits.
    \item \kw{Return} the query $q$, which is the ordered list of the encoded evaluation keys, and the decoding key $\kdec$, which consists of $(\kappa, m, \Lcub, \ccal)$, the masks $\Phi, \bcub, a$ and the private gate keys.
\end{boxsteps}
\end{routinebox}

\begin{routinebox}{Applying the encrypted gates}{(\kappa, m, \Lcub, \ccal, q, \regD)}
\begin{boxsteps}
    \item Append $\Ncub - m$ plus qubits to the data register $\regD$.
    \item Visit the sites $j$ in the public order. Read the six sender messages from $q$ through their length fields. Compute $\Acub{j} w$ coherently into three fresh qubits in the state zero, run the encrypted gate on that triple, uncompute the linear map, and discard the triple. Form the gate reply $r_j$ from the six receiver replies in order, each followed by its two Bell bits. A reply of fixed length is written verbatim, and a reply of variable length is written as its length in $\lceil \log_2(\brcv + 1) \rceil$ bits followed by the reply, padded on the right with zeros to $\brcv$ bits.
    \item Measure all $\Ncub$ remaining qubits in the Hadamard basis to obtain $\hcub$.
    \item \kw{Return} $\rans = (\hcub, (r_j)_j)$.
\end{boxsteps}
\end{routinebox}

\begin{routinebox}{Recovering the outcome and checking calibration}{(\kdec, \rans)}
\begin{boxsteps}
    \item From $(\kappa, m, \Lcub, \ccal)$ in $\kdec$, obtain the public widths and the set $\Ical$. Check that $\rans$ consists of a string $\hcub$ of $\Ncub$ bits and $\Scub$ gate replies $r_j$, each with six receiver fields of the prescribed width and two Bell bits after every field. For variable lengths, every encoded length must be at most $\brcv(\kappa)$ and all padding bits must be zero. If any check fails, replace the whole tuple by zeros of the prescribed lengths. Run the gate decoder of \cref{clm:cub-gate} on each $r_j$ to obtain $e_j$.
    \item Set $\ocub = a + \sum_j (\Acub{j})^\tp e_j$ and
    \begin{equation*}
        \widehat{w} = (\widehat{\iota}, \widehat{x}_0, \widehat{x}', \widehat{\varrho}, l) = \Phi^{-\tp}\left( \hcub + \ocub \right).
    \end{equation*}
    \item Set $\pass = 1$ if $l_{ij} = l_i\, l_j$ for every $i < j$ in $\Ical$, and $\pass = 0$ otherwise.
    \item \kw{Return} $(\pass, (\widehat{\iota}, \widehat{x}'))$.
\end{boxsteps}
\end{routinebox}

We now comment on the steps of the three algorithms.

\paragraph{The Control Equation.} Any solution of the equation in the second step of the query generation implements the same phase. Since every non-constant monomial has a site, this equation is a consistent linear system, which we solve by Gaussian elimination with uniform free variables. We sample a uniform solution for the sake of the derivative comparison. Indeed, adding a fixed decomposition of the difference of two polynomials maps the solutions for one bijectively onto the solutions for the other. Hence, the comparison changes only the controls in that decomposition, and it keeps the uniform distribution at both ends. The term $F(\bcub)$ removes the constant of the transformed polynomial, and the decoding removes $a \cdot w$. Finally, with $\iota$ fixed, the affine change of the auxiliary variables only permutes the labels in a uniform superposition. Thus, the all-plus auxiliary input is preserved.

\paragraph{The Corrections.} Consider the site $j$ with decoded correction $e_j \in \F_2^3$. Since the temporary triple holds $\Acub{j} w$, the correction $Z^{e_j}$ contributes the exponent $e_j \cdot (\Acub{j} w) = ((\Acub{j})^\tp e_j) \cdot w$. The gate is diagonal, and so reversing the controlled flips restores the triple. The linear phase stays on the main register, where it commutes with the later phases. The final Hadamard gates turn it into bit flips. Thus, the verifier corrects the recorded outcome by adding $(\Acub{j})^\tp e_j$.

\paragraph{The Decoding.} The inverse transpose $\Phi^{-\tp}$ converts a parity on the masked coordinates into a parity on the original ones. Indeed, the character with label $\widehat{w}$ evaluated at $\Phi w + \bcub$ has the label $\Phi^\tp \widehat{w}$ as a function of $w$, and the translation gives a constant sign. Note that the third step compares labels with labels and not with $\widehat{\varrho}$. The reason is that the ideal measurement puts into the labels the bits, and the products of bits, of the computational-basis string $\varrho$, whereas $\widehat{\varrho}$ is an outcome of a Hadamard measurement. Finally, the outcome is kept when the calibration fails, which is needed to compare parity signs before the check.

\paragraph{Efficiency.} There are polynomially many sites. The verifier uses Gaussian elimination to test invertibility, to sample the controls and to undo the change of coordinates. The prover computes and uncomputes three linear forms per site with controlled flips, and it evaluates one encrypted gate per site. Since the search for an invertible matrix is bounded, both run in polynomial time.

\paragraph{Query Generation from a Random Tape.} In \cref{con:3}, the query is generated from a given random tape, whose length is fixed by the public parameters. The tape consists of the following parts, and unused bits are ignored.
\begin{itemize}
    \item $4(\ccal + 2)\,\daux^2$ bits for the draws of $\Bcub$.
    \item $\daux \cdot m + \daux + \Ncub$ bits for the other masks.
    \item $\Scub$ bits for the free variables of the control equation.
    \item Six independent $\OSP$ sender tapes per gate, which have a common polynomial length in $\kappa$ for both bases.
\end{itemize}

\subsubsection*{Part 3: The Two Parity Bounds}

\paragraph{Setting.} We now state the two bounds on parities that we import. Fix the public parameters $m$, $\Lcub \geq 1$, $\ccal \geq 4$ and the gate parameter $\kappa$. In both bounds, the matrix $\Bcub$ is exactly uniform among the invertible matrices, and the other random choices are unchanged. We consider a responder $\cR$ with a bit flag as in \cref{exp:10}, with fixed advice and with the same replacement rule, gate corrections and inverse transpose. We keep the full string $\widehat{w}$ of the second decoding step. For $\delta_* \in \F_2^{\Ncub}$, let
\begin{equation}\label{eq:cub-before}
    T_F(\delta_*) = \E\left[ \beta\, (-1)^{\delta_* \cdot \widehat{w}} \right].
\end{equation}
Note that the sign counts here even if the calibration fails.
\begin{itemize}
    \item The \emph{precalibration bound} compares these expectations for two phases. It concerns any cubic polynomial $F$ on all $\Ncub$ bits with $F(0) = 0$, which is used in both $F$-terms of the control equation. This is the derivative comparison of~\cite{Cakan}.
    \item The \emph{calibrated bound} concerns $F$ of the form of \cref{eq:cub-cal}, and it counts only the executions with $\beta = 1$ and accepted calibration labels. This is the correlation lemma of~\cite{Cakan}.
\end{itemize}

\paragraph{Reduction to Gate Hiding.} Both bounds are reductions to the hiding of the gates with an exactly uniform matrix $\Bcub$. Suppose that the gates hide their controls with advantage at most $\eps'$ through size $\senc$. Exact uniform sampling by rejection may take unbounded time, but the reduction can fix the matrix in advance. Indeed, the affine map, the linear mask and the decomposition into controls are chosen before any gate key. Hence, in a comparison that changes one control, they can be hardwired into a non-uniform distinguisher, independently of the fresh challenge key. Each such distinguisher within the size bound has a gap of at most $\eps'$. The average over the fixed choices, which have the same distribution on both sides, keeps the bound.

Let $\predsz = \predsz(\kappa, m, \Lcub, \ccal)$ be one polynomial that bounds the extra circuit size for all phases, directions and fixed choices. It accounts for the hardwiring, for the generation and encoding of the other keys, for the handling of the reply and for producing a bit. We require
\begin{equation}\label{eq:cub-size}
    |\cR| + \predsz \leq \senc,
\end{equation}
where the size of $\cR$ includes its advice qubits.

\begin{claim}[Precalibration Bound \cite{Cakan}]\label{clm:cub-before}
Fix $\kappa$, $m$, $\Lcub \geq 1$ and $\ccal \geq 4$. Consider the query generation above with $\Bcub$ exactly uniform among the invertible matrices and with any cubic polynomial $F$ on the full $\Ncub$ coordinates with $F(0) = 0$ in the control equation. Suppose that the gates hide their controls with advantage at most $\eps'$ through size $\senc$, and let $\cR$ be a responder with a bit flag in \cref{exp:10} that satisfies \cref{eq:cub-size}. Then, for any two such phases $F_0, F_1$ and every $\delta_* \in \F_2^{\Ncub}$,
\begin{equation*}
    \Delta_{\delta_*} F_0 = \Delta_{\delta_*} F_1 \quad \Longrightarrow \quad \left| T_{F_0}(\delta_*) - T_{F_1}(\delta_*) \right| \leq 2\,\Scub\, \eps'.
\end{equation*}
\end{claim}

Observe that, in the direction $\delta_* = 0$, any two phases have equal derivatives. This case gives the hiding of the query. In the next claim, $\E_{f'}$ denotes the expectation for the phase $F$ that is built from $f'$ as in \cref{eq:cub-cal}.\footnote{The auxiliary width, the length bound, the calibration parameter and the number of sites, which we denote by $r'$, $\Lcub$, $\ccal$ and $\Scub$, are denoted by $m'$, $L$, $k$ and $S$ in~\cite{Cakan}.}

\begin{claim}[Calibrated Correlations \cite{Cakan}]\label{clm:cub-after}
Fix $\kappa$, $m$, $\Lcub \geq 1$, $\ccal \geq 4$ and $r' = \max\{m, 3\Lcub + 1\}$. In \cref{exp:10}, use the enlarged query with the phase of \cref{eq:cub-cal} and with $\Bcub$ exactly uniform among the invertible matrices. Suppose that the gates hide their controls with advantage at most $\eps'$ through size $\senc$. Then, for each responder $\cR$ with a bit flag and fixed advice that satisfies \cref{eq:cub-size}, there exists a real symmetric matrix $W$ on the data such that, for every cubic polynomial $f'$ on $(\iota, x')$ with $f'(0) = 0$ and every direction $\delta' = (\gamma, \delta'_{\mathrm{aux}}) \in \F_2^{m + r'}$,
\begin{equation*}
    \left| \E_{f'}\left[ \beta \cdot \ind\{\pass = 1\} \cdot (-1)^{\delta' \cdot (\widehat{\iota}, \widehat{x}')} \right] - \sum_{\iota} W_{\iota,\, \iota + \gamma}\ \E_{x'}\, (-1)^{\Delta_{\delta'} f'(\iota, x')} \right| \leq 2^{\ccal + 1}\, \Scub\, \eps' + 11 \cdot 2^{-\ccal},
\end{equation*}
where $x'$ is uniform on $\F_2^{r'}$. The matrix $W$ exists even when the responder chooses the flag $\beta$ from both the query and the reply.
\end{claim}

Note that the uniform average over $x'$ gives every auxiliary input the weight $2^{-r'}$. This is the entry of $\Piplus^{\otimes r'}$ between $x'$ and its shift by $\delta'_{\mathrm{aux}}$. When the phase ignores some auxiliary variables, they can be summed out, and the rest is a trace against a plus projector on fewer qubits.

\subsection{Proof of \texorpdfstring{\cref{lem:1}}{the Lemma}}\label{sec:6-2}
In this section, we prove \cref{lem:1} for $m$ data qubits, $r$ auxiliary qubits in place of the enlarged width $r'$, and precision $\eta$.

\paragraph{Overview of the Proof.} The proof has the following steps.
\begin{enumerate}
    \item \emph{Honest execution.} We analyze the honest measurement on the enlarged register by exchanging the encrypted gates for ideal evaluations, one after another.
    \item \emph{The requested measurement.} We discard the unused outputs, and we turn the calibrated prediction into the trace of \cref{eq:cub-common}.
    \item \emph{Query hiding.} We obtain the hiding of the query from the precalibration bound, with a responder whose flag is the bit of the distinguisher.
    \item \emph{Parameters.} We choose $\ccal$ and $\kappa$.
    \item \emph{Bounded sampling.} We account for the truncation of the search for an invertible matrix, and we verify the remaining guarantees.
\end{enumerate}

\paragraph{Step 1: Honest Execution with a Reference.} Consider first the experiment in which every gate is evaluated ideally, and fix the masks, the controls and the keys. We condition on a vector of gate replies of positive probability, which is sampled independently of the input. On a basis label $w$, the gates then apply the phase
\begin{equation*}
    \sum_j \left( \sigma_j\, p_j(w) + e_j \cdot \Acub{j} w \right) = F(\Phi w + \bcub) + F(\bcub) + \ocub \cdot w,
\end{equation*}
where we used the control equation and $\ocub = a + \sum_j (\Acub{j})^\tp e_j$. Let $P_\Phi$ be the permutation $P_\Phi\ket{w} = \ket{\Phi w + \bcub}$. Then the operation on the full register is $(-1)^{F(\bcub)}\, Z^{\ocub}\, P_\Phi^\herm\, U_F\, P_\Phi$. The constant is a global sign. Further, $P_\Phi$ fixes the input, since for each data string it permutes the uniform superposition of the auxiliary labels.

\emph{The masks cancel in the decoding.} We now pass $P_\Phi^\herm$ and $Z^{\ocub}$ through the final Hadamard measurement. Consider the amplitude at the outcome $\hcub$, and let $\widetilde{w}$ be the label just after $U_F$. The inverse permutation sends $\widetilde{w}$ to $\Phi^{-1}(\widetilde{w} + \bcub)$. Thus, the correction and the Hadamard gates contribute the exponent
\begin{equation*}
    (\hcub + \ocub) \cdot \Phi^{-1}(\widetilde{w} + \bcub) = \widehat{w} \cdot \widetilde{w} + \widehat{w} \cdot \bcub, \qquad \widehat{w} = \Phi^{-\tp}(\hcub + \ocub).
\end{equation*}
The first term is the exponent of the unmasked Hadamard sum at $\widehat{w}$. The second term is independent of $\widetilde{w}$. So it is one sign for the whole reference vector at this outcome, and it cancels in the outer product. Hence, at each decoded outcome, the unnormalized reference states of the masked and of the unmasked measurement coincide. Mixed inputs are handled by purification, and the identity survives the average over the keys, the masks, the controls and the replies.

\emph{The calibration succeeds.} Next, we observe that the calibration succeeds with certainty and disturbs neither the data nor the reference. Indeed, without the masks, the calibration terms of \cref{eq:cub-cal} act on plus states in a register of their own. We apply the final Hadamard gates to the labels of this register first. This gives a superposition over $\varrho$ in which the calibration labels equal the bits of $\varrho$ and their pairwise products. The other Hadamard gates do not change the marginal of these labels. Thus, $l_{ij} = l_i l_j$ always, and the outcome $(\widehat{\iota}, \widehat{x}')$ together with the reference is exactly in the ideal joint state for $f'$.

\emph{Back to the real gates.} Finally, we return to the real implementation by exchanging the ideal evaluations back, one by one. Given the controls, each site has its own fresh and independent keys and is evaluated once, and the other registers act as a reference. Thus, the single-use bound of \cref{clm:cub-gate} applies to each site, and the remaining operations do not increase the trace distance. The total error for the enlarged register is at most $6\,\Scub \sqrt{\epscorr(\kappa)}$.

\paragraph{Step 2: The Requested Measurement.} We set $\Lcub = r + 1$, so that $\Lcub \geq 1$ also for $r = 0$ and $r' = \max(m, 3\Lcub + 1) \geq r$. We write $x' = (x, x_{\mathrm{spare}})$ with $|x| = r$, and we use
\begin{equation*}
    f'(\iota, x') = f(\iota, x) + f(0), \qquad Y = (\widehat{\iota}, \widehat{x}).
\end{equation*}
The polynomial $f'$ has degree at most $3$ and vanishes at $0$, and changing the constant of $f$ changes only a global sign. Without the masks, in the ideal measurement the $r' - r$ qubits of $x_{\mathrm{spare}}$ stay in a separate tensor factor, as does $x_0$. Hence, discarding their outcomes gives the ideal joint state of $Y$ and the reference for $f$.

\emph{The common matrix.} We first treat the case in which $\Bcub$ is exactly uniform. Given a direction $\delta = (\gamma, \delta_x)$ on the requested qubits, we append $r' - r$ zeros to $\delta_x$ to obtain $\delta'_{\mathrm{aux}}$. The direction $\delta' = (\gamma, \delta'_{\mathrm{aux}})$ then gives the parity $\delta \cdot Y$ on the enlarged outcome. \Cref{clm:cub-after} predicts the weighted expected sign within $2^{\ccal + 1}\Scub\,\eps' + 11 \cdot 2^{-\ccal}$. Since $f'$ ignores $x_{\mathrm{spare}}$ and the constant $f(0)$ cancels in the derivative, the prediction is
\begin{equation*}
    2^{-r} \sum_{\iota, x} W_{\iota,\, \iota + \gamma}\, (-1)^{\Delta_\delta f(\iota, x)} = \tr\left[ \left( W \otimes \Piplus^{\otimes r} \right) U_f X^\delta U_f \right].
\end{equation*}
The equality follows by expanding the trace in the computational basis. Indeed, by \cref{eq:cub-parity}, the observable shifts $(\iota, x)$ by $\delta$ and supplies the sign, and every entry of $\Piplus^{\otimes r}$ equals $2^{-r}$. As the responder and its advice are fixed, one matrix $W$ serves all these traces. We keep the same matrix when we account for the fallback of the sampler in the last step.

\paragraph{Step 3: Query Hiding.} Let $\cT$ be a distinguisher in \cref{exp:9}. We consider the responder that returns a fixed well-formed string as its reply and the flag $\beta = \cT(q)$. Since the two descriptions have the same dimensions, the format of the reply is right for both queries. Both full polynomials vanish at $0$, and they have identical derivatives in the direction $\delta_* = 0$, in which the parity sign is $1$. Thus, the two values of $T$ in \cref{eq:cub-before} are exactly the two probabilities that $\cT$ outputs $1$. With an exactly uniform $\Bcub$, \cref{clm:cub-before} bounds the advantage by $2\,\Scub\,\eps'$. Note that if the calibration indicator were included, one would count only the executions in which the fixed reply passes as well.

\paragraph{Step 4: Parameters.} We set
\begin{equation*}
    \ccal = \lambda + 4(r + 1) + m + \lceil \eta \rceil + 8,
\end{equation*}
which is at least $4$ and leaves room for the error of the bounded sampling. The number of sites $\Scub$ is then fixed independently of $\kappa$, and it is polynomial in $\lambda$. We choose $\kappa \geq \lambda$ with
\begin{equation*}
    \kappa^{\alsec} \geq 2\,\ccal + \lceil \log_2 \Scub \rceil + 4.
\end{equation*}
A polynomially bounded integer $\kappa$ with this property exists. Indeed, we may first lower $\alsec$ to the reciprocal of a positive integer, and then raise the right-hand side to that integer power.

For the sizes, fix a polynomial size bound, with advice included, for the arbitrary responder and for the fixed-reply responder that is built from $\cT$. Since $\kappa \geq \lambda$, both $\predsz$ and $6\,\tosp$ are polynomial in $\kappa$. We choose a polynomial $\sosp$ with $|\cR| + \predsz \leq \senc = \sosp - 6\,\tosp$ for either responder. By \cref{clm:cub-gate} and the basis hiding of the $\OSP$ scheme, the gate keys then hide the control through size $\senc$ with advantage $\eps' = 6 \cdot 2^{-\kappa^{\alsec}}$, for all sufficiently large $\lambda$. For exact sampling, we obtain
\begin{equation*}
    2^{\ccal + 1}\, \Scub\, \eps' \leq \tfrac{3}{4} \cdot 2^{-\ccal}, \qquad 2\, \Scub\, \eps' \leq \tfrac{3}{4} \cdot 2^{-2\ccal}.
\end{equation*}

\paragraph{Step 5: Bounded Sampling.} A uniform binary matrix of order $\daux = \Ncub - m$ is invertible with probability $\prod_{i=1}^{\daux}(1 - 2^{-i}) \geq 1/4$. Indeed, given $j$ independent columns, the next column avoids their span with probability $1 - 2^{j - \daux}$. The smallest of these factors is $1/2$, and the product of the others is at least $1 - \sum_{i \geq 2} 2^{-i} = 1/2$. The fallback occurs only if all $4(\ccal + 2)$ draws are singular, which has probability at most $(3/4)^{4(\ccal + 2)} \leq 2^{-\ccal - 2}$.

We couple the bounded sampler with the sampler that keeps drawing beyond the cutoff until some matrix is invertible. Conditioned on the first success at a given trial, the draw is uniform among the invertible matrices. Further, the queries and the replies of the two samplers are identical unless the fallback occurs. This has two consequences.
\begin{itemize}
    \item The averaged variable $\beta \cdot \ind\{\pass = 1\} \cdot (-1)^{\delta \cdot Y}$ lies in $[-1, 1]$. Hence, its expectation changes by at most twice the fallback probability, and the original matrix $W$ still predicts the correlation up to this change.
    \item For the hiding of the query, the probability that $\cT$ outputs $1$ changes by at most the fallback probability in either branch.
\end{itemize}
We obtain the final bounds
\begin{equation*}
    \left( \tfrac{3}{4} + 11 + \tfrac{1}{2} \right) 2^{-\ccal} \qquad \text{and} \qquad \tfrac{3}{4} \cdot 2^{-2\ccal} + \tfrac{1}{2} \cdot 2^{-\ccal}
\end{equation*}
on the parity error and on the advantage against the query, respectively. Both are less than $13 \cdot 2^{-\ccal} < 2^{-\eta}$, which proves \cref{eq:cub-common} and the query hiding guarantee.

\paragraph{The Remaining Guarantees.} It remains to verify the other three guarantees.
\begin{itemize}
    \item \emph{Honest execution.} The calculation on the enlarged register is valid for every invertible block $\Bcub$, the identity included, and discarding the unused outcomes does not increase the trace distance. Hence, the honest error with a reference is at most $6\,\Scub\sqrt{\epscorr(\kappa)}$. This is negligible in $\lambda$, because $\Scub$ is polynomial, $\kappa \geq \lambda$ and the correctness error of the $\OSP$ scheme is negligible.
    \item \emph{Fixed lengths.} The public dimensions together with $\lambda$ and $\eta$ fix $\kappa$, $\Scub$ and $\Ncub$. The query consists of $\Scub$ keys with six fields of fixed width. The reply consists of $\Ncub$ Hadamard bits and one reply of fixed width for each gate.
    \item \emph{Total decoding.} Even the all-zero replacement tuple contains six $\OSP$ fields and twelve Bell bits per gate. Every $\OSP$ reply decodes to a bit by \cref{def:1}, and so there is a unique correction $e_j$ per site. Further, the invertibility of $\Bcub$ allows us to apply $\Phi^{-\tp}$ regardless of the calibration.
\end{itemize}
This completes the proof of \cref{lem:1}.

\clearpage
\section{Joint Pauli Measurements}\label{sec:7}
In this section, we construct a hidden joint measurement of commuting symmetric real Pauli observables (\cref{con:2}). We show that, against an arbitrary efficient responder, the weight of each joint outcome is predicted by measurements of single Paulis (\cref{thm:6}).

\paragraph{Motivation.} We use the real Paulis of \cref{sec:3-1}, and we record a positive sign as $0$ and a negative sign as $1$. Our main example is the Bell measurement, which consists of the signs of $Z \otimes Z$ and $X \otimes X$ on a pair of qubits. A computational-basis measurement of the two qubits gives the first sign but destroys the second. Moreover, even the two marginals together would leave the correlation of the two signs undetermined, since two fair signs may always agree or always disagree. In our protocol, one query gives the sign of the product of every subset of the specified observables, as a parity of decoded bits of the same reply.

\paragraph{Auxiliary States and Signs.} For the teleportation of \cref{sec:11}, an instruction may add auxiliary qubits whose preparation involves a cubic phase. We also allow signed observables, because a real Clifford can turn a Pauli into minus a Pauli under conjugation.

\begin{definition}[Joint Measurements and Probes]\label{def:5}
Fix a public data width $m \geq 1$ and public bounds $\bar{r} \geq 0$ and $\bar{s} \geq 1$.
\begin{itemize}
    \item \emph{Joint instruction.} A \emph{joint instruction} $\cM$ specifies an auxiliary width $r \leq \bar{r}$, a multilinear polynomial $g : \F_2^r \to \F_2$ of degree at most $3$, and a list of $s \leq \bar{s}$ pairwise commuting observables
    \begin{equation*}
        M_i = (-1)^{c_i}\, X^{a_i} Z^{b_i}, \qquad a_i, b_i \in \F_2^{m + r}, \quad a_i \cdot b_i = 0, \quad c_i \in \F_2.
    \end{equation*}
    The ideal measurement of $\cM$ always passes the calibration. It jointly measures the observables $M_i$ after the isometry $V_g$ that appends the state $U_g\ket{+}^{\otimes r}$ to the data, where $U_g\ket{x} = (-1)^{g(x)}\ket{x}$. The effect of an outcome $y \in \F_2^s$ on the data is
    \begin{equation*}
        E_y = V_g^\herm \left( \prod_{i=1}^{s} \frac{I + (-1)^{y_i} M_i}{2} \right) V_g.
    \end{equation*}
    \item \emph{Probe.} For $P \in \cP_m = \{X^a Z^b : a, b \in \F_2^m,\ a \cdot b = 0\}$, which includes the identity, the \emph{probe} $\cM_P$ is the joint instruction that measures $P$ on the data alone. That is, $r = 0$, $g \equiv 0$, $s = 1$ and $M_1 = P$, with the same public bounds $m, \bar{r}, \bar{s}$.
\end{itemize}
\end{definition}

\paragraph{Probe Scores.} Consider \cref{exp:10} with an instruction $\cM$ and a responder that returns a reply and a flag in $\{-1, 0, 1\}$. Let $\beta$ be the flag after the public format check, so that $\beta = 0$ for malformed replies. The verifier returns the calibration bit $\pass$ and the outcome $Y$, which is kept also when the calibration fails. For $P \in \cP_m$ and an outcome $y$ of an instruction, we define the \emph{probe score} of $P$ and the Pauli coefficient of the effect $E_y$ as
\begin{equation}\label{eq:probe-score}
    \sigma_P = \E_{\cM_P}\left[ \beta \cdot \ind\{\pass = 1\} \cdot (-1)^{Y_1} \right], \qquad e_y(P) = 2^{-m}\, \tr(E_y P).
\end{equation}
Note that $E_y$ is real symmetric, since a real isometry compresses a product of commuting real symmetric projectors. Hence, $E_y = \sum_{P \in \cP_m} e_y(P)\, P$. The probe for the identity is included. Its ideal outcome is always $0$, yet a responder may fail the calibration or output the flag $0$. Thus, we cannot assume that $\sigma_I = 1$.

\begin{theorem}[Joint Pauli Measurements]\label{thm:6}
Assume that a two-round $\OSP$ scheme exists. For any dimensions $m, \bar{r}, \bar{s}$ as in \cref{def:5} and any precision $\eta > 0$, all polynomially bounded in $\lambda$, there is an efficient protocol $(\algQuery, \algRespond, \algDecode)$ with the following properties.
\begin{enumerate}
    \item The protocol satisfies the four guarantees of \cref{sec:6}, where the ideal object in the honest execution with a reference is the joint measurement of \cref{def:5}, and the fixed lengths, total decoding and query hiding are those of \cref{lem:1} at the dimensions $(m, \bar{r} + \bar{s})$.
    \item Fix a polynomial bound on sizes. For all sufficiently large $\lambda$ and every responder $\cR$ within the bound, whose advice is fixed across instructions, in \cref{exp:10} with a signed flag $\beta \in \{-1, 0, 1\}$ we have, for all instructions $\cM$ and all outcomes $y$,
    \begin{equation}\label{eq:joint-probes}
        \left| \E_{\cM}\left[ \beta \cdot \ind\{\pass = 1,\, Y = y\} \right] - \sum_{P \in \cP_m} e_y(P)\, \sigma_P \right| \leq 2\,(1 + 4^m)\, 2^{-\eta}.
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{corollary}[Joint Pauli Measurements from $\LWE$]\label{cor:5}
Under the $\LWE$ assumption of \cref{sec:3-4}, there is a protocol that satisfies the joint measurement guarantees and the probe comparison of \cref{thm:6}.
\end{corollary}
\begin{proof}
The $\OSP$ scheme is supplied by \cref{thm:4}.
\end{proof}

We make four remarks on \cref{thm:6}.
\begin{itemize}
    \item \emph{The experiments exist only in the analysis.} The probes are separate experiments that measure one Pauli each. The verifier never runs them, and it never computes the sum $\sum_P e_y(P)\,\sigma_P$.
    \item \emph{Linearity.} The probe scores $\sigma_P$ depend only on the responder and on the public parameters, and not on the instruction. Only the coefficients $e_y(P)$ change with the instruction. Thus, the prediction is linear in the effect $E_y$. Applied to successive registers, this gives a multilinear form in the effects of a whole sequence of measurements (\cref{sec:10}).
    \item \emph{Common dimensions.} The proof applies \cref{lem:1} to the joint measurement and to the probes at the same dimensions, so that one matrix $W$ serves both. For this reason, every cubic measurement reserves two blocks of plus qubits. The first block is for the auxiliary preparation, and the second has one control qubit for each observable. Both blocks are padded to $\bar{r}$ and $\bar{s}$ qubits, also for a probe. Thus, the auxiliary width of the cubic measurement is $\bar{r} + \bar{s}$.
    \item \emph{Signed flags.} We allow negative flags because, when successive registers are analyzed, a probe sign from one register serves as the flag for another.
\end{itemize}

The section is organized as follows. In \cref{sec:7-1}, we give the protocol. In \cref{sec:7-2}, we prove \cref{thm:6}, and we explain how the theorem is used with adaptive measurements and in the teleportation.

\subsection{The Protocol}\label{sec:7-1}
In this section, we construct the protocol of \cref{thm:6}, which reduces the joint measurement to one hidden cubic measurement.

\paragraph{Main Idea.} Recall from \cref{sec:6} that each parity of outcomes of a cubic measurement corresponds to an observable on the enlarged register. We add one control bit $z_i$ for each observable $M_i$, and we choose the cubic polynomial such that, for every mask $\nu \in \F_2^s$, the product of the observables selected by $\nu$ becomes one such parity. More precisely, the expectation of such an observable in the appended plus states is a real symmetric operator on the data. We identify this operator, up to a known sign, with the product of the selected Paulis after the auxiliary preparation, compressed to the data (\cref{claim:joint-parity}). For this, the polynomial has to account for the signs that arise when the selected observables are multiplied.

\paragraph{Signs of Products.} We multiply the observables in the order of increasing index. Moving $Z^{b_i}$ past $X^{a_j}$ for $i < j$ costs the sign $(-1)^{b_i \cdot a_j}$. Thus, with a control bit $z_i$ that says whether the observable $i$ is included, the reordering sign is $(-1)^{\phi(z)}$, where
\begin{equation*}
    \phi(z) = \sum_{i < j} (b_i \cdot a_j)\, z_i z_j.
\end{equation*}
For example, a Hadamard gate on the second qubit ahead of a Bell measurement gives the observables $Z \otimes X$ and $X \otimes Z$ on the input. They commute, their product is $-(XZ \otimes XZ)$, and $\phi(z) = z_1 z_2$.

\paragraph{The Polar Form of $\phi$.} Let $A_X$ and $A_Z$ be the matrices with columns $a_i$ and $b_i$, respectively, and let $c = (c_1, \dots, c_s)^\tp$. Commutation gives $a_i \cdot b_j = a_j \cdot b_i$ for all $i, j$, and symmetry gives $a_i \cdot b_i = 0$. Hence, the matrix $A_X^\tp A_Z$ is alternating over $\F_2$. For a parity mask $\nu \in \F_2^s$, each monomial $z_i z_j$ contributes $\nu_i z_j + \nu_j z_i$ to the polar form of $\phi$, and therefore
\begin{equation}\label{eq:joint-polar}
    \phi(z + \nu) + \phi(z) + \phi(\nu) = \nu^\tp A_X^\tp A_Z\, z.
\end{equation}

\paragraph{The Measurement Polynomial.} We use the polynomial
\begin{equation*}
    f(\omega, z) = g(x) + \omega^\tp A_Z\, z + \phi(z)
\end{equation*}
in the data and auxiliary bits $\omega = (\iota, x)$ and the control bits $z$. With this choice, the product selected by $\nu$ becomes a parity in the direction $(A_X\nu, \nu)$, padded by zeros. Each of the three terms has a role.
\begin{itemize}
    \item \emph{The term $g$.} When the flip has the auxiliary part $\delta_x$, this term contributes $g(x + \delta_x) + g(x)$. This accounts for the conjugation by the preparation phase $U_g$.
    \item \emph{The term $\omega^\tp A_Z\, z$.} Shifting $z$ by $\nu$ changes this term by $\omega^\tp A_Z\, \nu$, which is the sign of $Z^{A_Z \nu}$ on $\ket{\omega}$. Shifting the data and the auxiliary registers by $A_X \nu$ at the same time also contributes $(A_X\nu)^\tp A_Z (z + \nu)$, whose constant part vanishes by alternation.
    \item \emph{The term $\phi$.} By \cref{eq:joint-polar}, the derivative of this term cancels the remaining linear term $(A_X \nu)^\tp A_Z\, z$, and it leaves $\phi(\nu)$, which is the reordering sign.
\end{itemize}

\begin{constructionbox}{Generating a joint query}{con:2}{\algQuery(\cM)}
\begin{boxsteps}
    \item Form the polynomial $f(\omega, z) = g(x) + \omega^\tp A_Z\, z + \phi(z)$ in the data and auxiliary bits $\omega = (\iota, x)$ and the $s$ control bits $z$.
    \item Pad the auxiliary block and the control block to $\bar{r}$ and $\bar{s}$ bits, so that $f$ does not depend on the unused bits.
    \item Generate a cubic query $q$ and a key $\kdec$ for this padded polynomial with the protocol of \cref{lem:1} at the dimensions $(m, \bar{r} + \bar{s})$ and precision $\eta$.
    \item \kw{Return} the query $q$ and the private key $(\kdec, A_X, c, r, s)$.
\end{boxsteps}
\end{constructionbox}

\begin{continuationbox}{con:2}{Answering the query}{\algRespond(q, \regD)}
\begin{boxsteps}
    \item Run the honest response algorithm of the cubic measurement on $q$ and the data register $\regD$ of $m$ qubits.
    \item \kw{Return} its classical reply $\rans$.
\end{boxsteps}
\end{continuationbox}

\begin{continuationbox}{con:2}{Decoding}{\algDecode((\kdec, A_X, c, r, s), \rans)}
\begin{boxsteps}
    \item Decode $\rans$ with $\kdec$ to obtain the calibration bit $\pass$ and the raw outcome.
    \item Extract $(\widehat{\omega}, \widehat{z})$ from the raw outcome, which consists of the $m$ data coordinates, the first $r$ auxiliary coordinates and the first $s$ control coordinates.
    \item \kw{Return} $(\pass,\ A_X^\tp\, \widehat{\omega} + \widehat{z} + c)$, also if $\pass = 0$.
\end{boxsteps}
\end{continuationbox}

The public parameters of \cref{con:2} are $\lambda$, $\eta$ and the bounds $m, \bar{r}, \bar{s}$. Note that a Bell measurement and a probe for one Bell observable share the public dimensions $(m, \bar{r} + \bar{s})$. Hence, the response algorithm of the prover is the same for both. The verifier uses the private widths $r$ and $s$ to select the raw outcomes.

\paragraph{Decoded Parities.} For $\nu \in \F_2^s$, the decoded outcome $Y = A_X^\tp \widehat{\omega} + \widehat{z} + c$ satisfies
\begin{equation}\label{eq:joint-direction}
    \nu \cdot Y = (A_X \nu) \cdot \widehat{\omega} + \nu \cdot \widehat{z} + c \cdot \nu.
\end{equation}
Hence, one reply gives all the required parities, where the sign correction $(-1)^{c \cdot \nu}$ is fixed by the instruction.

\paragraph{Efficiency.} The verifier computes the pairwise inner products of the Pauli labels for the quadratic coefficients, generates one cubic query, and applies one affine map after the cubic decoding. The prover answers once. Thus, all algorithms run in polynomial time, and the verifier never enumerates the products.

\subsection{Proof of \texorpdfstring{\cref{thm:6}}{the Theorem}}\label{sec:7-2}
In this section, we prove \cref{thm:6} for the protocol of \cref{con:2}.

\paragraph{Overview of the Proof.} The proof has the following steps.
\begin{enumerate}
    \item We show that the decoded parity in the direction of a mask $\nu$ measures the product of the observables selected by $\nu$ (\cref{claim:joint-parity}).
    \item We deduce that the joint measurement and the cubic measurement of the padded polynomial have the same effects. The four guarantees then follow from \cref{lem:1}.
    \item For a responder with a bit flag, \cref{lem:1} gives one matrix $W$ that predicts both the joint outcomes and the probe scores. We eliminate $W$ by replacing each $\tr(WP)$ with the corresponding probe score.
    \item We pass to signed flags by subtracting the comparisons for two bit flags. We do this only after $W$ is eliminated, since the two bit flags may give different matrices.
\end{enumerate}

\paragraph{The Decoded Parity.} The following claim is the first step.

\begin{claim}[Decoded Parity]\label{claim:joint-parity}
For an instruction $\cM$ as in \cref{def:5} and a mask $\nu \in \F_2^s$, let $M(\nu) = \prod_i M_i^{\nu_i}$ and let $\delta = (A_X\nu, \nu)$, padded by zeros on the unused positions. If $V_+$ appends the full blocks of $\bar{r}$ and $\bar{s}$ plus states to the data, then the phase $f$ of \cref{con:2} satisfies
\begin{equation}\label{eq:joint-compression}
    (-1)^{c \cdot \nu}\ V_+^\herm\, U_f X^\delta U_f\, V_+ = V_g^\herm\, M(\nu)\, V_g.
\end{equation}
\end{claim}
\begin{proof}
We first reorder the product. With the convention $X^a Z^b$, in which the phase acts first, we have
\begin{equation}\label{eq:joint-product}
    M(\nu) = \prod_i M_i^{\nu_i} = (-1)^{c \cdot \nu + \phi(\nu)}\, X^{A_X \nu} Z^{A_Z \nu}.
\end{equation}
Thus, on $\ket{\omega}$ we need the flip $A_X\nu$ and, apart from the decoder sign $(-1)^{c \cdot \nu}$, the phase $(-1)^{\omega^\tp A_Z \nu + \phi(\nu)}$.

Now, by \cref{eq:cub-parity}, the raw Hadamard parity in the direction $\delta$ has the observable $U_f X^\delta U_f = X^\delta\, U_{\Delta_\delta f}$. We compute the derivative. Let $\delta_x$ be the auxiliary part of $A_X\nu$. Using \cref{eq:joint-polar} in the form $\phi(z + \nu) + \phi(z) = \phi(\nu) + \nu^\tp A_X^\tp A_Z\, z$, we obtain
\begin{align*}
    \Delta_\delta f(\omega, z) &= \Delta_{\delta_x} g(x) + \omega^\tp A_Z\, \nu + (A_X\nu)^\tp A_Z\, z + (A_X\nu)^\tp A_Z\, \nu + \phi(\nu) + \nu^\tp A_X^\tp A_Z\, z \\
    &= \Delta_{\delta_x} g(x) + \omega^\tp A_Z\, \nu + \phi(\nu),
\end{align*}
since the two terms in $z$ cancel and $\nu^\tp A_X^\tp A_Z\, \nu = 0$ by alternation. Hence, the remaining action on the control qubits is $X^\nu$, which fixes their plus state.

On the data and the active auxiliary qubits, the term $\omega^\tp A_Z\,\nu$ gives $Z^{A_Z\nu}$, which commutes with $U_g$ because both are diagonal. Moreover, conjugating $X^{A_X\nu}$ by $I \otimes U_g$ introduces exactly the phase $\Delta_{\delta_x} g$. Therefore, the corrected observable on these qubits is
\begin{equation*}
    (-1)^{c \cdot \nu + \phi(\nu)}\, (I \otimes U_g)\, X^{A_X\nu} Z^{A_Z\nu}\, (I \otimes U_g) = (I \otimes U_g)\, M(\nu)\, (I \otimes U_g).
\end{equation*}
Compressing against the initial plus states gives $V_g^\herm M(\nu) V_g$, since the control qubits and the unused qubits contribute a factor $1$.
\end{proof}

\paragraph{Completing the Proof.} We now prove the theorem, following the remaining steps of the overview.

\begin{proof}[Proof of \cref{thm:6}]
We use \cref{claim:joint-parity} twice, first for the joint effects with a reference and then for the prediction with the matrix $W$.

\emph{Joint effects.} Expanding the product of projectors in \cref{def:5} gives
\begin{equation}\label{eq:joint-inversion}
    E_y = 2^{-s} \sum_{\nu \in \F_2^s} (-1)^{\nu \cdot y}\ V_g^\herm\, M(\nu)\, V_g.
\end{equation}
Similarly, the indicator of the event $Y = y$ is the average over $\nu$ of $(-1)^{\nu \cdot (Y + y)}$. By \cref{eq:joint-direction} and by \cref{claim:joint-parity} for each mask, $E_y$ is therefore exactly the effect of decoding $y$ in the ideal cubic measurement of the padded polynomial. This holds also when some products coincide or when some outcomes have probability $0$.

\emph{Honest execution with a reference.} Both ideal procedures always pass the calibration, and by the previous step they assign the same effect $E_y$ after decoding. Since the measured qubits are discarded, both leave the state $\tr_{\regD}[(E_y \otimes I_{\regR})\rho_{\regD\regR}]$ on the reference. To compare the real execution with the ideal one, we apply the first guarantee of \cref{lem:1} to the padded phase of \cref{con:2}. This is legitimate, because $g$ is multilinear of degree at most $3$, every further monomial is a product of two distinct variables, and the padding adds no terms. We obtain a negligible trace error on the raw outcome, the calibration bit and the reference. Applying the same classical decoding in both executions does not increase it.

\emph{Lengths, decoding and hiding.} All instructions, probes included, have the dimensions $(m, \bar{r} + \bar{s})$ and the same precision, and the query and the reply are those of the padded cubic measurement. Hence, the fixed lengths and the query hiding of \cref{lem:1} apply directly. For total decoding, \cref{exp:10} replaces a malformed reply by the zero tuple before the deterministic cubic decoder is run. Every tuple of the prescribed format then gives a unique raw outcome, and the affine rule returns $Y$ also when the calibration fails.

\emph{The common matrix for a bit flag.} Let $\cR$ be an efficient responder with a bit flag and with advice that is fixed independently of the query coins, and consider the whole family of padded phases. \Cref{lem:1} gives one real symmetric matrix $W$ on the data. For each mask $\nu$, in the direction $\delta$ of \cref{claim:joint-parity} and with the decoder sign of \cref{eq:joint-direction}, we get
\begin{equation*}
    \left| \E_{\cM}\left[ \beta \cdot \ind\{\pass = 1\} \cdot (-1)^{\nu \cdot Y} \right] - \tr\left( W\, V_g^\herm\, M(\nu)\, V_g \right) \right| \leq 2^{-\eta},
\end{equation*}
Indeed, the trace against the appended plus states in \cref{eq:cub-common} is the compression by $V_+$ of \cref{eq:joint-compression}. We multiply the difference by $2^{-s}(-1)^{\nu \cdot y}$ and sum over $\nu$. The character identity selects $Y = y$ in the first term, \cref{eq:joint-inversion} gives $\tr(W E_y)$ in the second, and the absolute weights sum to $1$. Hence,
\begin{equation}\label{eq:joint-W}
    \left| \E_{\cM}\left[ \beta \cdot \ind\{\pass = 1,\, Y = y\} \right] - \tr(W E_y) \right| \leq 2^{-\eta}.
\end{equation}

\emph{Comparison with probes.} Consider the probe $\cM_P$ with the one-bit mask $\nu = 1$. It has no active auxiliary qubits, and its compressed observable is $P$. Since the responder and the padded dimensions are the same, the same matrix $W$ gives $|\sigma_P - \tr(WP)| \leq 2^{-\eta}$ for every $P \in \cP_m$. Now, $E_y$ is the compression by the real isometry $V_g$ of a product of commuting real orthogonal projectors, which is itself an orthogonal projector. Hence, $E_y$ is real symmetric with $0 \preceq E_y \preceq I$. Thus, $E_y = \sum_P e_y(P)\, P$ and $\tr(W E_y) = \sum_P e_y(P)\, \tr(WP)$, and replacing $\tr(WP)$ by $\sigma_P$ costs at most $|e_y(P)|\, 2^{-\eta}$ per term.

It remains to bound the coefficients. Since $E_y$ need not commute with $P$, we use positivity. Conjugating $-I \preceq P \preceq I$ by $E_y^{1/2}$ gives $-E_y \preceq E_y^{1/2} P E_y^{1/2} \preceq E_y$. Taking traces and using cyclicity gives $|\tr(E_y P)| \leq \tr(E_y) \leq 2^m$, and so $|e_y(P)| \leq 1$. Since there are at most $4^m$ basis elements, we conclude that
\begin{equation*}
    \left| \E_{\cM}\left[ \beta \cdot \ind\{\pass = 1,\, Y = y\} \right] - \sum_{P \in \cP_m} e_y(P)\, \sigma_P \right| \leq \left( 1 + \sum_P |e_y(P)| \right) 2^{-\eta} \leq (1 + 4^m)\, 2^{-\eta}.
\end{equation*}

\emph{Signed flags.} Given a responder with a signed flag, we consider two responders with a bit flag, one for each $b \in \{1, -1\}$. Each of them runs the given responder with the same advice, keeps its reply, and outputs the bit that says whether the flag equals $b$. One polynomial bounds the sizes of both. Once the format check of \cref{exp:10} is done, these bits are exactly $\ind\{\beta = b\}$ for the normalized signed flag. Indeed, on a malformed reply both bits are $0$, which is consistent with $\beta = 0$. The two responders may have different matrices, and for this reason we subtract only after the matrices have been eliminated. Both comparisons then use the same coefficients $e_y(P)$, and the weight of the joint outcome and the probe scores are linear in the flag. Since $\ind\{\beta = 1\} - \ind\{\beta = -1\} = \beta$, the total error is at most $2(1 + 4^m)\, 2^{-\eta}$, which proves \cref{eq:joint-probes}.
\end{proof}

We end this section with two remarks on how \cref{thm:6} is used.

\paragraph{Use with Adaptive Measurements.} We explain why the matrix $W$ is eliminated and why signed flags are allowed. Consider the probability that two measurements return two given outcomes and that both calibrations succeed. We analyze the second measurement first, and we count the first outcome and its calibration in a bit flag. The quantity $\tr(W\,\cdot\,)$ would predict the joint event. However, at the first measurement no experiment would then be available for the comparison, since \cref{lem:1} gives no algorithm for $W$.

In contrast, the probe scores give such an experiment for each summand. With the second probe fixed, the responder returns the first reply. Its flag is the decoded sign of the probe if the calibration of the probe succeeds, and $0$ otherwise. This flag, multiplied by the indicator of the first outcome and its calibration, is the product inside the probe expectation.

We emphasize that the comparison at the first measurement applies only if the responder can compute the flag without decoding the first reply. The original second instruction can be a function of the first outcome, whereas a fixed probe is not. In \cref{sec:10-2,sec:10-3}, we eliminate this dependence from the programs in between as well. After that, the responder can regenerate the decoder of the probe without the first decoding key. This extends the comparison to the joint event of \cref{exp:11}, in which a specified index is selected, all calibrations pass, specified outcomes are decoded, and a test of the view returns $1$.

\paragraph{Application to Teleportation.} As an example of an instruction, consider the $\CCZ$ gate in \cref{con:4}, where three auxiliary outcomes are needed together with the Bell outcomes. We start with three auxiliary qubits in the state $\ket{+}^{\otimes 3}$ and apply the cubic phase, which gives $2^{-3/2} \sum_{x \in \zo^3} (-1)^{x_1 x_2 x_3}\ket{x}$. Controlled flips then add the three chosen data bits into the auxiliary register, which is measured in the computational basis. The resulting bits determine a correction to the teleported state. Each such measurement after the addition is the parity of an auxiliary bit and a data bit before it.

Now, the Bell measurement acts on the same data qubits, and an instruction discards what it measures. So both sets of outcomes must come from one instruction. The two sets of observables commute, since after the controlled flips they act on different qubits. To obtain a joint measurement on the state before the flips, we conjugate both the auxiliary and the Bell observables back through one and the same circuit. Since the flips are real Cliffords, the results are again symmetric real Paulis.

\clearpage
\part{Adaptive Measurements with One Proof}
\section{Adaptive Measurements on Disjoint Registers}\label{sec:8}
In this section, we define the task of verifying a sequence of adaptive measurements with a single classical proof (\cref{def:6}). We give a protocol for this task in \cref{sec:9}, and we prove its security in \cref{sec:10}.

\paragraph{Motivation.} We consider the joint instructions of \cref{def:5}. Each measurement consumes a separate data register, and the registers may be entangled with each other. The sequence is \emph{adaptive}, that is, earlier outcomes determine later observables. For example, the first Bell measurement of a teleportation circuit calls for an $X$ correction on a qubit that the second measurement uses. Since $XZX = -Z$, this correction amounts to reversing the sign of the $Z \otimes Z$ observable of the second measurement. Thus, the registers can be disjoint, while the second instruction still depends on an outcome that the verifier wants to hide.

Our goal is that the prover obtains every next query with no further message from the verifier, and without learning the earlier decoded outcomes. In the construction of \cref{sec:9}, the public key therefore contains programs that decode each reply internally and pass on only an encryption of the outcomes. The prover sends all replies in one proof, and the verifier obtains the outcomes with its secret key.

\paragraph{Public Description and Private Input.} The verifier holds a private string $\theta$, and there is a public description $\desc$. The description fixes the length of $\theta$ and the number $\bidx$ of bits of an index $u \in \zo^{\bidx}$, which the prover may choose after it sees the public key. For each of $J$ disjoint registers, $\desc$ gives the following.
\begin{itemize}
    \item A classical circuit $\cM_j$ that selects an instruction.
    \item The number $m_j \geq 1$ of data qubits, a bound $\bar{r}_j \geq 0$ on the auxiliary qubits, and a bound $\bar{s}_j \geq 1$ on the number of observables.
    \item The exact outcome length $\ell_j \in \{0, \dots, \bar{s}_j\}$.
\end{itemize}
Each observable gives one outcome bit, and the exact lengths fix the input lengths of the later circuits. All sizes, lengths and counts are polynomially bounded in $\lambda$. Note that the dimensions fix the message lengths of \cref{thm:6} once $\lambda$ and the precision are chosen.

\paragraph{Admissible Private Inputs.} Given $\theta$, an index $u$ and a \emph{prefix} $y_{<j} = (y_1, \dots, y_{j-1})$ of earlier outcomes with $y_i \in \zo^{\ell_i}$, the instruction at position $j$ is $\cM_j(\theta, u, y_{<j})$. We call the private input $\theta$ \emph{admissible} if this instruction is valid under \cref{def:5}, respects the public bounds and specifies exactly $\ell_j$ observables. We require this for all positions, all indices and all prefixes of the prescribed lengths, including prefixes of probability zero. There are three reasons for the last requirement.
\begin{itemize}
    \item The prover can evaluate the published programs on inputs that never occur honestly.
    \item A query program uses the selection circuit on such inputs too.
    \item In \cref{sec:10}, we exchange a program for a different implementation of its function, which needs agreement on every input (\cref{exp:2}).
\end{itemize}

\paragraph{The Ideal Distribution.} The verifier recovers an outcome string $Y$ and a bit $\pass$ that says whether every reply passes its calibration. Ideally, $\pass = 1$ always. Let $\rho_u$ be the joint state of the data registers for the index $u$. A \emph{branch} is a full string $y = (y_1, \dots, y_J)$ of outcomes, whose total length is $\lseq = \sum_j \ell_j$. Let $E_j^{\theta, u}(y)$ be the effect of the outcome $y_j$ under the instruction that is selected by the prefix $y_{<j}$. This effect acts on the $m_j$ data qubits of register $j$ only. The ideal distribution is
\begin{equation}\label{eq:seq-ideal}
    \Pr_{\mathrm{id}}\left[ \pass = 1,\ Y = y \right] = \tr\Big( \rho_u \bigotimes_{j=1}^{J} E_j^{\theta, u}(y) \Big).
\end{equation}
Indeed, for a fixed branch, every instruction is determined. Iterating the rule for the reference register of \cref{sec:3-1} then gives the tensor product, because the effects act on distinct registers. This holds also when $\rho_u$ is entangled.

\paragraph{Protocol Syntax.} A protocol for adaptive measurements consists of three efficient algorithms.
\begin{itemize}
    \item $\setup(1^\lambda, \desc, \theta)$ is a randomized classical algorithm that outputs a public key $\pk$ and a secret verification key $\sk$, where $\pk$ contains $1^\lambda$ and $\desc$.
    \item The prover, given $\pk$, an index $u$ of its choice and the joint state $\rho_u$, sends a classical message $M$ that contains $u$ and a proof.
    \item The verifier, given $\sk$ and a well-formed message $M$, is a deterministic classical algorithm that returns $(\pass, Y)$, where $Y$ is returned in full even if the calibration fails.
\end{itemize}
Since an honest proof, too, can fail the calibration, we compare the joint law of $(\pass, Y)$ with \cref{eq:seq-ideal}.

\paragraph{Testing the View of the Prover.} An arbitrary quantum prover $\prv$ may keep a residual register $R$. We let a quantum test $B$ act on the view $(\pk, M, R)$, and we record its bit $b_B$, the parsed index $U$ and the result of the verification. For a malformed submission, we set $(\pass, Y) = (0, \bot)$. The parsed index is kept whenever possible, so that $U = \bot$ only when the index cannot be parsed at all.

\begin{experimentbox}{Testing the view of the prover}{exp:11}{(1^\lambda, \desc, \theta, \prv, B)}
\begin{boxsteps}
    \item Sample $(\pk, \sk) \samp \setup(1^\lambda, \desc, \theta)$.
    \item Run $(M, R) \samp \prv(\pk)$. Read $U$ from $M$, and let $U = \bot$ if it cannot be parsed.
    \item Compute $b_B \samp B(\pk, M, R)$.
    \item If $M$ is malformed, \kw{return} $(U, 0, \bot, b_B)$.
    \item Let $(\pass, Y)$ be the result of the verification of $M$ with $\sk$. \kw{Return} $(U, \pass, Y, b_B)$.
\end{boxsteps}
\end{experimentbox}

\begin{definition}[Verification of Adaptive Measurements]\label{def:6}
A protocol for adaptive measurements is a \emph{verification protocol for adaptive measurements} if the following hold for all public descriptions $\desc$, where the effects and the ideal law are as in \cref{eq:seq-ideal}. For the second and third items, fix any polynomial size bound. These items then hold for all sufficiently large $\lambda$ and for every prover $\prv$, test $B$ and shared quantum advice within the bound, where the advice is fixed across private inputs and is independent of the setup coins.
\begin{enumerate}
    \item \emph{Simultaneous completeness.} Let an admissible $\theta$ and a family of joint states $(\rho_u)_u$ be fixed independently of the setup. Then, with all but negligible probability over the setup, for every index $u$ simultaneously, the law of $(\pass, Y)$ for the honest prover is negligibly close in statistical distance to \cref{eq:seq-ideal}. Both bounds are uniform over the private input and the family of states.
    \item \emph{Multilinearity.} For each such prover, test and advice, there is a family of real multilinear forms $\Lambda_u$, whose $j$-th argument ranges over the real symmetric $2^{m_j} \times 2^{m_j}$ matrices, such that for every admissible $\theta$, in \cref{exp:11},
    \begin{equation*}
        \sum_{u, y} \left| \Pr_\theta\left[ U = u,\ \pass = 1,\ Y = y,\ b_B = 1 \right] - \Lambda_u\left( E_1^{\theta,u}(y), \dots, E_J^{\theta,u}(y) \right) \right| \leq 2^{-\lambda - 5}.
    \end{equation*}
    \item \emph{Hiding.} For every two admissible private inputs $\theta, \theta'$, the unconditional probabilities that $b_B = 1$ in \cref{exp:11} differ by at most $2^{-\lambda}$.
\end{enumerate}
\end{definition}

In \cref{sec:9}, we give a protocol and prove its simultaneous completeness. In \cref{sec:10}, we prove its multilinearity and hiding. We end this section with four remarks on \cref{exp:11} and \cref{def:6}.

\paragraph{The Two Uses of the Test.} The test $B$ has two uses. First, in the analysis of sampling (\cref{sec:12}), we need the joint probability that the prover selects $u$, that the calibration succeeds with the outcome $y$, and that $B$ returns $1$. Second, summing this probability over $u$ and $y$ omits the malformed submissions and the calibration failures, on which the view might still reveal $\theta$. Thus, $B$ is run on those as well, and we require hiding for the unconditional probability that $b_B = 1$.

\paragraph{The Test Runs before the Verification.} In \cref{sec:13-1}, we use \cref{exp:11} for a test that is chosen after the verdict and the sample are seen. There, for each possible output, the corresponding test is fixed in advance and counted only on that output. Since the classical verification leaves $R$ untouched, probabilities from separate experiments can be added, and no register ever undergoes two tests.

\paragraph{Why a Multilinear Form.} The ideal probability of \cref{eq:seq-ideal} is linear in each local effect when the others are fixed. A dishonest prover has no given state $\rho_u$, but \cref{thm:6} preserves the linearity through the probe scores. For a sequence, we therefore ask for one multilinear form per index, which predicts the joint probability whatever the private input and the branch are. In particular, suppose that neighbouring effects share a hidden Clifford, as in \cref{sec:12}. Then a single fixed form on the whole tuple can be averaged while this dependence stays intact.

\paragraph{No Positivity and No Conditioning.} We impose neither positivity nor a bound on the norm of the forms $\Lambda_u$. The reason is that, in \cref{sec:10}, the form is specified on tuples of basis Paulis. There, one probe per register is run, and the product of the resulting signs is averaged, where the product is counted as $0$ unless $U = u$, all calibrations succeed and $b_B = 1$. Each tuple is a separate experiment. Each value lies in $[-1, 1]$, but there is no reason for these values to come from one state, nor for the sum of their absolute values to be bounded independently of the dimensions. In \cref{sec:12}, we use only that the same form $\Lambda_u$ works for all private inputs $\theta$ and all branches $y$.

Finally, the prover may choose an index $u$ with arbitrarily small probability. Conditioning on $U = u$ could amplify the error, and it is undefined if $u$ is never chosen. Keeping $U = u$ inside the event allows us to sum the discrepancies over all indices without dividing.

\clearpage
\section{The Adaptive Measurement Protocol}\label{sec:9}
In this section, we construct our verification protocol for adaptive measurements (\cref{con:3}). We prove its simultaneous completeness, and we choose its parameters. Throughout, we fix a polynomially bounded public description $\desc$ as in \cref{sec:8}, and we use the security convention of \cref{sec:3-2}.

\begin{theorem}[Adaptive Measurements]\label{thm:7}
Assume that there exist a two-round $\OSP$ scheme (\cref{def:1}), a short lossy encryption scheme (\cref{def:2}) and an indistinguishability obfuscator with exact functionality (\cref{exp:2}), all with the security convention of \cref{sec:3-2}. Then, for every polynomially bounded public description as in \cref{sec:8}, \cref{con:3} is an efficient protocol that satisfies \cref{def:6}. That is, it satisfies
\begin{enumerate}
    \item simultaneous completeness for all indices,
    \item multilinearity in the measurement effects, with one family of forms that serves every admissible private input and every outcome string, and
    \item hiding of the private input for the unconditional test of the view of the prover.
\end{enumerate}
\end{theorem}

\begin{corollary}[Adaptive Measurements from $\LWE$ and Obfuscation]\label{cor:6}
Assume indistinguishability obfuscation with exact functionality as in \cref{exp:2} and the $\LWE$ assumption of \cref{sec:3-4}. Then every polynomially bounded public description as in \cref{sec:8} has an efficient protocol that satisfies \cref{def:6}.
\end{corollary}
\begin{proof}
This follows from \cref{cor:2,thm:7}.
\end{proof}

The section is organized as follows. We first give the protocol. In \cref{sec:9-1}, we prove its simultaneous completeness. In \cref{sec:9-2}, we choose the parameters, and we derive \cref{thm:7} from the security lemma (\cref{lem:2}), which we prove in \cref{sec:10}.

\paragraph{Main Idea.} For a single register, the honest prover answers a public query of \cref{con:2} with its measurement bits and the replies for the encrypted gates. The verifier regenerates the decoding key for this query from its secret key, recovers the outcome and checks the calibration products of \cref{sec:6-1}. For several registers, the next query depends on the earlier outcomes, which the prover must not learn. We therefore publish obfuscated programs of two kinds.
\begin{itemize}
    \item A \emph{query program} $Q_j$ gives the prover the query for register $j$. The program $Q_1$ is evaluated on the index $u$ and a fresh random string $\zpr$. Each later program $Q_j$ takes these two strings and a ciphertext that holds the preceding outcomes. We call the full input $a_j$ of $Q_j$ its \emph{address}.
    \item The \emph{update programs} turn an address and a reply into the ciphertext for the next address. First comes the \emph{top update}, which decodes the reply and encrypts the prefix of outcomes, extended by the new one. Every other update re-encrypts this prefix under a key with a smaller bound on the ciphertext length.
\end{itemize}
In this way, the top update can take a long reply as its input, whereas the next address contains only the last ciphertext. The prover sends the index, the string $\zpr$ and all replies in one message. The verifier checks every reply itself, including the last one, which no program takes as an input.

\paragraph{Notation.} There are $J$ registers, with $\ell_j$ outcome bits at register $j$ and $\lseq = \sum_j \ell_j$. The levels of the updates are numbered from $0$ at the bottom to $K$ at the top, and $\ct_{j,i}$ denotes the encryption of the prefix through position $j$ at level $i$. The string of the prover, the addresses and their relation are
\begin{equation*}
    |\zpr| = 4\,(\bidx + \lseq + \lambda + 1), \qquad \xpr = (u, \zpr), \qquad a_1 = \xpr, \qquad a_{j+1} = (\xpr, \ct_{j,0}) \quad (1 \leq j < J).
\end{equation*}
The top update $T_{j,K}$ produces the first ciphertext, and each lower update $T_{j,i}$ converts a ciphertext at level $i + 1$ into one at level $i$. At level $i$, the encryption parameter $h_i$ is the bound on the length of the ciphertext of one bit. The $K + 1$ levels allow the successive decreases of the ciphertext length. A common precision $\eta$ controls the errors of the query hiding and of the probe comparison of \cref{thm:6}. All parameters are set in \cref{sec:9-2}.

\paragraph{Encoding of Prefixes.} We fix an encoding so that the programs are defined on every input. A prefix is padded on the right with zeros to $\lseq$ bits, and its bits are encrypted separately. Each ciphertext is padded on the right with zeros to $h_i$ bits at level $i$. To read a block, a program strips the padding and decrypts each bit. If any decryption fails, the entire string is replaced by $0^{\lseq}$.

\paragraph{Query Tapes.} The decoding key that the top update recovers must equal the one that the verifier regenerates from its setup data. Therefore, the random tape of a query is a deterministic function of the address and the setup coins. The tape has two parts.
\begin{itemize}
    \item \emph{A puncturable PRF.} At position $j$, the query PRF with key $k_j$ maps addresses to strings of length $t_j$. Here, $t_j$ bounds the randomness of \cref{con:2} for the dimensions $(m_j, \bar{r}_j, \bar{s}_j)$ at precision $\eta$, and shorter executions ignore the unused bits. The PRF exists by \cref{thm:3}. With it, the security proof can change the tape at a single address and keep it everywhere else.
    \item \emph{A random affine mask.} Independently of the keys, the setup samples at each position $j$ a uniform matrix $\Daff{j} \in \F_2^{t_j \times |\zpr|}$ and an independent uniform offset $\vaff{j} \in \F_2^{t_j}$. We need the mask for simultaneous completeness, and it adapts the key-reuse argument of~\cite{Cakan}. Since the ciphertext may change with every query whereas the string of the prover does not, each mask is evaluated on $\zpr$ only.
\end{itemize}
The tape at an address $a$ that contains $\zpr$ is
\begin{equation*}
    \tape_j(a) = F_{k_j}(a) + \Daff{j}\, \zpr + \vaff{j} \qquad \text{over } \F_2.
\end{equation*}
For any fixed address, the offset alone makes the tape uniform over the setup. With the setup fixed, the query program, the top update and the verifier recover one and the same tape.

\paragraph{Encryption Coins.} For each $j < J$ and each level $0 \leq i \leq K$, the update $T_{j,i}$ uses a real key pair $(\ek_{j,i}, \dk_{j,i})$ at parameter $h_i$ (\cref{def:2}). The lossy mode is used only in the proof. The update $T_{j,i}$ has its own PRF key $k'_{j,i}$, and it derives its coins from its \emph{entire input}.
\begin{itemize}
    \item At level $K$, the input consists of the address and the reply. The reply has a fixed length, since receiver fields of variable length carry their lengths and are padded on the right with zeros to the public bound (\cref{sec:6-1}).
    \item At lower levels, the input is the block of the preceding bit ciphertexts, which has $\lseq \cdot h_{i+1}$ bits.
\end{itemize}
The output of the PRF is split into $\lseq$ tapes, one for each bit of the padded prefix. Each tape has the public tape length of the bit encryption at parameter $h_i$. In the boxes below, \emph{encrypting at level $i$} means encrypting with $\ek_{j,i}$ on these tapes.

\paragraph{Generating a Query.} The query program and the top update share a private computation $\GenQ_j(a_j)$, which returns a query $q_j$ and its decoding key $k_{\mathrm{dec},j}$. For $j = 1$, the prefix is empty. Otherwise, $\GenQ_j$ decrypts the block in $a_j$ with $\dk_{j-1,0}$ and takes the first $\sum_{i < j} \ell_i$ bits as the prefix $y_{<j}$. It then runs the query algorithm of \cref{con:2} for the instruction $\cM_j(\theta, u, y_{<j})$ on the tape $\tape_j(a_j)$, where $u$ is the index in $a_j$.

\paragraph{The Algorithms.} We now give the setup, the four kinds of programs, the prover and the verifier.

\begin{constructionbox}{Setting up the sequence}{con:3}{\setup(1^\lambda, \desc, \theta)}
\begin{boxsteps}
    \item For each position $j$, generate the query PRF key $k_j$ and sample the uniform mask components $\Daff{j}$ and $\vaff{j}$. Every draw, here and in the next step, uses independent coins.
    \item For each $j < J$ and each level $0 \leq i \leq K$, sample $(\ek_{j,i}, \dk_{j,i}) \samp \gen(1^{h_i})$ and generate the update PRF key $k'_{j,i}$.
    \item Pad the circuits $Q_j, T_{j,K}, \dots, T_{j,0}$ defined below to the public sizes of \cref{sec:9-2}, where there are no updates for $j = J$. Obfuscate each circuit separately with fresh coins.
    \item \kw{Return} the public key $\pk$, which consists of $1^\lambda$, the public description $\desc$ and the obfuscations, and the secret key $\sk$, which consists of all setup data, including $\theta$ and the public key.
\end{boxsteps}
\end{constructionbox}

\begin{continuationbox}{con:3}{Obtaining a query}{Q_j(a_j)}
\begin{boxsteps}
    \item Compute $(q_j, k_{\mathrm{dec},j}) = \GenQ_j(a_j)$.
    \item \kw{Return} $q_j$.
\end{boxsteps}
\end{continuationbox}

\begin{continuationbox}{con:3}{Appending an outcome}{T_{j,K}(a_j, r_j)}
\begin{boxsteps}
    \item Recover the prefix $y_{<j}$ and the decoding key $k_{\mathrm{dec},j}$ as in $\GenQ_j(a_j)$.
    \item Decode $r_j$ with this key as in \cref{con:2}, using the all-zero tuple of \cref{exp:10} if $r_j$ fails the public format check. Let $(\pass_j, y_j)$ be the result.
    \item \kw{Return} $\ct_{j,K}$, the encryption at level $K$ of the padded string $(y_{<j}, y_j)$, on the tapes derived from the original input $(a_j, r_j)$.
\end{boxsteps}
\end{continuationbox}

\begin{continuationbox}{con:3}{Re-encrypting the prefix}{T_{j,i}(\ct_{j,i+1}),\ i < K}
\begin{boxsteps}
    \item Decrypt the block $\ct_{j,i+1}$ with $\dk_{j,i+1}$, with the failure convention above.
    \item \kw{Return} $\ct_{j,i}$, the encryption at level $i$ of the recovered string, on the tapes derived from $\ct_{j,i+1}$.
\end{boxsteps}
\end{continuationbox}

\begin{continuationbox}{con:3}{Producing the proof}{\mathsf{Prover}(\pk, u, \rho_u)}
\begin{boxsteps}
    \item Choose $\zpr$ uniformly and set $a_1 = \xpr = (u, \zpr)$.
    \item For $j = 1, \dots, J$, compute $Q_j(a_j)$ and answer it on register $j$ with the response algorithm of \cref{con:2} to obtain $r_j$. If $j < J$, evaluate $T_{j,K}(a_j, r_j)$ and then $T_{j,K-1}, \dots, T_{j,0}$ in succession, and set $a_{j+1} = (\xpr, \ct_{j,0})$.
    \item \kw{Return} $M = (u, \zpr, r_1, \dots, r_J)$.
\end{boxsteps}
\end{continuationbox}

\begin{continuationbox}{con:3}{Checking the sequence}{\mathsf{Verifier}(\sk, M)}
\begin{boxsteps}
    \item Check the format and the lengths of $M = (u, \zpr, r_1, \dots, r_J)$, together with the public field and padding checks that \cref{exp:10} prescribes for each $r_j$. If a check fails, \kw{return} $(0, \bot)$.
    \item Starting at $a_1 = (u, \zpr)$, for $j = 1, \dots, J$, regenerate the private key component of $\GenQ_j(a_j)$ and decode $r_j$ to obtain $(\pass_j, y_j)$. For $j < J$, reconstruct $a_{j+1}$ with the public updates.
    \item \kw{Return} $\left( \bigwedge_{j=1}^{J} \pass_j,\ (y_1, \dots, y_J) \right)$.
\end{boxsteps}
\end{continuationbox}

We note three points about the construction.
\begin{itemize}
    \item \emph{Padding before obfuscation.} Each program is padded to a common size with the circuits that it is compared with in the security proof. This is needed because \cref{exp:2} requires equal sizes in addition to identical functionality.
    \item \emph{Failed calibrations.} The top update always appends the decoded outcome, also when the calibration fails. This is necessary because, after a failed check, the verifier must still be able to follow the remaining path.
    \item \emph{One path.} The updates $T_{j,K}, \dots, T_{j,0}$ map an address and a reply deterministically to the next ciphertext. Hence, the submitted strings determine one path only, whatever other inputs the prover evaluated the programs on.
\end{itemize}

\paragraph{Efficiency.} There is one query program per register, and there are constantly many updates from one query to the next. Every program has polynomial size for the parameters of \cref{sec:9-2}. Along the path, each program is evaluated at most once, by the prover and by the verifier, and the honest prover runs one quantum response algorithm of \cref{con:2} per register. Completeness needs correct decryption at every level along the path. For large $\lambda$, even the smallest parameter $h_0$ meets the correctness threshold of \cref{def:2}.

\subsection{Proof of Simultaneous Completeness}\label{sec:9-1}
In this section, we prove that \cref{con:3} satisfies the simultaneous completeness clause of \cref{def:6}.

\paragraph{Overview of the Proof.} The proof has the following three steps.
\begin{enumerate}
    \item We show that the encrypted prefixes agree with the outcomes of the verifier (\cref{claim:path}).
    \item We compare the honest execution with the ideal one for each index, on average over the masks (\cref{claim:mean}).
    \item We show that, for typical masks, the honest law is close to this average for all indices at once (\cref{claim:masks}).
\end{enumerate}
We first state the three claims and deduce simultaneous completeness from them, and we then prove the claims.

\paragraph{Consistency of Prefixes.} The first claim holds for arbitrary well-formed submissions. We use it here for the honest prover, and again for arbitrary provers in \cref{sec:10-3}.

\begin{claim}[Consistency of Prefixes]\label{claim:path}
Suppose that, at every level, the encryption parameter is large enough for the correctness of \cref{def:2}. Fix an admissible $\theta$, a real setup of \cref{con:3} on $\theta$ and a well-formed submission. Then, for all $1 \leq j \leq J$, the computation $\GenQ_j$ at the reconstructed address $a_j$ uses a prefix that equals the first $j - 1$ outcomes of the verifier.
\end{claim}

\paragraph{Averaging over the Masks.} Fix an admissible $\theta$ and a family $(\rho_u)_u$ independently of the setup. The honest prover only evaluates the obfuscations. Thus, by exact functionality, we can replace them by the underlying functions. We also fix all independent setup coins other than the masks. The programs and all other objects that depend on the masks remain random variables.

\begin{claim}[The Mean Honest Distribution]\label{claim:mean}
Let an admissible $\theta$ and a family $(\rho_u)_u$ be fixed independently of the setup of \cref{con:3}, and fix the independent setup coins except the affine masks. Consider the law of $(\pass, Y)$ for the honest prover, averaged over the masks. Then, for every index $u$ and every prover string $\zpr$, this law is negligibly close in statistical distance to the ideal law of \cref{eq:seq-ideal}, uniformly in all the fixed data.
\end{claim}

\paragraph{One Setup for All Indices.} The error of \cref{claim:mean} is negligible, but summed over the $2^{\bidx}$ indices it need not be. Therefore, we use a union bound only for the deviations from the mean, and we add the error of the mean afterwards. Since the failures of the calibration have ideal mass zero, merging them all into a single symbol keeps the distance to the ideal law. We thus consider $2^{\lseq}$ successful strings and one failure symbol as \emph{labels}, and we aim for a deviation of at most $2^{-\lambda - \lseq}$ per label.

\begin{claim}[Concentration over the Masks]\label{claim:masks}
Let $\theta$ be admissible, let $\theta$ and $(\rho_u)_u$ be fixed independently of the setup of \cref{con:3}, and fix the independent setup coins other than the masks. Merge all calibration failures into a single symbol, and consider the law of this symbol and the successful outcomes for the honest prover, averaged over the coins of the prover. Then, with all but negligible probability over the masks, this law is within statistical distance $2^{-\lambda}$ of its own mean over the masks, for all indices $u$ at once. The bound on the exceptional probability does not depend on the fixed data.
\end{claim}

\paragraph{Completing the Proof.} We average the bound of \cref{claim:mean} over a uniform $\zpr$. By the convexity of the statistical distance, the mean law of \cref{claim:masks} is negligibly close to the ideal law. On the good event of \cref{claim:masks}, the triangle inequality shows that the distance to the ideal law is at most $2^{-\lambda}$ plus a negligible term at every index. The same bound holds with the failures separated, since the ideal law gives each failure zero mass. Finally, the exceptional probability is bounded uniformly in the other setup coins, and we average over them. This proves the simultaneous completeness clause of \cref{def:6}.

It remains to prove the three claims.

\begin{proof}[Proof of \cref{claim:path}]
We argue by induction on $j$ along the reconstructed path. Both prefixes are empty at the start. Suppose that they agree at some $j < J$. Then the instruction and the tape of the top update are those of the verifier. Since the obfuscation preserves the function exactly, the update obtains the same decoding key as the verifier. Hence, it encrypts the same extended prefix, also after a failed calibration. Every bit encryption is under a supported real key with some fixed tape. Since correctness holds for every tape, decryption recovers the prefix at all lower levels and at the next query.
\end{proof}

\begin{proof}[Proof of \cref{claim:mean}]
The honest submission is well formed. Indeed, it consists of an index of $\bidx$ bits, a string $\zpr$ of the prescribed length and one reply per register, and the response algorithm of \cref{con:2} fills the fields and the padding. Hence, by \cref{claim:path}, each instruction circuit receives the prefix that the verifier decodes.

\emph{The tapes are uniform.} Consider the history up to the point where the prover obtains the address $a_j$. It consists of the program evaluations, the replies and the decoded outcomes so far, but not of the descriptions of the programs. This history involves only the masks of the earlier positions, and the honest prover has used no information about the remaining masks. Thus, given the history, the offset $\vaff{j}$ is uniform and independent of the rest of the quantum state and of $\Daff{j}$. Since the address and the PRF key are fixed, the tape $\tape_j(a_j)$ is uniform.

\emph{Ideal measurements.} We now replace the measurements by ideal ones, starting from the last register and moving backwards. Consider the replacement at position $j$, where all later measurements are already ideal. For a fixed history, the instruction at position $j$ is valid by admissibility, and the tape in the query generator is uniform. We take all untouched registers as the reference. Then the first item of \cref{thm:6} gives a negligible trace distance on the calibration bit, the outcome and the reference. With the private input, the index and the earlier prefix fixed, the ideal measurements that remain form one channel. This channel is the same in both experiments, and thus it cannot increase the distance. Averaging over the common history and summing the uniform negligible errors over the polynomially many positions proves the claim.
\end{proof}

\begin{proof}[Proof of \cref{claim:masks}]
Fix an index and a label, and let $p_z$ be the probability of the label when $\zpr = z$, on average over the randomness of the honest response.

\emph{The probability depends only on the mask values at $z$.} The string $z$ is part of every address on the path. At position $j$, the query program and the verifier use the same mask value $\Daff{j} z + \vaff{j}$, and for $j < J$ so does the top update. The lower updates are deterministic functions of the ciphertexts so produced. Hence, $p_z$ is a function of the mask values at $z$ only.

\emph{Pairwise independence.} For distinct strings $z, z'$, the vectors $(z, 1)$ and $(z', 1)$ are linearly independent over $\F_2$. Thus, each uniform row of the augmented matrix $(\Daff{j}, \vaff{j})$ takes independent fair values at $z$ and $z'$. Since the rows and the positions are independent, the variables $p_z$ are pairwise independent.

\emph{Concentration.} Let $b_z = |\zpr| = 4(\bidx + \lseq + \lambda + 1)$. The probability of the label at one setup is $2^{-b_z}\sum_z p_z$. Since the cross covariances vanish and $0 \leq p_z \leq 1$, we have
\begin{equation*}
    \mathrm{Var}\Big( 2^{-b_z} \sum_z p_z \Big) \leq 2^{-b_z}.
\end{equation*}
We apply Chebyshev's inequality at the deviation $2^{-\lambda - \lseq}$, and we take a union bound over the at most $2^{\lseq + 1}$ labels and the $2^{\bidx}$ indices. Thus, the exceptional probability is at most
\begin{equation*}
    2^{\bidx} \left( 2^{\lseq} + 1 \right) 2^{2\lambda + 2\lseq - b_z} \leq 2^{-2\lambda - \lseq - 3\bidx - 3}.
\end{equation*}
Outside the exceptional event, half the sum of the deviations at each index is at most $(2^{\lseq} + 1)\, 2^{-\lambda - \lseq}/2 \leq 2^{-\lambda}$.
\end{proof}

\subsection{Choice of Parameters}\label{sec:9-2}
In this section, we choose the parameters of \cref{con:3}, and we derive \cref{thm:7} from the security lemma of \cref{sec:10}.

\paragraph{The Main Constraint.} The security proof contains two sums over addresses in \cref{sec:10-3}. One sum is over the candidate addresses of the submitted path, and for each of them there is a sum over every other address at which queries are compared. With addresses of length at most $\Amax$, these sums can multiply the query hiding error $2^{-\eta}$ of \cref{thm:6} by $2^{2\Amax}$. Now, longer addresses need a higher precision $\eta$, which can lengthen the reply. The way out is that only the top update takes the reply as an input, whereas the next address receives only the bottom ciphertext. Thus, we choose the parameters in the following order.
\begin{enumerate}
    \item We choose the bottom parameter $h_0$, which fixes the length of the addresses.
    \item We fix the precision $\eta$, and with it the length of the replies.
    \item We take enough levels to accommodate the reply.
    \item We choose the parameters of the PRFs and then of the obfuscation.
\end{enumerate}

\paragraph{The Counting Constant.} We let
\begin{equation*}
    \mu = 100 + \lambda + J + |\xpr| + \lseq + 2\sum_j m_j,
\end{equation*}
so that $J \cdot 2^{|\xpr| + \lseq} \prod_j 4^{m_j} < 2^{\mu}$. This constant covers all the choices of a position, an index, a prover string, an outcome and a Pauli label.

\paragraph{The Parameters.} The following table lists the parameters in the order in which they are chosen.

\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{0.15\textwidth}p{0.44\textwidth}p{0.33\textwidth}@{}}
\hline
Parameter & Choice or bound & Purpose \\
\hline
Bottom level & $h_0 \geq \mu^4$, with key advantage at most $2^{-12\mu}$ for all $h \geq h_0$ & pay once for changing a key \\
Address & $\Amax = |\xpr| + \lseq\, h_0$ & count the possible addresses \\
Precision & $\eta = 12\,(\mu + \Amax)$ & pay for two sums over addresses \\
Reply & $\Rmax$, the largest reply length in \cref{thm:6} at precision $\eta$ & bound the input of the top update \\
Other levels & $h_{i+1} = \lceil h_i^{3/2} \rceil$ up to level $K$ & bound the cost of replacing plaintexts \\
PRFs, then $\io$ & advantage at most $\xi$ (see below) & pay for changes at single inputs \\
\hline
\end{tabular}
\end{center}

\paragraph{The Bottom Level.} Key hiding with the exponent $\alsec$ requires $h_0^{\alsec} \geq 12\mu$. For any fixed integer $a \geq 1/\alsec$, we take $h_0 = \max\{\mu^4, (12\mu)^a\}$. For large $\lambda$, all $h \geq h_0$ meet the correctness threshold. Further, given a polynomial size bound, the estimate on the key advantage holds on this whole range. Note that $h_0$ is polynomial in $\lambda$ and at least $\lambda$. Hence, the address bound, the precision and the public dimensions are all polynomial in $h_0$. By the efficiency and the fixed lengths of \cref{thm:6}, the reply bound $\Rmax$ is polynomial in $h_0$ as well.

\paragraph{The Number of Levels.} At each level, the statistical guarantee of \cref{def:2} has to pay for one change of plaintext per input of the update. Let $\din{i}$ be an upper bound on the input length at level $i$. At the top, $\din{K} = \Amax + \Rmax \leq h_0^{c}$ for a fixed constant $c$ and large $\lambda$. Since $h_K \geq h_0^{(3/2)^K}$, a constant $K \geq 2$ with $2(3/2)^K > c$ gives $\din{K} \leq h_K^2/4$ eventually. At the lower levels,
\begin{equation*}
    \din{i} = \lseq\, h_{i+1} \leq 2\mu\, h_i^{3/2} \leq h_i^2/4,
\end{equation*}
where we used $h_i \geq \mu^4$ and $\mu \geq 100$. As a consequence, we can sum the statistical losses per bit at a fixed lossy key over at most $2^{\din{i}}$ inputs and then average over the key. This gives at most $2^{\din{i}}\, 2^{-h_i^2} \leq 2^{-3h_i^2/4}$.

\paragraph{PRFs and Obfuscation.} The computational comparisons must cover the changes at each input of an update and the two sums over at most $2^{\Amax}$ addresses each. We set the common target for the advantage to
\begin{equation*}
    \xi = 2^{-12\,\left( \mu + \Amax + \max_{0 \leq a \leq K} \din{a} \right)}.
\end{equation*}
Thus, even after multiplying $\xi$ by the number of inputs of any level, or by the square of the number of addresses, at most $2^{-12\mu}$ is left. The remaining factors per comparison are accounted for in \cref{sec:10-2,sec:10-3}. The order of the choices is as follows.
\begin{enumerate}
    \item We choose the PRF parameters for an advantage of at most $\xi$. This is possible, since all PRF domains and ranges are already fixed. This choice determines the lengths of the full and of the punctured keys that the programs must store.
    \item We pad the programs, so that \cref{exp:2} applies to circuits of equal size. The padded size fits either kind of key, the threshold and the stored value for the input that is being changed (\cref{sec:10-2}), and, for queries, the extra branch at the distinguished address (\cref{sec:10-3}).
    \item We choose the obfuscation parameter for the advantage $\xi$.
\end{enumerate}
No query, reply or ciphertext length is affected by the padding or the obfuscation. Each negative logarithm of a required advantage is polynomial in $\lambda$ at the time when its parameter is chosen. Thus, polynomial choices that are at least $\lambda$ exist, and the later polynomial overheads are covered.

\begin{proof}[Proof of \cref{thm:7}]
The polynomial running time follows from the bounds on the parameters. Simultaneous completeness is proved in \cref{sec:9-1}, for each fixed admissible input and family of states. That proof uses the two-round $\OSP$ scheme, the exact functionality of the obfuscation and the correctness of the real encryption on every tape. Multilinearity and hiding follow from \cref{lem:2}, applied to \cref{con:3} with the parameters of this section, for each fixed prover, test and shared advice.
\end{proof}

\clearpage
\section{Security of the Adaptive Protocol}\label{sec:10}
In this section, we prove that \cref{con:3} satisfies the multilinearity and hiding clauses of \cref{def:6}. Throughout, we fix the public description $\desc$, an efficient prover $\prv$, a test $B$ of its view, and quantum advice that is shared by the prover and the test, all independent of the setup.

\begin{lemma}[Security of the Sequence]\label{lem:2}
Assume a two-round $\OSP$ scheme, a short lossy encryption scheme and an indistinguishability obfuscator with exact functionality, with the security convention of \cref{thm:7}. Then \cref{con:3}, with the parameters of \cref{sec:9-2}, satisfies the multilinearity and hiding clauses of \cref{def:6}, where for a fixed prover, view test and shared advice, one family of forms serves every admissible private input and every branch. More precisely, with $\mu = \lambda + J + |\xpr| + \lseq + 2\sum_i m_i + 100$ as in \cref{sec:9-2}, the hiding error and the multilinearity error are at most
\begin{equation*}
    2J \cdot 2^{-8\mu} \leq 2^{-\lambda} \qquad \text{and} \qquad J \cdot 2^{|\xpr| + \lseq + 2\sum_i m_i} \cdot 2^{-8\mu} \leq 2^{-\lambda - 5},
\end{equation*}
respectively.
\end{lemma}

Recall the two guarantees. Multilinearity asks, for each index, for a form that is linear in every effect. This form predicts the probability that the index is chosen, every check passes with the specified outcomes, and the test is positive. The error is the sum of the absolute discrepancies over the indices and the branches. Hiding compares the probability of a positive test under two admissible private inputs with the same prover, test and advice, where rejected and malformed submissions count.

\paragraph{Overview of the Proof.} A query program can be evaluated by the prover at many addresses, whereas the decoding by the verifier happens at exactly one address, which is fixed by the submission. Accordingly, we use two properties of a single query from \cref{thm:6}.
\begin{enumerate}
    \item \emph{Probe comparison} at the decoding address. The contribution of the desired outcome is close to a weighted sum of expected probe signs. Here, a sign is $+1$ for the bit $0$, $-1$ for the bit $1$ and $0$ on a failed check, and the weights are the coefficients of the desired effect in the Pauli basis.
    \item \emph{Query hiding} at all other addresses. Only the public query is needed there. Thus, the instruction can be changed to the same fixed probe, which has the common dimensions and precision.
\end{enumerate}
The responder of the probe comparison receives a public query and nothing else. At the positions $1, \dots, J - 1$, it must also supply the $K + 1$ update programs. However, the top update $T_{j,K}$ decodes the reply, and for this it needs exactly the decoding key that the responder lacks. We resolve this as follows.
\begin{itemize}
    \item \emph{Working backwards.} We replace the query programs and the update programs starting at the last position and moving backwards. This adapts the order of simulation of~\cite{Cakan}. No update leaves the last query, and once the last query is a fixed probe, it requires none of the earlier outcomes.
    \item \emph{Zero updates.} Each preceding update that feeds a probe can then be changed to a \emph{zero update}. A zero update encrypts zeros under a lossy key, and it derives its coins from its own arguments. These are the address and the reply for the top update, and the incoming ciphertext for a lower one. In this way, at a position $j < J$, the decoder is removed from $T_{j,K}$, while the measurement experiment keeps it for scoring.
\end{itemize}
One step for a position $j < J$ proceeds through the following stages.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llll@{}}
\hline
Stage & Query at $j$ & Updates out of $j$ & Positions after $j$ \\
\hline
Before the step & original & original & probes, zero updates \\
Updates changed & original & zero & probes, zero updates \\
Query changed & probe & zero & probes, zero updates \\
\hline
\end{tabular}
\end{center}

We first use these steps for a designated pair of an index and coins of the prover. The events for different coin strings are disjoint, and summing them gives back the probability at the index in question. This sum is paid for by the length of the pair, which enters the parameters. For hiding, there is no restriction on the submission and only the test bit is counted, so that query hiding applies at every address.

The section is organized as follows. In \cref{sec:10-1}, we define the experiment with a suffix of probes, and we state the two lemmas that carry out one step (\cref{lem:3,lem:4}). We prove them in \cref{sec:10-2,sec:10-3}, and we derive \cref{lem:2} in \cref{sec:10-4}.

\subsection{The Probe Experiment}\label{sec:10-1}
In this section, we define the experiment that interpolates between the original instructions and fixed probes (\cref{exp:12}). We then state the two lemmas that move one position from the first kind to the second.

\paragraph{The Fixed Data.} Fix, independently of the setup, an admissible $\theta$, a pair $\xpr = (u, \zpr)$ of an index and coins of the prover, and a desired outcome $y = (y_1, \dots, y_J)$. Let $0 \leq j \leq J$ be the number of original instructions that remain. For each $i > j$, fix a Pauli $P_i \in \cP_{m_i}$ from the unsigned symmetric Pauli basis of the data qubits of register $i$. The probe for $P_i$ keeps the public bounds, has no auxiliary qubits in its ideal measurement, and measures only $P_i$.

\paragraph{Scoring.} For the designated pair $\xpr = (u, \zpr)$, let $\cE_{\xpr}$ be the event that the following three conditions hold in \cref{exp:11}.
\begin{itemize}
    \item The submission passes the public check of \cref{con:3} on the field lengths and the padding.
    \item The pair matches, that is, the parsed index is $U = u$ and the submitted prover string is $\zpr$.
    \item The test returns $b_B = 1$.
\end{itemize}
On this event, let $\pass_i$ and $Y_i$ be the calibration bit and the decoded outcome at position $i$, and let $Y_{i,1}$ be the single bit of a probe. We define the factors
\begin{equation*}
    I_i = \ind\{\pass_i = 1,\ Y_i = y_i\} \quad \text{(original instruction)}, \qquad \Spr{i} = \ind\{\pass_i = 1\}\, (-1)^{Y_{i,1}} \quad \text{(probe)}.
\end{equation*}
The \emph{score} is the product of the factors, and it is $0$ outside $\cE_{\xpr}$.

\begin{experimentbox}{A suffix of probes}{exp:12}{(1^\lambda, \desc, \theta, \xpr, y, j, P_{>j}, \prv, B)}
\begin{boxsteps}
    \item For each position $i$, sample the query PRF key and the affine mask as in \cref{con:3}. For each $i < J$, sample independent update PRF keys at every level, together with real encryption pairs when $i \leq j$ and independent lossy public keys when $i > j$.
    \item Use the original circuits up to position $j$, including the updates out of $j$ if they are present. For $i > j$, let $Q_i$ generate the probe for $P_i$ without decrypting a prefix. For every $i$, use the query tape $\tape_i(a_i)$ of \cref{con:3}. Let each update out of a position $i > j$ encrypt $0^{\lseq}$, with coins from its PRF applied to its full input.
    \item Pad and independently obfuscate all circuits as in \cref{con:3}. Run the prover and the test as in \cref{exp:11}. Outside $\cE_{\xpr}$, \kw{return} $0$.
    \item Reconstruct the path with the published updates. At each address $a_i$, regenerate the decoder of the instruction or of the probe from $\tape_i(a_i)$ and decode the submitted reply.
    \item \kw{Return} $\prod_{i \leq j} I_i \cdot \prod_{i > j} \Spr{i}$.
\end{boxsteps}
\end{experimentbox}

We note three points about \cref{exp:12}.
\begin{itemize}
    \item \emph{Why a product.} We use a product so that \cref{thm:6} can be applied position by position. Indeed, when the outgoing updates encrypt zeros, the responder reconstructs every later address and never decodes the current reply. It holds the decoding keys of all other positions and returns, as a signed flag, the product of the factors that belong to them. In the measurement experiment, the current reply is then decoded, and the missing factor is multiplied in.
    \item \emph{Lengths.} A probe bit may replace an outcome of a different length, and every zero update still encrypts a string of length $\lseq$.
    \item \emph{Full inputs.} A probe program treats the incoming ciphertext as a part of its address and does not decrypt it. A zero update uses its entire input for its coins, although its plaintext is fixed. This allows us to change the coins at one input in the proof of \cref{lem:3}, while preserving them at every other input.
\end{itemize}

\paragraph{The Expected Score.} We denote the expected score of \cref{exp:12} by
\begin{equation*}
    s_j^{\xpr}(P_{>j}) = \E\Big[ \ind_{\cE_{\xpr}} \prod_{i \leq j} I_i \prod_{i > j} \Spr{i} \Big],
\end{equation*}
where we suppress $\theta$ and $y$. Consider the two endpoints.
\begin{itemize}
    \item For $j = J$, every factor is an indicator. Thus, $s_J^{\xpr}$ is the joint probability of the designated pair, a positive test, a successful calibration and the outcome $y$.
    \item For $j = 0$, all queries measure fixed Paulis and all updates encrypt zeros. Hence, the distribution of the public key is independent of $\theta$. Since the product then contains only calibrated probe signs, $s_0^{\xpr}(P_1, \dots, P_J)$ is independent of $y$ as well.
\end{itemize}

\paragraph{Convention.} The two lemmas below use the assumptions of \cref{thm:7} and the parameters $K$ and $\mu$ of \cref{sec:9-2}. For each polynomial size bound, they hold for all sufficiently large $\lambda$, uniformly over the data of \cref{exp:12}. The comparisons of obfuscations, of punctured PRFs and of keys in \cref{exp:2,exp:3,exp:4} follow this convention as well.

\paragraph{The Two Lemmas.} The first lemma removes the decoder from the updates that leave a position.

\begin{lemma}[Outgoing Updates]\label{lem:3}
In \cref{exp:12} with $1 \leq j \leq J$, leave $Q_j$ unchanged and replace all updates out of $j$ by lossy zero updates as in the suffix. Then the expected signed score and the unconditional probability that $b_B = 1$ each change by at most $(K + 1)\, 2^{-10\mu}$. For $j = J$, both are unchanged.
\end{lemma}

The second lemma replaces the original query at a position by probes. With $u$, $\theta$ and $y$ fixed, the prefix $y_{<j}$ determines the instruction at position $j$, and the outcome $y_j$ determines its effect $E_j^{\theta,u}(y)$. For $P \in \cP_{m_j}$, we let
\begin{equation}\label{eq:eff-coefficient}
    e_j(P) = 2^{-m_j}\, \tr\left( E_j^{\theta,u}(y)\, P \right)
\end{equation}
be the coefficient of $P$ in this effect. We have $|e_j(P)| \leq 1$, since in an eigenbasis of $P$ the effect has diagonal entries in $[0, 1]$, and $P$ has the eigenvalues $\pm 1$.

\begin{lemma}[One More Probe]\label{lem:4}
Fix $1 \leq j \leq J$ and a designated pair $\xpr = (u, \zpr)$. With the scores of \cref{exp:12} and the coefficients of \cref{eq:eff-coefficient} for the same $\theta$, $u$ and $y$,
\begin{equation*}
    \Big| s_j^{\xpr}(P_{>j}) - \sum_{P \in \cP_{m_j}} e_j(P)\ s_{j-1}^{\xpr}(P, P_{>j}) \Big| \leq 2^{-8\mu}.
\end{equation*}
\end{lemma}

\paragraph{Deriving the Two Guarantees.} We outline how \cref{lem:3,lem:4} give \cref{lem:2}. We define the form on tuples of basis elements by
\begin{equation*}
    \Lambda_u(P_1, \dots, P_J) = \sum_{\zpr} s_0^{(u, \zpr)}(P_1, \dots, P_J),
\end{equation*}
and we extend it uniquely by real multilinearity, which is possible because the sets $\cP_{m_i}$ are bases. At $j = 0$, all instructions are probes and all updates encrypt zeros. Hence, these values serve every private input and every desired outcome.
\begin{itemize}
    \item \emph{Multilinearity.} We apply \cref{lem:4} backwards to expand each original effect. Within each step, the verifier may decode at any one of the possible addresses. We handle these cases one by one, but they must end with one common distribution of public programs. Only then can the disjoint events that select the addresses be summed. For this reason, each term that belongs to a given probe must in the end issue that probe at \emph{every} address.
    \item \emph{Hiding.} For the unconditional test, we use \cref{lem:3} again, and we replace every query by the identity probe, with query hiding as the only tool. The two private inputs then lead to one distribution of public programs.
\end{itemize}
In \cref{sec:10-4}, we show that one such step costs at most $2^{-8\mu}$.

\subsection{Replacing the Updates (Proof of \texorpdfstring{\cref{lem:3}}{the First Lemma})}\label{sec:10-2}
In this section, we prove \cref{lem:3}, which replaces the updates out of a position by lossy zero updates.

\paragraph{Overview of the Proof.} Recall that the lower updates $T_{j,K-1}, \dots, T_{j,0}$ re-encrypt the prefix, and that the ciphertext of $T_{j,0}$ enters the address $a_{j+1}$. The programs of the suffix ignore the plaintext. The prover, however, sees the ciphertexts, and its submission may depend on them. So we compare the programs on their whole domain. We use the threshold technique of~\cite{CLTV15} and puncturing as in~\cite{SW14}. We process the updates $T_{j,0}, T_{j,1}, \dots, T_{j,K}$ in the order of increasing level, and at each level we take the following steps.
\begin{enumerate}
    \item \emph{Changing the key.} We switch the encryption key of the level from real to lossy, once.
    \item \emph{Isolating one input.} We order the inputs of the update, and we puncture its PRF key at the current threshold input.
    \item \emph{Changing the ciphertext.} We replace the PRF value at this input by uniform coins, and we change the plaintext there to zeros, at the cost of the lossiness of the key.
    \item \emph{Advancing the threshold.} We restore the PRF value and move the threshold to the next input.
\end{enumerate}
Once all updates encrypt zeros, the responder of \cref{sec:10-3} can generate them from lossy public keys and update PRF keys alone.

\begin{proof}[Proof of \cref{lem:3}]
For $j = J$, there is no outgoing update. Otherwise, we follow the four steps of the overview at each level $i$, and we then add up the losses. All circuit comparisons through \cref{exp:2} use the common padding sizes of \cref{sec:9-2}.

\emph{Step 1: Changing the key.} We first argue that no program needs the decryption key $\dk_{j,i}$.
\begin{itemize}
    \item At level $0$, by the definition of the suffix, the next query and the programs that leave it already ignore the incoming plaintext.
    \item At a level $i > 0$, the update $T_{j,i-1}$, which takes this ciphertext as its input, has already become a zero update.
\end{itemize}
These programs used $\dk_{j,i}$ only to read the plaintext. Hence, deleting their copies of this key leaves their functions unchanged. The verifier follows the path with the ciphertext and the public programs only, and so the score needs no such key either. Therefore, given $\ek_{j,i}$ alone, the rest can be sampled and the whole experiment can be run. Thus, \cref{exp:4} switches this key from real to lossy, once per program. We stress that this comparison comes first, before any sum over addresses or program inputs. Hence, the key hiding advantage is not multiplied by the number of inputs.

\emph{Step 2: Isolating one input.} We order the inputs of $T_{j,i}$ lexicographically. The program with threshold $v$ encrypts zero below $v$ and the original message at and above $v$. With the threshold at the least input, all outputs are as before. To isolate the value $F_{k'_{j,i}}(v)$, we puncture $k'_{j,i}$ at $v$ and hardwire the ciphertext that was computed there before. At all other inputs, the restricted key gives the original tape. Thus, the two padded circuits agree also on invalid ciphertexts, by the same deterministic decryption convention, and we pass from one to the other by a comparison of obfuscations.

\emph{Step 3: Changing the ciphertext.} The input $v$ is fixed before $k'_{j,i}$ is drawn, only the punctured key is needed away from $v$, and no other program uses this PRF key. Hence, \cref{exp:3} replaces $F_{k'_{j,i}}(v)$ by an independent uniform string. Here, the reduction cuts the string that it receives into bit tapes for the hardwired ciphertext.

We now bound the effect on the score of changing the plaintext at $v$. Fix the lossy public key $p$ and the message at $v$, which are both determined before the fresh tape. Let $\Delta(p)$ be the statistical distance between the encryptions of $0$ and of $1$ under $p$. Since the bits are encrypted independently, changing the message to zeros bit by bit costs at most $\lseq\, \Delta(p)$ between the ciphertext blocks. Only the hardwired block enters the obfuscated circuit, and nothing else receives the fresh tape. Thus, the probability that the score is $+1$, the probability that it is $-1$ and the unconditional probability that $b_B = 1$ each change by at most this amount.

\emph{Step 4: Advancing the threshold.} We reverse the PRF comparison, so that zero is encrypted at $v$ with the original PRF coins. The hardwired ciphertext now equals the output of the program with the full key whose threshold is moved beyond $v$, and no other input changes sides. We pass to this program by the security of the obfuscation. After the last input, zero is encrypted everywhere, with coins from the PRF on the full input. The old plaintext computation and all decoding secrets can then be deleted without changing the function.

\emph{The loss at one level.} There is one lossy key for all thresholds, and \cref{def:2} bounds the distance only on average over that key. Thus, we first sum at a fixed key $p$ over the at most $2^{\din{i}}$ inputs, and we then average over $p$ with $\E_p\, \Delta(p) \leq 2^{-h_i^2}$. For the computational comparisons, there is one reduction for each fixed threshold and a single key comparison per level. All of them obey a common polynomial size bound that includes the hardwired data and the shared advice, so that the uniform guarantees of \cref{sec:3-2} apply simultaneously. For a test with a bit output, the costs are as follows.
\begin{itemize}
    \item The key switch costs $2^{-12\mu}$.
    \item Each comparison of obfuscations or of PRFs costs at most $\xi$, and changing one input takes two comparisons of each kind.
    \item Outside the sum, an unused copy of the decryption key is removed at the cost of one comparison of obfuscations for every circuit that contains it. At level $0$, these circuits are $Q_{j+1}$ and, if present, $T_{j+1,K}$. At a higher level, the only such circuit is $T_{j,i-1}$. Removing the copies, introducing the threshold and removing it take at most four further comparisons of obfuscations.
\end{itemize}
The expected score is the difference of the probabilities of the two signs, which doubles the cost of a bit test. With the $\lseq$ bit encryptions per input and $d = \din{i}$, the loss at level $i$ is at most
\begin{equation*}
    2 \left( 2^{-12\mu} + 4\xi + 2^{d} \left( 4\xi + \lseq\, 2^{-h_i^2} \right) \right) \leq 20 \cdot 2^{-12\mu} \leq 2^{-10\mu},
\end{equation*}
where we used $2^d\, \xi \leq 2^{-12\mu}$ and $d \leq h_i^2/4$ with $h_i \geq \mu^4$. Adding over the $K + 1$ levels gives the lemma, and the same bound holds for both tests.
\end{proof}

\subsection{Replacing One Query (Proof of \texorpdfstring{\cref{lem:4}}{the Second Lemma})}\label{sec:10-3}
In this section, we prove \cref{lem:4}, which replaces the original query at position $j$ by probes.

\paragraph{Overview of the Proof.} The verifier decodes at a single address, which the submission determines. We first isolate this address for the probe comparison, and afterwards we use query hiding at every other address. The proof has the following steps.
\begin{enumerate}
    \item \emph{Removing the decoder.} We replace every update out of $j$ by a zero update (\cref{lem:3}).
    \item \emph{Fixing a candidate address.} We expand the score as a sum over candidate addresses $a$ of the decoding.
    \item \emph{Isolating the query at $a$.} We puncture the query PRF key at $a$, we hardwire the public query there, and we refresh its tape.
    \item \emph{The responder.} We construct a responder for \cref{thm:6} that reproduces the summand at $a$ without a decoding key for $a$. The probe comparison then replaces the original query at $a$ by probes.
    \item \emph{Changing the remaining queries.} For each probe, we change the queries at all other addresses to this probe as well, one address at a time, by query hiding.
    \item \emph{Summing over the candidates.} All summands now come with one distribution of published programs, and we combine them into the score of a single experiment.
\end{enumerate}

\begin{proof}[Proof of \cref{lem:4}]
We follow the six steps of the overview, and we then bound the total error.

\emph{Step 1: Removing the decoder.} We keep $Q_j$ and replace every update out of $j$ by a lossy encryption of zeros, with coins from the update PRF on the full input. By \cref{lem:3}, the score for the fixed suffix changes by at most $(K + 1)\,2^{-10\mu}$, and it does not change at $j = J$.

\emph{Step 2: Fixing a candidate address.} A well-formed submission determines exactly one reconstructed address $a_j$. Thus, we may insert $\sum_a \ind\{a_j = a\} = 1$ into the expectation on the scored event. We keep the indicator inside the expectation, so that the additive error is never divided by the possibly tiny probability of a particular address.

We call a candidate $a$ \emph{compatible} if it contains $\xpr$ and if its incoming block decrypts to $y_{<j}$ after the prescribed truncation. Here, the failure convention of \cref{con:3} gives the all-zero string before the truncation, and at $j = 1$ only the pair matters. Compatibility can be tested before the prover is run, with only the incoming decryption key, if there is one.

We claim that restricting to compatible candidates changes no summand. Indeed, a non-zero summand needs $a_j = a$ and $I_i = 1$ for all $i < j$. The induction of \cref{claim:path} still goes through up to the prefix that enters $j$. The reason is that the earlier top updates regenerate the decoder of the verifier and append the same outcome, and each earlier re-encryption preserves the string by the correctness for every tape under real keys. Hence, the incoming prefix equals $y_{<j}$ even with a lossy suffix. This argument holds also when $Q_j$ issues a probe, and thus the check can stay on either side of the comparison.

\emph{Step 3: Isolating the query at $a$.} We puncture the query PRF key $k_j$ at $a$ and hardwire the public query there, while we keep the decoder outside the circuit for scoring. The output is preserved at $a$ by construction and elsewhere by the correctness of puncturing, so that \cref{exp:2} applies to the equally padded circuits. Since the updates out of $j$ have stopped using this tape, the restricted key suffices for everything except generating the query and the decoder at $a$.

Let $z_a$ be the field of prover coins in $a$, so that the tape at $a$ is $F_{k_j}(a) + \Daff{j}\, z_a + \vaff{j}$. Since $a$ was fixed before the key was sampled, \cref{exp:3} replaces $F_{k_j}(a)$ by one uniform value, which is used both for the stored query and for its external decoder. Given the restricted key and the setup data that is generated independently, the affine mask is a fixed string, and adding it preserves uniformity.

\emph{Step 4: The responder.} We now describe one responder that serves an original query or a probe query, and that reproduces the summand at $a$ with no decoding key for $a$.
\begin{itemize}
    \item \emph{Setup.} Independently of the supplied query, the responder generates the masks and the PRF keys of \cref{con:3}, where it punctures a fresh $k_j$ at $a$ and keeps only the restriction. It uses real encryption pairs for the updates out of the positions before $j$, and independent lossy public keys for the updates out of $j$ and of later positions. This is the required distribution, and it allows the compatibility test. If this test fails, the responder returns a fixed reply of the prescribed length and the flag $0$.
    \item \emph{Running the prover.} For a compatible address, the responder builds the query program with the supplied query at $a$ and the restricted key elsewhere. It pads and independently obfuscates the programs as in the intermediate experiment. It runs $\prv(\pk)$ on the resulting public key to obtain $M$ and $R$, and it runs $B(\pk, M, R)$. Unless $\cE_{\xpr}$ holds, it returns the fixed reply and the flag $0$.
    \item \emph{The signed flag.} For a well-formed submission, the responder reconstructs the path with the published updates. If the reconstructed address $a_j$ differs from $a$, it returns the fixed reply and the flag $0$. Otherwise, it returns the submitted reply $r_j$ with the flag $\beta = \prod_{i < j} I_i \prod_{i > j} \Spr{i}$. The top zero update feeds $r_j$ into its PRF input and never decodes it. Hence, all later addresses and probe signs can be computed without the decoder at $a$.
\end{itemize}
This responder runs in polynomial time, and its advice is fixed. We verify the hypotheses of \cref{thm:6}.
\begin{itemize}
    \item \emph{One responder for all queries.} For compatible addresses, $\theta$, $u$ and $y_{<j}$ determine the original instruction. The probes have the same public bounds, the same precision and the same prescribed reply length. Thus, one responder serves all the queries that \cref{thm:6} compares.
    \item \emph{The flag.} The flag lies in $\{-1, 0, 1\}$, and it survives the public normalization of \cref{exp:10}. Indeed, when the flag is non-zero, the event $\cE_{\xpr}$ ensures that $r_j$ passed all public format checks including the padding, and a zero flag stays zero.
\end{itemize}
Multiplying the flag by $I_j$ gives the score restricted to the selected address, and for a probe $P$ the product uses $\Spr{j}$ instead. Therefore, the second item of \cref{thm:6} replaces the original summand by the sum over $P \in \cP_{m_j}$ of $e_j(P)$ times the corresponding probe term, at a cost of at most $2(1 + 4^{m_j})\, 2^{-\eta}$.

\emph{Step 5: Changing the remaining queries.} Fix a probe $P$. We reverse the PRF comparison at $a$, so that the restored tape regenerates the stored probe query and the decoder that is kept outside. The stored query now coincides with the output of the program with the full key that issues the probe at $a$ and the original instruction elsewhere. We switch to this program by \cref{exp:2}. The decoder at $a$ is kept through all the remaining changes, since its probe sign contributes to the score.

We now introduce a threshold. We order the addresses other than $a$ lexicographically, and we add at the end a terminal threshold above every address, including $a$. The program with a given threshold issues the probe at $a$ and at all addresses below the threshold, and the original instruction at the others. At the start, the threshold is the first address of the list, or the terminal one if the list is empty. Then only $a$ receives the probe, the two programs agree everywhere, and the threshold is introduced by the security of the obfuscation.

Consider one change of address, which advances from a non-terminal threshold $v$ to its successor. Even if the two straddle $a$, only the query at $v$ changes, since the probe is already issued at $a$. The change has four parts.
\begin{enumerate}
    \item \emph{Puncturing.} We puncture $k_j$ at $v$ and hardwire the current public query there, by \cref{exp:2}. As $a \neq v$, the restricted key still regenerates the decoder at $a$.
    \item \emph{Refreshing the tape.} Since $v$ is fixed before $k_j$, \cref{exp:3} replaces $F_{k_j}(v)$ by a uniform string. The affine mask for the prover string contained in $v$ is added to it, and the stored public query is regenerated from this tape. The tape is uniform even given the mask and the punctured key.
    \item \emph{Query hiding.} We replace the original instruction at $v$ by the probe, with all other setup data fixed. We justify this below.
    \item \emph{Restoring the key.} We reverse the PRF comparison for the probe query at $v$. The hardwired branch then equals the output of the full-key program with the advanced threshold, and the other branches agree by the correctness of puncturing. This gives a second comparison of obfuscations at $v$.
\end{enumerate}
For the third part, we check the hypotheses of query hiding. The prefix at $v$ is empty for $j = 1$, and otherwise it is obtained by decrypting the ciphertext in $v$ with the failure convention and truncating. The original instruction uses the index in $v$, which may differ from $u$. By admissibility, the instruction at each such index is valid, also for unreachable prefixes. The instruction and the probe share the public bounds and the precision, and neither depends on the fresh tape. Now, a test that receives only the public query at $v$ inserts it into the circuit and runs the prover and the view test, whichever sign the summand has. Indeed, the summand vanishes unless $a_j = a$, and otherwise the test has the decoder at $a$ and all other decoders that it needs. Thus, query hiding of \cref{thm:6} applies for each fixed choice, and averaging preserves the bound.

\emph{Step 6: Summing over the candidates.} At the terminal threshold, the ordinary branch generates the chosen probe everywhere. At $a$, its query tape is that of the exceptional branch. So it generates the same query, and we remove the exceptional branch by \cref{exp:2} at the same padded size. All the summands indexed by $a$ now come with one distribution of published programs. A non-zero summand still needs $\cE_{\xpr}$, $a_j = a$ and $I_i = 1$ for all earlier $i$. So the prefix induction gives compatibility, and the check can be dropped. Since the disjoint address indicators sum to $1$, the sum of the summands is exactly $s_{j-1}^{\xpr}(P, P_{>j})$.

\emph{The total error.} Each test hardwires the probe, the candidate, the threshold and the fixed setup data in polynomially many bits. It carries the original advice, generates the other programs, runs the prover and the view test, and reconstructs a single path. Hence, one polynomial size bound covers all tests, although the sum is over exponentially many choices. Let $\Daddr = 2^{\Amax}$ bound the number of addresses and $\pbasis = 4^{m_j}$ the number of probes. Each comparison of PRFs or of obfuscations costs at most $\xi$ per bit test, and we test each sign separately.
\begin{itemize}
    \item The first circuit change and the refresh at $a$ cost $4\xi$.
    \item For each probe, reversing these, together with introducing and removing the threshold and its exceptional branch, costs at most $8\xi$.
    \item Each of the at most $\Daddr - 1$ advances costs $8\xi + 2 \cdot 2^{-\eta}$, for two PRF changes, two changes of obfuscations and query hiding for both signs.
\end{itemize}
With $|e_j(P)| \leq 1$, the error after the removal of the outgoing decoder is at most
\begin{align*}
    \Daddr \Big[ 4\xi + 2(1 + \pbasis)\, 2^{-\eta} &+ \pbasis \big( 8\xi + (\Daddr - 1)( 8\xi + 2 \cdot 2^{-\eta} ) \big) \Big] \\
    &\leq 16\, \Daddr^2\, (1 + \pbasis)\left( \xi + 2^{-\eta} \right) \leq 2^{-9\mu},
\end{align*}
since $2m_j \leq \mu$, $\xi \leq 2^{-\eta}$, and $\eta = 12(\mu + \Amax)$ absorbs both sums over addresses. Adding the $(K + 1)\,2^{-10\mu}$ from \cref{lem:3} gives at most $2^{-8\mu}$ for large $\lambda$, because $K$ is a constant.
\end{proof}

\subsection{Proof of Security (Proof of \texorpdfstring{\cref{lem:2}}{the Security Lemma})}\label{sec:10-4}
In this section, we derive \cref{lem:2} from \cref{lem:3,lem:4}.

\begin{proof}[Proof of \cref{lem:2}]
We prove the two clauses in turn, and we then verify the two error bounds.

\emph{Multilinearity.} Fix $\theta$, a designated pair $\xpr = (u, \zpr)$ and a full string $y$. The match to the submission stays inside the event $\cE_{\xpr}$. Starting with the empty suffix, we apply \cref{lem:4} from position $J$ down to position $1$. Each term has a suffix of fixed probes, as is needed for the next application. An expectation with probes $P_1, \dots, P_J$ throughout receives the coefficient $\prod_i e_i(P_i)$. At step $j$, there is one error per tuple of suffix probes, which are at most $\prod_{i > j} 4^{m_i}$ errors. Each of them is weighted by coefficients of magnitude at most $1$, and so each contributes at most $2^{-8\mu}$.

The coefficients depend on $\theta$, $u$ and $y$, but not on $\zpr$. Hence, summing the expanded expression over $\zpr$ gives $\Lambda_u(E_1^{\theta,u}(y), \dots, E_J^{\theta,u}(y))$. On the original side, the events for different prover strings are disjoint, and their union is the event $\{U = u,\ \pass = 1,\ Y = y,\ b_B = 1\}$ of \cref{exp:11}. Thus, the discrepancy for this index and this label is at most the sum of the error bounds over the prover strings.

\emph{Hiding.} Consider two admissible private inputs $\theta, \theta'$ with the same prover, test and advice. We count $b_B = 1$ on every submission, including rejected and malformed ones. Without the event $\cE_{\xpr}$ and without the product of scores, no path has to be reconstructed and no reply has to be decoded. We again proceed from the last position backwards. One position takes two changes.
\begin{itemize}
    \item \emph{The updates.} Once the later positions have identity probes and zero updates, \cref{lem:3} applies to the unconditional test probability and replaces the current outgoing updates.
    \item \emph{The query.} The threshold argument of \cref{sec:10-3} turns the current query into the identity probe. No decoder is needed for scoring, not even at the address that the prover selects. Thus, query hiding applies at every address, where unreachable prefixes are covered by admissibility.
\end{itemize}
The test for \cref{thm:6} inserts the public query that it is given at the punctured address, obfuscates the padded programs to obtain $\pk$, runs $\prv(\pk)$ and returns the bit of $B(\pk, M, R)$. It has polynomial size, it uses the same advice in both branches, and it is independent of the fresh query coins. Passing to the identity probe at one address costs at most $2^{-\eta}$ in the probability that $b_B = 1$, after which the query coins are restored and the puncture is removed. The cost per address is two comparisons of obfuscations and two of PRFs in addition to query hiding, and introducing and removing the threshold takes two more comparisons of obfuscations. With at most $\Daddr = 2^{\Amax}$ addresses, the cost of one position is at most $2\xi + \Daddr(4\xi + 2^{-\eta})$. Together with the bound of \cref{lem:3} for the updates, this is at most $2^{-8\mu}$.

Both comparisons end with the programs of \cref{exp:12} at $j = 0$ with identity probes throughout, which are generated without the private input. Hence, even the distributions of the circuits that are given to the obfuscator agree, and the final view states coincide. Adding the changes in the probability that $b_B = 1$ along the two sequences of $J$ steps gives the hiding error $2J \cdot 2^{-8\mu}$.

\emph{The two errors.} For multilinearity, summing the absolute discrepancies over $u$ and $y$ counts $2^{|\xpr| + \lseq}$ choices of the pair $\xpr$ and the string $y$. For each of them, there are $J$ replacements, each with at most $\prod_i 4^{m_i}$ tuples of suffix probes. Multiplying by the error $2^{-8\mu}$ per replacement gives the stated multilinearity bound. For hiding, there is one sequence of replacements for each of the two private inputs. Finally, by the choice of $\mu$ in \cref{sec:9-2}, we have $J \cdot 2^{|\xpr| + \lseq + 2\sum_i m_i} < 2^{\mu}$. Hence, both errors are at most $2^{-7\mu} \leq 2^{-\lambda - 5}$.
\end{proof}

\clearpage
\part{Analysis of the Sampling Protocol}
\section{Teleportation and Completeness}\label{sec:11}
In this section, we give the measurement instructions that teleport a sampling circuit through secret real Cliffords (\cref{con:4}), and we prove the simultaneous completeness of our sampling protocol. We use the circuit model of \cref{sec:4}, with valid indices, admissible computations $D$ and $C_u = D(u)$.

\begin{theorem}[Simultaneous Completeness]\label{thm:8}
Assume the hypotheses of \cref{thm:5}, and fix an admissible computation $D$. Then, with all but negligible probability over the setup, \cref{con:1} satisfies the completeness clause of \cref{def:3} at every valid index, under one and the same key pair.
\end{theorem}

Note that the honest prover can choose the index $u$ after it sees the public key. In the public case, $u$ is the circuit, and in the private case, the prover chooses $u$ without knowing $D(u)$. In both cases, the honest prover is rejected with negligible probability, and given acceptance, the sample is negligibly close to the target.

\begin{corollary}[Simultaneous Completeness from $\LWE$ and Obfuscation]\label{cor:7}
Under the $\LWE$ assumption of \cref{sec:3-4}, and assuming indistinguishability obfuscation as in \cref{exp:2}, the sampling protocol of \cref{con:1} achieves simultaneous completeness as in \cref{thm:8}.
\end{corollary}
\begin{proof}
This follows from \cref{cor:2,thm:8}.
\end{proof}

The section is organized as follows. We first give the instructions. In \cref{sec:11-1}, we show that the ideal execution implements $C_u$ for any choice of the Cliffords, and we derive \cref{thm:8} from \cref{thm:7}. In \cref{sec:11-2}, we give an efficient sampler for nearly uniform real Cliffords, and we prove the orbit property that \cref{sec:12} needs (\cref{lem:5}).

\paragraph{Main Idea.} In \cref{con:1}, the verifier gives the computation $D$ and independent secret real Cliffords as the private input $\theta$ to the adaptive protocol. The circuit $C_u$ is then implemented by joint measurements in the sense of \cref{def:5}. One step of the ideal execution is a teleportation.
\begin{itemize}
    \item A Bell measurement is performed on the register that holds the computation and on one half of a fresh maximally entangled pair. The other half then holds the state up to a Pauli that is determined by the Bell outcome.
    \item With different measured observables, the same measurement also performs a gate and a fresh secret Clifford. The receiving register then holds a Pauli applied to the secret Clifford applied to the gate applied to the state.
    \item In the protocol, the next query program takes the encrypted outcomes and the secret Clifford. It builds the inverse transformation into the next measurement, without revealing the correction.
\end{itemize}
Recall that real Cliffords permute the real Paulis up to sign. We retain this sign, because changing it reverses the corresponding outcome bit.

\paragraph{Requirements from the Adaptive Protocol.} In order to apply \cref{thm:7}, we need register sizes and outcome lengths that are independent of $D$ and $u$, and a valid instruction for every prefix, even one that an honest prover never obtains. Thus, all sizes are public, and every circuit gets the same positions and fields. In particular, if the three extra outcome bits of a gate were omitted whenever the gate is idle, their presence would show where the circuit has that gate.

\paragraph{The Common Layout.} The wires and the gate positions are padded to $n$. There are $t = \lambda + 4$ check wires, and the total width is $N = n + t$. The computation starts with $N$ zeros, and bit flips $X$ prepare the basis input on the first $n$ wires. Each padded gate then has a Clifford position, a $\CCZ$ position and a second Clifford position, where $\CCZ$ negates only the all-ones basis vector.
\begin{itemize}
    \item A Toffoli gate uses all three positions, since $HZH = X$ on the target.
    \item A Hadamard gate uses only the first position.
    \item An identity gate leaves all three positions idle.
\end{itemize}
We let $U_j$ be the gate at position $j$ among the $L = 3n + 1$ positions, which is the identity at unused positions. The ideal circuit leaves the check wires at zero. The verifier checks that they all read zero and, on acceptance, returns the designated computational bits in order.

\paragraph{The Registers.} There are $L + 1$ independent pairs of registers of dimension $\dN = 2^N$, each in the state
\begin{equation*}
    \ket{\Phi} = \dN^{-1/2} \sum_{w \in \zo^N} \ket{w, w} \qquad \text{on the pair } (B_{j-1}, A_j), \quad 1 \leq j \leq L + 1.
\end{equation*}
The $J = L + 2$ instructions act in order on $B_0$, then on $(A_j, B_j)$ for $1 \leq j \leq L$, and then on $A_{L+1}$. The joint measurement on $(A_j, B_j)$ incorporates the gate at position $j$ and teleports its result to $A_{j+1}$. These registers are the data inputs of the instructions, whereas the auxiliary qubits are prepared locally, inside the ideal measurement.

\paragraph{Preparing the Input.} The private input is $\theta = (D, G_1, \dots, G_{L+1})$, with one Clifford per pair. Measuring $B_0$ in the basis that is given by $G_1$ gives an outcome $\hinit$ with one bit per wire. Since $G_1$ is real, it leaves $A_1$ in the state
\begin{equation*}
    G_1 \ket{\hinit} = G_1 X^{\hinit} \ket{0^N}.
\end{equation*}

\paragraph{The Frame.} We let $F_j$ be the real Clifford that is given by the correction rule of \cref{con:4}, and we call it the \emph{frame} of the register $A_j$. On each prefix that the ideal honest execution realizes, $F_j$ maps the intended state after $j - 1$ gates to the state on $A_j$. The instruction $j + 1$ removes $F_j$ ahead of the next gate, or ahead of the final readout if $j = L + 1$. Its circuit computes $F_j$ from $\theta$, $u$ and $y_{<j+1} = (y_1, \dots, y_j)$. We emphasize that the rule defines observables for all prefixes of the prescribed length, including prefixes of probability zero, for which no conditional state exists.

\paragraph{The Outcome Fields.} The instructions are indexed by $1 \leq i \leq J$. The first outcome is $y_1 = \hinit \in \zo^N$, and the last is $y_J = (v, w)$, which consists of $n$ computational bits and $t$ check bits. An intermediate instruction $i$ teleports the state after the gate $j = i - 1$. Its \emph{Bell label} is $\zeta = (\rX, \rZ)$, which consists of two strings of $N$ bits, and we let $P_\zeta = X^{\rX} Z^{\rZ}$. The Bell vector of label $\zeta$ is $P_\zeta$ applied to the second half of $\ket{\Phi}$. At a $\CCZ$ position, three auxiliary qubits are also read, which gives $\baux \in \zo^3$. Even at an idle $\CCZ$ position, three fresh plus states are prepared and measured in the standard basis. Thus,
\begin{equation*}
    y_{j+1} = \zeta \ \text{ at a Clifford position}, \qquad y_{j+1} = (\baux, \zeta) \ \text{ at a $\CCZ$ position}.
\end{equation*}

\paragraph{An Active $\CCZ$ Position.} We now derive the observables at a $\CCZ$ position that is in use. The instruction prepares three plus qubits and flips the sign of the all-ones amplitude only. The wanted sign on the three selected data bits $x$ is $(-1)^{\pcc(x)}$ with $\pcc(x) = x_1 x_2 x_3$. Adding $x$ into the auxiliary register before measuring selects the amplitude at $x + \baux$. Hence, the actual and the desired exponents differ by
\begin{equation*}
    \Delta_{\baux}\, \pcc(x) = \pcc(x + \baux) + \pcc(x).
\end{equation*}
The operator $\Scc = U_{\Delta_{\baux} \pcc}$, which acts on the selected wires, is a real Clifford, as we show in \cref{sec:11-1}. It becomes part of the following frame. Everywhere else, we set $\Scc = I$.

\begin{constructionbox}{Instructions for teleportation}{con:4}{(\theta, u, y_{<i}),\ 1 \leq i \leq J}
\begin{boxsteps}
    \item Use the layout above for $D(u)$ when $u$ is valid, and for the fixed padded circuit with the all-zero input otherwise.
    \item If $i = 1$, measure $B_0$ in the basis $\{G_1\ket{\hinit}\}_{\hinit}$, with outcome $\hinit$.
    \item If $i > 1$, recover the frame $F_{i-1}$ from $\theta$, the layout and the label that precedes it in $y_{<i}$. For $i = 2$, this is $F_1 = G_1 X^{\hinit}$. For $i = k + 2$ with $1 \leq k \leq L$, this is $F_{k+1} = P_\zeta\, G_{k+1}\, \Scc$ with the label and the correction of position $k$.
    \item If $1 < i < J$, set $j = i - 1$ and perform the joint measurement for the gate position $j$.
    \begin{boxsubsteps}
        \item Apply $F_j^\tp$ to $A_j$. At a Clifford position, apply the gate $U_j$ next.
        \item At an active $\CCZ$ position, append $U_{\pcc}\ket{+}^{\otimes 3}$, add the selected data bits into those three qubits by controlled flips, and measure them in the standard basis to obtain $\baux$. At an idle $\CCZ$ position, measure three fresh plus qubits in the standard basis to obtain $\baux$.
        \item Apply $G_{j+1}$ on $A_j$, and read the pair $(A_j, B_j)$ in the Bell basis $\{(I \otimes P_\zeta)\ket{\Phi}\}_\zeta$. Record $\zeta$ at a Clifford position and $(\baux, \zeta)$ at a $\CCZ$ position.
    \end{boxsubsteps}
    \item If $i = J$, measure $A_{L+1}$ in the standard basis after undoing $F_{L+1}$, with outcome $(v, w)$.
\end{boxsteps}
\end{constructionbox}

We note three points about \cref{con:4}.
\begin{itemize}
    \item \emph{The Bell basis is fixed in advance.} The instruction for the gate $j$ uses the preceding frame $F_j$, and its Bell basis is fixed before any auxiliary measurement takes place.
    \item \emph{The next frame.} Following a Clifford position, the next circuit reads only $\zeta$ and takes $G_{j+1}$ from $\theta$, so that $F_{j+1} = P_\zeta\, G_{j+1}$. After a $\CCZ$ position, it also reads $\baux$ and computes $\Scc$, which is the identity at an idle position. In both cases, the query program of \cref{con:3} computes the next instruction internally, without sending labels to the prover.
    \item \emph{The readout.} The circuit for the instruction $J$ gives observables whose joint ideal measurement produces $(v, w)$. The verifier of \cref{con:1} recovers the readout by decoding the last reply. Only then does it check that $w = 0^t$ and report the designated bits of $v$.
\end{itemize}

\subsection{Proof of Simultaneous Completeness}\label{sec:11-1}
In this section, we prove \cref{thm:8}.

\paragraph{Overview of the Proof.} The proof has the following three steps.
\begin{enumerate}
    \item We show that each step of \cref{con:4}, including the non-Clifford step, is an allowed joint measurement with public dimensions, and that one public circuit of polynomial size computes it on every prefix.
    \item We track the state pair by pair through the ideal execution (\cref{claim:frame}).
    \item We apply the completeness of the adaptive protocol (\cref{thm:7}).
\end{enumerate}

\paragraph{Step 1: A Non-Clifford Position.} Fix the three input bits $x$ in a basis component. Reading $\baux$ after the controlled flips picks the amplitude of $x + \baux$, which is
\begin{equation*}
    2^{-3/2}\, (-1)^{\pcc(x + \baux)} = 2^{-3/2}\, (-1)^{\Delta_{\baux} \pcc(x)}\, (-1)^{\pcc(x)}.
\end{equation*}
Hence, the unnormalized operation at an active position is $2^{-3/2}\, \Scc\, U_j$. The derivative $\Delta_{\baux}\pcc$ has degree at most $2$. Thus, the sign that it defines factors into single-qubit $Z$ gates, controlled-$Z$ gates and possibly a global sign, which shows that $\Scc$ is a real Clifford. At an idle position, the same formula holds with both operators equal to the identity, and each auxiliary label has probability $1/8$ in both cases.

We do not undo $\Scc$ ahead of the Bell measurement, because the observables of that measurement would then be functions of an outcome of the same instruction. Instead, $\Scc$ stays on the data and goes into $F_{j+1}$. As a result, all the operations after the auxiliary preparation and before the reading of the outcomes are real Cliffords that the preceding prefix fixes.

\paragraph{Step 1, Continued: One Instruction.} The signs of $Z \otimes Z$ and $X \otimes X$ on corresponding wires give the bits of $\rX$ and $\rZ$, respectively. Indeed, $\ket{\Phi}$ has both signs positive, and $P_\zeta$ on the second register changes them by its flip bits and its phase bits. At a $\CCZ$ position, the auxiliary $Z$ measurements can be postponed until after $G_{j+1}$, which acts only on $A_j$. The auxiliary observables and the Bell observables commute pairwise. Hence, all of them can be conjugated back through the same real Clifford. Commutation and symmetry survive this conjugation, and the results are signed real Paulis. The prescribed cubic preparation is on separate qubits, and so it can precede the removal of $F_j$. Together, this is an instruction in the sense of \cref{def:5}. At the endpoints, we conjugate the single-wire $Z$ observables, and there is no auxiliary preparation.

\paragraph{Public Dimensions.} As in \cref{sec:5}, the dimensions are
\begin{equation*}
    (m_i, \bar{r}_i, \bar{s}_i, \ell_i) =
    \begin{cases}
        (N, 0, N, N) & \text{at either endpoint,} \\
        (2N, 0, 2N, 2N) & \text{at a Clifford position,} \\
        (2N, 3, 2N+3, 2N+3) & \text{at either kind of $\CCZ$ position.}
    \end{cases}
\end{equation*}
Both kinds of $\CCZ$ positions have identical public parameters, which is needed for a common family of instruction circuits.

\paragraph{Efficient Conjugation.} A hidden Clifford is stored as the signed images of the Pauli generators $X_i$ and $Z_i$, which determine it up to a global sign, as we show in \cref{sec:11-2}. For a forward conjugation, we multiply the images in the order that the input Pauli dictates, and we keep the sign. Without the signs, the labels of the generator images form the columns of a binary matrix, which is invertible because conjugation permutes the Paulis up to sign. For an inverse conjugation, we obtain the input label from the binary linear system, and one forward conjugation then gives the sign.

\paragraph{One Public Circuit.} We now describe one public circuit that serves all computations, indices and prefixes.
\begin{itemize}
    \item The circuit checks the validity predicate of $\spec$. For a valid index, it evaluates the description of $D$ in $\theta$ on $u$ through a universal circuit that is sized for the public bound. Otherwise, it uses the fixed padded circuit.
    \item Either way, it obtains a padded gate list, from which it selects the gate and the wires at each required position. This includes the preceding position, which is needed for the frame. At a $\CCZ$ position, it includes whether the three wires of a Toffoli gate are used or the position is idle.
    \item The preceding outcome then fixes the Pauli and the auxiliary correction that go into the frame. Any bit string of the prescribed length defines such a correction, whether or not it occurs honestly.
\end{itemize}
Hence, the conjugation algorithm gives an instruction circuit of polynomial size that is valid on the whole domain that \cref{sec:8} requires.

\paragraph{Step 2: Tracking the State.} The following claim describes the state of the ideal execution after each pair.

\begin{claim}[State at the Next Pair]\label{claim:frame}
Fix an admissible computation $D$, a valid index $u$ and the hidden real Cliffords of \cref{con:4}. Let $\ket{\psi_0} = \ket{0^N}$ and $\ket{\psi_j} = U_j\ket{\psi_{j-1}}$ for $1 \leq j \leq L$. Consider the ideal execution on the $L + 1$ pairs. Then, for every $1 \leq j \leq L + 1$ and every realized prefix $y_{<j+1}$, the state on $A_j$ before the frame is removed is $F_j\ket{\psi_{j-1}}$. Moreover, this state is independent of the later pairs, and the later pairs are still in their initial product state.
\end{claim}
\begin{proof}
We argue by induction on the pair. For the first pair, projecting $B_0$ onto $G_1\ket{\hinit}$ leaves the vector $\dN^{-1/2}\, G_1\ket{\hinit}$ on $A_1$, since $G_1$ is real. After normalization, this is $F_1\ket{\psi_0}$. The initial state of the pairs is a product, and the projection touches only $B_0$.

For the step, suppose that the claim holds at the pair $j$ for some $1 \leq j \leq L$. The instruction $j + 1$ removes $F_j$, so that the input to the gate $j$ is $\ket{\psi_{j-1}}$. A Clifford gate gives $\ket{\psi_j}$, and a $\CCZ$ position gives the normalized state $\Scc\ket{\psi_j}$ for the given auxiliary outcome. With $\Scc = I$ at a Clifford position, the state that enters the Bell measurement is $\ket{\varphi} = G_{j+1}\,\Scc\,\ket{\psi_j}$ in both cases. The pair $(B_j, A_{j+1})$ is still in the state $\ket{\Phi}$ and is independent of $A_j$. Projecting $(A_j, B_j)$ onto the Bell vector of label $\zeta$ leaves on $A_{j+1}$ the vector
\begin{equation*}
    \left( \bra{\Phi}(I \otimes P_\zeta^\tp) \otimes I \right) \left( \ket{\varphi} \otimes \ket{\Phi} \right) = \dN^{-1}\, P_\zeta \ket{\varphi},
\end{equation*}
since its coefficient at a basis vector $w$ is $\dN^{-1}\sum_x (P_\zeta)_{w,x}\, \varphi_x$. Since $F_{j+1} = P_\zeta\, G_{j+1}\, \Scc$, after normalization this is $F_{j+1}\ket{\psi_j}$. Finally, the instruction acts only on $A_j$, $B_j$ and the auxiliary qubits. So the pairs $j + 2, \dots, L + 1$ stay independent and unchanged.
\end{proof}

\paragraph{Step 3: Completing the Proof.} We now combine the two steps with \cref{thm:7}.

\begin{proof}[Proof of \cref{thm:8}]
We first analyze the ideal execution, we then transfer the result to one setup, and finally we condition on acceptance.

\emph{The ideal execution.} The ideal verification accepts with probability $1$ and gives the right sample at any valid index $u$. Indeed, by \cref{claim:frame} at the pair $L + 1$, removing $F_{L+1}$ restores $\ket{\psi_L}$. The input layer and the compiled gates act trivially on the $t$ extra wires, and thus $w = 0^t$. Moreover, the ideal joint distribution of \cref{def:6} gives probability $1$ to the successful calibration of the whole sequence. Since the compiled gates implement $C_u$ on the first $n$ wires, the designated bits of $v$ have the law $\cD_{C_u}$.

\emph{One setup.} By the first step, the public circuits give valid instructions for all prefixes, and hence \cref{thm:7} applies to them. For each fixed $\theta$, the family of honest states is the same product of maximally entangled pairs at all indices, and it does not depend on the setup coins. Therefore, by the completeness clause of \cref{def:6}, a bad setup has negligible probability, with a bound that is uniform in $\theta$. The average over the actual hidden Cliffords keeps it negligible.

\emph{Conditioning on acceptance.} Let $\epshon(\lambda)$ be the uniform negligible bound on the distance. For all key pairs outside the exceptional set and all valid indices $u$, the actual joint law of the calibration bit and the whole outcome string is within $\epshon$ of the ideal one. The verification at $u$ is a classical postprocessing of these. Hence, the law of the verdict and the output is within $\epshon$ of the ideal one as well. In particular, the rejection probability is at most $\epshon$. Conditioning on acceptance changes the actual law by exactly the rejection probability. Thus, the conditional error of the sample is at most $2\,\epshon$ at every valid index.
\end{proof}

\subsection{Sampling Real Cliffords}\label{sec:11-2}
In this section, we give an efficient sampler for nearly uniform real Cliffords. We also show that conjugation by a uniform real Clifford acts transitively on the non-identity symmetric real Paulis, up to sign.

\begin{lemma}[Real Clifford Sampling]\label{lem:5}
There is a polynomial-time sampler whose output, a tuple of $L + 1$ real Cliffords as in \cref{con:4}, has statistical distance at most $2^{-\lambda - 6}$ from independent uniform choices. Moreover, for every $P \in \cP_N \setminus \{I\}$, if $G$ is an exactly uniform real Clifford, then $G P G^\tp$ is, up to sign, uniform on $\cP_N \setminus \{I\}$.
\end{lemma}

We use the two assertions of \cref{lem:5} in \cref{sec:12} as follows.
\begin{itemize}
    \item \emph{Sampling.} In the proof of \cref{thm:9}, we replace the actual distribution of the hidden Cliffords by independent uniform choices.
    \item \emph{The orbit.} Averaging a linear map over conjugation by a uniform Clifford gives a map that the Pauli basis diagonalizes and that commutes with all Clifford conjugations (\cref{sec:12-1}). A Pauli eigenvector therefore keeps its eigenvalue under conjugation. A single orbit up to sign then means a single eigenvalue on the span of the non-identity symmetric Paulis.
\end{itemize}

\paragraph{Representation.} We represent a Clifford modulo its global sign by the signed images of the ordered Pauli generators. This representation is faithful. Indeed, the quotient of two operators with the same action commutes with every $Z_i$ and hence is diagonal. Commuting with every $X_i$ then forces all its diagonal entries to be equal.

\paragraph{Main Idea of the Sampler.} The images of the generators are chosen pair by pair, where each pair anticommutes. We draw candidate images of $X_1$ and $Z_1$ without signs, and we find a real Clifford that maps them back to $X_1$ and $Z_1$ up to signs. In the new coordinates, the images of the other generators commute with $X_1$ and $Z_1$. So they act trivially on the first wire, and we recurse on one fewer wire. The signs are restored after all the labels are chosen.

\paragraph{Labels.} On $m$ wires, we write $a = (r, s)$ for the unsigned label of the image of $X_1$ and $b = (r', s')$ for that of $Z_1$, with the flip coordinates first. The quadratic form $\qsym(a) = r \cdot s$ tests symmetry, and its polar form $[a, b] = r \cdot s' + s \cdot r'$ tests commutation. Thus, we look for two labels with $\qsym = 0$ and polar product $1$, by rejection sampling with a cap of $\Rcap$ trials per search.

\begin{routinebox}{Sampling one unsigned action}{(m, \Rcap)}
\begin{boxsteps}
    \item If $m = 0$, \kw{return} empty lists of images and gates. Otherwise, make up to $\Rcap$ independent uniform draws from $\F_2^{2m}$, and let $a$ be the first draw with $a \neq 0$ and $\qsym(a) = 0$. If no draw qualifies, signal a failure.
    \item With $a$ fixed, make up to $\Rcap$ fresh independent uniform draws, and let $b$ be the first draw with $\qsym(b) = 0$ and $[a, b] = 1$. If no draw qualifies, signal a failure.
    \item Find the reduction from $(a, b)$ to $(X_1, Z_1)$ that is given in the proof of \cref{lem:5}, using at each choice the first wire that is available. Keep its gates.
    \item Recurse on $m - 1$ wires with fresh coins and the same cap, and pass on a failure. Put $X_1, Z_1$ on the first wire in front of the images that the recursion returns on the other wires.
    \item Apply the inverse reduction to the list. \kw{Return} the unsigned images of $X_1, Z_1, \dots, X_m, Z_m$ in order, together with all the inverse gates that were used over all levels, in sequence.
\end{boxsteps}
\end{routinebox}

\paragraph{The Tuple and the Signs.} The $L + 1$ entries of the tuple are sampled independently, each with a fresh call of the routine at width $N$. If a call fails, the identity is used for that entry only. Otherwise, the kept gates define a representative of the unsigned action. That is, each time the recursion returns, we tensor the circuit on the other wires with the identity on the first wire, and we then apply the inverse reduction gates.

For the signs, we draw $(\rsign, \ssign)$ uniformly from $\F_2^{2N}$ independently of the recursion, and we multiply the representative on the left by $X^{\rsign} Z^{\ssign}$. Conjugating by this Pauli flips the sign of exactly those generator images that anticommute with it. Note that skew-symmetric Paulis are allowed here, since all $2^{2N}$ labels are used in order to obtain all $2^{2N}$ sign patterns.

\paragraph{Overview of the Proof.} We first analyze the sampler without a cap on the searches, in four steps.
\begin{enumerate}
    \item We reduce the first label to $X_1$ by real Clifford gates.
    \item We reduce the second label to $Z_1$ while keeping $X_1$ fixed.
    \item We show that the unsigned images are uniform, by counting completions.
    \item We show that the signs are uniform, and we deduce the orbit property.
\end{enumerate}
Finally, we bound the cost of the cap.

\begin{proof}[Proof of \cref{lem:5}]
We follow the steps of the overview.

\emph{Step 1: Reducing the first label.} Let $a = (r, s)$, where we update both labels after each conjugation. If $r = 0$, we apply a Hadamard gate on a wire where $s$ is non-zero, so that now $r \neq 0$. Conjugation by a reversible linear circuit $x \mapsto Mx$ with an invertible binary matrix $M$ turns the label into $(Mr, M^{-\tp}s)$. We choose $M$ to send the flip part to the first unit vector. By symmetry, the first phase bit is then $0$. A controlled-$Z$ gate between the wire $1$ and a wire $i > 1$ toggles the phase bit $i$ only. We use such gates to clear the remaining phase bits, which gives $X_1$. This proves transitivity on the non-zero symmetric labels.

\emph{Step 2: Reducing the second label.} Let $b = (r', s')$. We reduce it while keeping $X_1$ fixed. Anticommutation with $X_1$ gives $s'_1 = 1$. A controlled flip from a wire $i > 1$ to the wire $1$ preserves $X_1$ and changes only $s'_i \mapsto s'_i + 1$ and $r'_1 \mapsto r'_1 + r'_i$. We use it once for each $i > 1$ with $s'_i = 1$. Then the only phase bit is $s'_1 = 1$, and symmetry forces $r'_1 = r' \cdot s' = 0$. The remaining unwanted bits are flips on wires $i > 1$, and Hadamard gates on these wires turn them into phases. We then choose the controls anew, and we apply a controlled flip to the wire $1$ from each $i > 1$ whose current phase bit is $1$. This clears these bits and leaves $r'_1$ unchanged, because the flip bits of the controls are $0$. The result is $X_1, Z_1$.

\emph{Step 3: Uniformity of the unsigned images.} The reduction of $a$ to $X_1$ preserves symmetry and anticommutation. So it maps the eligible partners of $a$ bijectively to those of $X_1$, and their number does not depend on $a$. Since each uncapped search is uniform on its eligible set, all eligible ordered pairs are equally likely.

We now show that the completions of a fixed pair correspond to the unsigned Clifford actions on the remaining wires. Take a Clifford that realizes a completion and apply the fixed reduction. The result maps $X_1$ and $Z_1$ to themselves up to sign, and we correct the signs by a Pauli on the wire $1$. The corrected operator commutes with $Z_1$, so it is block diagonal in the first wire, and it commutes with $X_1$, so its blocks are equal. Hence, it has the form $I \otimes G$ with a real orthogonal $G$, and $G$ is a real Clifford. Conversely, we can extend any such $G$ by the identity and undo the reduction, and this is inverse to the restriction on the unsigned images. Therefore, all pairs have equally many completions. By induction from the unique empty action, the recursive call is uniform on the completions, and thus the unsigned action is uniform.

\emph{Step 4: Signs and the orbit of symmetric Paulis.} A Pauli that is multiplied from the left changes the sign of each generator image by the polar product of the two labels. Conjugation preserves commutation and anticommutation. So the matrix of polar products among the image labels equals that of the generators, which is invertible, because $X_i$ has polar product $1$ with $Z_i$ and $0$ with all others. Hence, the $2N$ image labels form a binary basis, and taking polar products is a bijection from the $2N$ label bits of a Pauli to the $2N$ sign changes. A uniform label therefore gives independent fair signs, and the output is uniform on the Cliffords modulo the global sign.

For the orbit, the reduction to $X_1$ gives transitivity on $\cP_N \setminus \{I\}$ up to signs. If $H$ is a Clifford that maps one target label to another, then $G \mapsto HG$ is a bijection between the two sets of Cliffords that conjugate $P$ to these targets. Thus, all labels of the orbit are equally likely.

\emph{The cost of the cap.} We count the eligible first labels on $m$ wires. The zero flip allows all $2^m$ phase strings except the identity label. Each of the $2^m - 1$ non-zero flips imposes one linear constraint, which leaves $2^{m-1}$ choices. The total is $2^m - 1 + (2^m - 1)\,2^{m-1}$, and thus the first search succeeds with probability at least $1/2$ per trial. For the second search, half the labels have polar product $1$ with $a$. On this half, adding $a$ toggles the quadratic value, since $\qsym(b + a) = \qsym(b) + \qsym(a) + [a, b] = \qsym(b) + 1$. Hence, the success probability is $1/4$ per trial.

We couple the capped and the uncapped samplers on the same trials and signs, so that they differ only if some search exhausts its trials. There are two searches at each of the $N$ levels for each of the $L + 1$ Cliffords. With
\begin{equation*}
    \Rcap = 3\left( \lambda + 6 + \lceil \log_2(2N(L+1)) \rceil \right), \qquad 2N(L+1)\left( \tfrac{3}{4} \right)^{\Rcap} \leq 2^{-\lambda - 6},
\end{equation*}
where we used $(3/4)^3 \leq 1/2$, the statistical distance from independent uniform choices is at most $2^{-\lambda - 6}$. Finally, the capped searches and the reduction circuits run in polynomial time.
\end{proof}

\clearpage
\section{Comparing Two Computations}\label{sec:12}
In this section, we prove our main technical theorem on the sampling protocol (\cref{thm:9}). It compares the execution of \cref{con:1} with one computation to an execution in which the verdict is obtained with a second computation and the accepted output is resampled from the first.

\paragraph{Setting.} Let $D$ and $D'$ be admissible computations for a common public specification. The specification consists of the index length, the validity predicate, the bound on the size of the classical map, and the common bounds on the circuit sizes, the description lengths and the output lengths. The padding fixes how many wires and gates there are, and with them the measurement dimensions in \cref{con:4}. The ordered list of output wires may differ in length between the two circuits. A common exact length is needed only for the application to privacy.

\paragraph{The Comparison.} The two branches are as follows.
\begin{itemize}
    \item In the first branch, we take the verdict and the output of \cref{con:1} for the first computation.
    \item In the second branch, the verdict is obtained with the second computation. On acceptance, its output is discarded, and a fresh sample is drawn from the \emph{first} computation at the index that was submitted. On rejection, resampling gives $\bot$.
\end{itemize}
We use this comparison for adaptive soundness (\cref{def:3}) and for privacy, where the simulator of \cref{sec:13} computes the verdict with a dummy computation.

\paragraph{Testing the View.} We consider an efficient quantum prover $\prv$ and an efficient quantum test $B$ with shared quantum advice that is independent of the setup, where sizes count gates and advice qubits. Recall that the view is $V = (\pk, M, R)$. The classical fields may decide how the test measures $R$, but the test sees neither the verdict $d$ nor the output $O$. The same prover, test and advice are used in both branches.

\begin{experimentbox}{Changing the computation used for the verdict}{exp:13}{(D, D', b, \prv, B)}
\begin{boxsteps}
    \item Run \cref{exp:6} for the protocol of \cref{con:1} at security parameter $\lambda$, with the computation $D$ if $b = 0$ and with $D'$ if $b = 1$, to obtain $(U, V, d, O)$.
    \item Compute $b_B \samp B(V)$, for all submissions including malformed ones.
    \item If $b = 1$, replace $O$ by $\Resample(D, U, d)$ of \cref{exp:7}.
    \item \kw{Return} $(U, d, O, b_B)$.
\end{boxsteps}
\end{experimentbox}

Note that the branch $b = 1$ samples from $D$ at the accepted index, also when $D$ and $D'$ assign different circuits to it. Both branches run the test on malformed submissions and on rejections as well, in which case the output is $\bot$.

\paragraph{Tested Masses.} A probability with the subscript $D$ refers to \cref{exp:6} run with the computation $D$, including the view test of \cref{exp:13} but before resampling. For a valid index $u$ and a string $o$ of the output length of $D(u)$, we define the \emph{tested masses}
\begin{equation}\label{eq:tested-masses}
    a_D^B(u, o) = \Pr_D\left[ U = u,\ d = 1,\ O = o,\ b_B = 1 \right], \qquad a_D^B(u) = \sum_o a_D^B(u, o).
\end{equation}
There is no conditioning on acceptance or on the result of the test. In the second branch, the mass at $(u, o)$ is $a_{D'}^B(u) \cdot \cD_{D(u)}(o)$. Indeed, we sum over the original outputs of $D'(u)$, and we then draw independently from $D(u)$ given the accepted index.

\begin{theorem}[Comparison of Computations]\label{thm:9}
Assume the hypotheses of \cref{thm:5}, and fix a public specification and a polynomial size bound. Then, for all sufficiently large $\lambda$ and any two admissible computations $D, D'$ for this specification, in \cref{exp:13} with \cref{con:1}, for every prover, test and shared advice of size within the bound,
\begin{align}
    \frac{1}{2} \sum_{u, o} \left| a_D^B(u, o) - a_{D'}^B(u)\, \cD_{D(u)}(o) \right| &\leq 2^{-\lambda}, \label{eq:compare-accepted} \\
    \left| \Pr_D[b_B = 1] - \Pr_{D'}[b_B = 1] \right| &\leq 2^{-\lambda}, \label{eq:compare-view}
\end{align}
where the sum is over the valid indices $u$ and the strings $o$ of the output length of $D(u)$.
\end{theorem}

\begin{corollary}[Comparison of Computations from $\LWE$ and Obfuscation]\label{cor:8}
Both bounds of \cref{thm:9} hold under the $\LWE$ assumption of \cref{sec:3-4}, assuming indistinguishability obfuscation as in \cref{exp:2}.
\end{corollary}
\begin{proof}
This follows from \cref{cor:2,thm:9}.
\end{proof}

\paragraph{How We Use the Theorem.} We use \cref{thm:9} in two ways.
\begin{itemize}
    \item \emph{Adaptive soundness.} We take $D' = D$ and $B \equiv 1$ in \cref{eq:compare-accepted}. The first mass is then the probability of acceptance at $u$ with the output $o$. The second is the probability of acceptance at $u$, multiplied by the probability of $o$ in an independent run. Since the branches agree on every rejected index, the left-hand side is exactly the distance in the adaptive soundness clause.
    \item \emph{Privacy.} In \cref{sec:13}, we apply \cref{thm:9} with a different computation in the verdict, to the test of \cref{exp:8}, which receives the verdict and the output as well. With a common public output length $\ell$, these extra inputs take the $2^\ell$ values $(1, o)$ and the rejection value $(0, \bot)$.
\end{itemize}
With a different computation in the verdict and a non-constant test, the rejections need not have the same tested mass. By \cref{eq:compare-view}, however, the tested rejection probability summed over the indices equals $\Pr[b_B = 1] - \Pr[d = 1,\ b_B = 1]$ in each branch. The index stays available to the test, since it is parsed from the submission, which is a classical part of the view. Hence, a test that must distinguish rejected indices can include a predicate on the index in its decision.

\paragraph{Overview of the Proof.} Recall that all wires, computational and check, are teleported together, and that each transfer uses a secret real Clifford. The verifier reads all wires, checks that every check wire reads zero, and then selects the designated outputs. We consider two laws on the full readout. The \emph{ideal law} is the measurement of the circuit on all computational wires together with zeros on the check wires. The \emph{uniform law} puts equal weight on every readout. The proof has three steps, one per subsection.
\begin{enumerate}
    \item In \cref{sec:12-1}, we consider a linear map on real matrices, and we average it over the conjugation by a uniform real Clifford (\cref{lem:6}).
    \item In \cref{sec:12-2}, we use this average once per pair. It approximates the readout probabilities at an index $u$ by $\alpha_u$ times the ideal law plus $\beta_u$ times the uniform law, where $\alpha_u$ and $\beta_u$ are common to both computations (\cref{lem:7}).
    \item In \cref{sec:12-3}, we bound the uniform contribution by the failures of the zero check, and we prove \cref{thm:9}.
\end{enumerate}

\subsection{The Real Clifford Average}\label{sec:12-1}
In this section, we compute the average of an arbitrary linear map on real matrices over the conjugation by a uniform real Clifford.

\begin{lemma}[Real Clifford Average]\label{lem:6}
Let $\dN = 2^N$, and let $F$ be an exactly uniform real Clifford on $N$ wires. For a linear map $\cA$ on the space of real $\dN \times \dN$ matrices, define
\begin{equation*}
    \overline{\cA}(\Ymat) = \E_F\ F^\tp\, \cA\left( F\, \Ymat\, F^\tp \right) F.
\end{equation*}
Then there are real scalars $a$ and $b$, determined by $\cA$ alone, such that for all real symmetric $\Ymat$,
\begin{equation*}
    \overline{\cA}(\Ymat) = a \cdot \tr(\Ymat)\, \frac{I}{\dN} + b \cdot \left( \Ymat - \tr(\Ymat)\, \frac{I}{\dN} \right).
\end{equation*}
\end{lemma}

\paragraph{Why Arbitrary Linear Maps.} The total width is $N = n + t$, and the pairs are $(B_{j-1}, A_j)$, each half of dimension $\dN = 2^N$. In \cref{sec:12-2}, we expand the effects in Paulis and collect the two factors that belong to one pair. This gives a map on real matrices of the form
\begin{equation*}
    \Ymat \mapsto \tr\left( (P_j^B)^\tp\, \Ymat \right) P_j^A, \qquad P_j^B \text{ on } B_{j-1}, \quad P_j^A \text{ on } A_j.
\end{equation*}
The transpose cannot be dropped, since a single factor may be skew-symmetric. Such a map preserves neither positivity nor the trace. Thus, we state the lemma for arbitrary linear maps on real matrices.

\begin{proof}[Proof of \cref{lem:6}]
We proceed in three steps.

\emph{Equivariance.} For a fixed real Clifford $G$, the product $FG$ is uniform like $F$. By this change of variables, $\overline{\cA}(G\, \Ymat\, G^\tp) = G\, \overline{\cA}(\Ymat)\, G^\tp$. In particular, this holds for every real Pauli $G$.

\emph{The average is diagonal in the full real Pauli basis.} Conjugation by the Pauli of label $c$ multiplies the Pauli of label $v$ by $(-1)^{[c, v]}$. Here, $[c, v]$ is the polar form of \cref{sec:11-2}, which sums the products of the flip bits of one label with the phase bits of the other over both orders. Two distinct labels differ in a coordinate, and a single flip or phase there separates the two characters. So each joint eigenspace of these conjugations is one-dimensional. Since $\overline{\cA}$ commutes with all these conjugations, it preserves each joint eigenspace. Hence, it is diagonal in the basis of all real Paulis.

\emph{One eigenvalue on the non-identity symmetric Paulis.} Let $\overline{\cA}(P) = bP$ for one $P \in \cP_N \setminus \{I\}$. For any other such $Q$, \cref{lem:5} gives a real Clifford $G$ with $G P G^\tp = \pm Q$. Then $\pm\overline{\cA}(Q) = G\, \overline{\cA}(P)\, G^\tp = \pm bQ$ with the same sign. Thus, $\overline{\cA}$ acts by $b$ on the span of these Paulis, which is the traceless symmetric subspace by \cref{sec:3-1}. Defining $a$ by $\overline{\cA}(I) = aI$ completes the proof.
\end{proof}

In \cref{sec:12-2}, we contract the effects one pair at a time. Before we apply the formula of \cref{lem:6} at the next pair, the matrix that is obtained from the preceding pairs is averaged over their independent hidden Cliffords. The scalar $a$ multiplies the coefficient of $I/\dN$, and the scalar $b$ multiplies the coefficient of the difference between the ideal state and $I/\dN$.

\subsection{The Readout Distribution}\label{sec:12-2}
In this section, we show that the probabilities of the readout before the zero check are a signed combination of the ideal law and the uniform law, with coefficients that do not depend on the computation (\cref{lem:7}). Recall that there are $L = 3n + 1$ gate positions and $J = L + 2$ instructions, and that the last outcome is $Y_J = (v, w)$ with $n$ computational bits and $t = \lambda + 4$ extra bits.

\paragraph{Masses before the Zero Check.} Let $\pass$ be the conjunction of the calibration checks of \cref{exp:11}. For a valid index $u$, we let $p_D(u, v, w)$ be the probability, in the actual protocol with the computation $D$, of the event
\begin{equation}\label{eq:before-check}
    U = u, \qquad \pass = 1, \qquad b_B = 1, \qquad Y_J = (v, w).
\end{equation}

\begin{lemma}[Readout before the Zero Check]\label{lem:7}
In the setting of \cref{thm:9}, fix the public parameters, the prover, the view test and the advice. Let $p_D$ be as above on $N = n + t$ wires, and let $\Dt_{D(u)}$ be the ideal distribution of all $n$ computational bits. Then there exist real coefficients $\alpha_u$ and $\beta_u$ such that, for every admissible computation $D$,
\begin{equation*}
    p_D(u, v, w) = \alpha_u\, \Dt_{D(u)}(v)\, \ind\{w = 0^t\} + \beta_u\, 2^{-N} + e_D(u, v, w), \qquad \|e_D\|_1 \leq \epsav = 2^{-\lambda - 4},
\end{equation*}
where the norm sums over all valid indices and all full readouts.
\end{lemma}

The intuition is as follows. The identity component of the Clifford average has a constant diagonal. Thus, a term that is uniform over all $2^N$ padded readouts appears next to the ideal distribution. Since the ideal computation always has $w = 0^t$, the readouts that fail the zero check bound the uniform term.

We stress that $\alpha_u$ and $\beta_u$ are \emph{not} probabilities. The multilinear forms of \cref{def:6} have no positivity, and both coefficients may be negative. What we need is that the same $\alpha_u$ multiplies the ideal distribution for $D$ and for $D'$. After summing the accepted readouts for $D'$ and drawing a fresh sample from $D(u)$, one gets $\alpha_u\, \cD_{D(u)}(o)$. The tested mass for $D$ contains the same term, and so the two cancel.

\paragraph{Overview of the Proof.} The proof proceeds in the following order.
\begin{enumerate}
    \item In the actual experiment, \cref{lem:5} exchanges the hidden Cliffords for independent uniform ones.
    \item Only then does \cref{thm:7} approximate the joint probabilities by the common forms.
    \item We expand the effects in Paulis and group the factors by pair. For a fixed outcome, the product of the traces is a diagonal entry of a matrix that is built pair by pair (\cref{claim:bell-product}).
    \item We average over the hidden Cliffords, one pair at a time, with \cref{lem:6}. We then take the diagonal entry at the readout, and we sum over the earlier outcomes and over the Pauli terms.
\end{enumerate}
We first set up the Pauli expansion and prove \cref{claim:bell-product}, and we then prove the lemma.

\paragraph{One Term of the Pauli Expansion.} We begin with the hidden Cliffords fixed. Let $\theta = (D, G_1, \dots, G_{L+1})$, let $u$ be an index and $y$ an outcome string, and let $E_i^{\theta,u}(y)$ be the effects. The instructions act on $B_0$, on the pairs $(A_j, B_j)$ and on $A_{L+1}$. Thus, the tuples of basis elements have the form
\begin{equation}\label{eq:bell-tuple}
    \bP = \left( P_1^B,\ P_1^A \otimes P_2^B,\ \dots,\ P_L^A \otimes P_{L+1}^B,\ P_{L+1}^A \right),
\end{equation}
where $P_j^B$ acts on $B_{j-1}$ and $P_j^A$ on $A_j$. We must keep the middle elements with two skew-symmetric factors. Indeed, under transposition, each factor of the tensor product contributes a minus sign. Hence, the product is symmetric and belongs to the basis.

\paragraph{The Frames and the Pair Maps.} The frames are given by the rule of \cref{con:4}, applied to every label $y$, also for prefixes of probability zero, namely
\begin{equation*}
    F_1 = G_1 X^{\hinit}, \qquad F_{j+1} = P_\zeta\, G_{j+1}\, \Scc, \qquad P_\zeta = X^{\rX} Z^{\rZ},
\end{equation*}
where $\Scc$ is the Clifford correction from $\baux$ at an active $\CCZ$ position and the identity otherwise. The effect of the instruction $j$ involves $F_j$ through the measurement on $B_{j-1}$. The effect of the instruction $j + 1$ involves $F_j^\tp$, since the frame is undone on $A_j$. We group the two appearances of $F_j$ in the map
\begin{equation}\label{eq:pair-map}
    \cT_j(\Ymat) = \tr\left( (P_j^B)^\tp\, F_j\, \Ymat\, F_j^\tp \right) \cdot F_j^\tp\, P_j^A\, F_j.
\end{equation}
Here, the trace accounts for the measurement that involves $B_{j-1}$, and it multiplies the Pauli on $A_j$, written in the coordinates of the ideal computation. We apply these maps in order, starting from the all-zero projector. Between consecutive maps, we conjugate by the ideal gate and multiply by the weights of the Bell and auxiliary measurements.

\begin{claim}[Product of Traces for a Fixed Outcome]\label{claim:bell-product}
Fix $\theta$, a valid index $u$ and an outcome string $y$ that ends in $(v, w)$ for \cref{con:4}. Let $E_i^{\theta,u}(y)$ be the effects and let $\bP$ be a basis tuple as in \cref{eq:bell-tuple}. At the gate position $j$ of the compiled circuit $D(u)$, let $U_j$ be the ideal gate on the $N$ padded wires, which is the identity at idle positions, and let $\gamma_j = 1$ at a Clifford position and $\gamma_j = 1/8$ at an active or idle $\CCZ$ position. Define
\begin{equation*}
    Z_1 = \cT_1\left( \dyad{0^N} \right), \qquad Z_{j+1} = \frac{\gamma_j}{\dN}\, \cT_{j+1}\left( U_j\, Z_j\, U_j^\tp \right) \quad (1 \leq j \leq L).
\end{equation*}
Then
\begin{equation*}
    \prod_{i=1}^{J} \tr\left( \bP_i\, E_i^{\theta,u}(y) \right) = \bra{v, w}\, Z_{L+1}\, \ket{v, w}.
\end{equation*}
\end{claim}
\begin{proof}
We first contract a Bell measurement, and we then argue by induction on the pair.

\emph{One Bell measurement.} At the gate $j$, the instruction $j + 1$ undoes $F_j$ on $A_j$. At a Clifford position, it then applies $U_j$. At a $\CCZ$ position, fixing $\baux$ gives the unnormalized operation $2^{-3/2}\,\Scc\, U_j$, where both operators are the identity when the position is idle, and the weight is $\gamma_j = 1/8$ for either kind. With the next hidden Clifford, the operation on $A_j$ before the Bell measurement is thus $\sqrt{\gamma_j} \cdot G_{j+1}\, \Scc\, U_j\, F_j^\tp$. For the Bell label, we have $(I \otimes P_\zeta)\ket{\Phi} = (P_\zeta^\tp \otimes I)\ket{\Phi}$. So in the Bell bra, $P_\zeta$ sits on the first register, where it combines with $G_{j+1}\,\Scc$ into $F_{j+1}$. Hence,
\begin{equation*}
    W_j = F_{j+1}\, U_j\, F_j^\tp, \qquad E_{j+1}^{\theta,u}(y) = \gamma_j\, (W_j^\tp \otimes I)\, \dyad{\Phi}\, (W_j \otimes I).
\end{equation*}
Pairing this effect with $P_j^A \otimes P_{j+1}^B$ and expanding both copies of $\ket{\Phi}$ gives
\begin{equation*}
    \tr\left( (P_j^A \otimes P_{j+1}^B)\, E_{j+1}^{\theta,u}(y) \right) = \frac{\gamma_j}{\dN} \sum_{a, b} \left( W_j P_j^A W_j^\tp \right)_{a,b} \left( P_{j+1}^B \right)_{a,b} = \frac{\gamma_j}{\dN}\, \tr\left( (P_{j+1}^B)^\tp\, W_j\, P_j^A\, W_j^\tp \right).
\end{equation*}
Note that the transpose on $P_{j+1}^B$ gives a factor $-1$ if the two factors are both skew-symmetric.

\emph{The induction.} For the base case, the outcome $\hinit$ labels the vector $G_1\ket{\hinit} = F_1\ket{0^N}$, whose projector is $F_1 \rho_0 F_1^\tp$ with $\rho_0 = \dyad{0^N}$. By the symmetry of $P_1^B$, the scalar in $Z_1$ is the trace of the initial effect against $\bP_1 = P_1^B$. For the step, suppose that $Z_j$ equals $F_j^\tp P_j^A F_j$ multiplied by the product of the first $j$ traces. Then, in $Z_{j+1}$, the outgoing Pauli $F_{j+1}^\tp P_{j+1}^A F_{j+1}$ has as its coefficient the previous product multiplied by
\begin{equation*}
    \frac{\gamma_j}{\dN}\, \tr\left( (P_{j+1}^B)^\tp\, F_{j+1}\, U_j\, F_j^\tp\, P_j^A\, F_j\, U_j^\tp\, F_{j+1}^\tp \right),
\end{equation*}
which is the Bell trace above, since $F_{j+1}\, U_j\, F_j^\tp = W_j$. Finally, the effect of the final readout is $F_{L+1}\dyad{v, w}F_{L+1}^\tp$, and its trace against $P_{L+1}^A$ is the diagonal entry at $(v, w)$ of $F_{L+1}^\tp\, P_{L+1}^A\, F_{L+1}$.
\end{proof}

Observe that each frame $F_j$ occurs only in the map $\cT_j$. When we average over the hidden Cliffords below, the string $y$ is the label of a summand, and not something that we condition on. Thus, the corrections that are fixed by $D$, $u$ and $y$ are fixed, and the frames stay independent, since each depends on its own $G_j$. By linearity, we can average one map at a time and read off the diagonal entry of the mean.

\begin{proof}[Proof of \cref{lem:7}]
We follow the steps of the overview.

\emph{Step 1: Exchanging the hidden Cliffords.} We perform this exchange while we are still averaging probabilities. The private input uses only the signed generator images of $(G_1, \dots, G_{L+1})$. With $D$, the prover, the view test and the advice fixed, everything else in the experiment is a randomized postprocessing of these images. Hence, passing from the tuple of the sampler to independent uniform real Cliffords moves the joint distribution by at most $2^{-\lambda - 6}$ in statistical distance. This is a total $\ell_1$ cost of at most $2 \cdot 2^{-\lambda - 6} = 2^{-\lambda - 5}$ on the events of \cref{eq:before-check}. The order matters here. Had we first expanded the probabilities in the multilinear forms, we would be averaging signed quantities with no bound on their norm, and the statistical distance would give nothing term by term.

\emph{Step 2: A common multilinear form.} All computations use the same public instruction circuits of \cref{con:4}, and only $\theta = (D, G_1, \dots, G_{L+1})$ varies. For every admissible $D$ and every tuple of real Cliffords, these circuits give valid instructions at all indices and prefixes, always with the same public dimensions. Thus, \cref{thm:7} with the fixed prover, test and advice of \cref{exp:13} gives one form $\Lambda_u$ for each index, shared by all these private inputs, with
\begin{equation}\label{eq:form-event}
    \Pr_\theta\left[ U = u,\ \pass = 1,\ Y = y,\ b_B = 1 \right] \approx \Lambda_u\left( E_1^{\theta,u}(y), \dots, E_J^{\theta,u}(y) \right),
\end{equation}
where the total absolute error over $u$ and $y$ is at most $2^{-\lambda - 5}$ for each $\theta$.

We now link this to sampling, with the hidden Cliffords fixed. At a valid index, \cref{con:1} performs exactly the adaptive verification before the zero check, and a malformed message contributes to neither event. Moreover, measuring $R$ in the test $B$ commutes with the verification, since the verifier uses only the classical key and the message. Hence, the left-hand side of \cref{eq:form-event}, summed over the labels whose final entry is $(v, w)$, gives the probability of \cref{eq:before-check} for this tuple.

We average both sides over independent uniform hidden Cliffords. Since the bound holds for every fixed tuple, the triangle inequality keeps the total error at most $2^{-\lambda - 5}$, also when the sum is restricted to valid indices. We then fix $D$, a valid index $u$ and a full outcome label $y$. We emphasize that if one conditioned on observing the labels, the law of the $G_j$ could change. In the joint probability, in contrast, the summand can be averaged over independent uniform $G_j$.

\emph{Step 3: Expanding the effects.} The basis elements are trace-orthogonal with squared norm equal to the dimension of the register. Thus, each trace coefficient is divided by $\dN$ at either endpoint and by $\dN^2$ at each of the $L$ middle instructions. So the contribution of a tuple $\bP$ is
\begin{equation*}
    \dN^{-2(L+1)}\ \Lambda_u(\bP)\ \prod_{i=1}^{J} \tr\left( \bP_i\, E_i^{\theta,u}(y) \right).
\end{equation*}
By \cref{claim:bell-product}, the product of traces is the diagonal entry at $(v, w)$ of $Z_{L+1}$. Since $\Lambda_u$ is common to all private inputs, only this entry needs to be averaged.

\emph{Step 4: Averaging the pairs in order.} With $D$, $u$ and $y$ fixed as labels, the outcome $\hinit$ and each $\zeta$ are fixed, as are the auxiliary labels, which together with the gates of $D(u)$ determine every $\Scc$. Hence, each frame $F_1 = G_1 X^{\hinit}$ or $F_{j+1} = P_\zeta\, G_{j+1}\, \Scc$ is the uniform real Clifford of its own pair, multiplied by fixed elements on the left and on the right. Therefore, it is uniform. Since $Z_j$ involves only $G_1, \dots, G_j$, the frame $F_{j+1}$ is uniform independently of $Z_j$, and we obtain
\begin{equation*}
    \E[Z_{j+1}] = \frac{\gamma_j}{\dN} \cdot \E[\cT_{j+1}]\left( U_j\, \E[Z_j]\, U_j^\tp \right).
\end{equation*}
Moreover, $\cT_j$ is the conjugate by the frame $F_j$ of the real linear map $\Ymat \mapsto \tr((P_j^B)^\tp\, \Ymat)\, P_j^A$, and the frame is uniform. So $\E[\cT_j]$ is exactly the Clifford average of \cref{lem:6}, with scalars that are determined by the two Paulis on the pair $j$ alone.

It is important that we work with the mean of the matrix and not with the matrix itself, because the two scalars of \cref{lem:6} exist for symmetric inputs only. For example, let $P_1^B = I$ on $B_0$, and let $P_1^A$ on $A_1$ and $P_2^B$ on $B_1$ both be equal to $XZ$ on the first wire and the identity elsewhere. Each of the two is skew-symmetric, so their tensor product is symmetric and a valid basis element. The first trace is $1$, yet $Z_1 = F_1^\tp P_1^A F_1$ is non-zero and skew-symmetric for every $F_1$. In contrast, the means stay symmetric, as we show next.

\emph{Following the two components.} Let $\ket{\psi_0} = \ket{0^N}$ and $\ket{\psi_j} = U_j\ket{\psi_{j-1}}$. We start from $\rho_0 = I/\dN + (\dyad{\psi_0} - I/\dN)$. The first averaged map scales each of the two terms by its own factor. At the gate $j$, the conjugation by $U_j$ fixes $I/\dN$ and maps the traceless term for $\ket{\psi_{j-1}}$ to that for $\ket{\psi_j}$. Hence, the next averaged map again receives a symmetric input, and each of the two coefficients receives its scalar from $\E[\cT_{j+1}]$ together with the factor $\gamma_j/\dN$. For the fixed Pauli tuple, let $c_0$ be the product of all the multipliers of the identity component and $c_1$ the product of all the multipliers of the traceless component, where the factors $\gamma_j/\dN$ are included in both. Then
\begin{equation*}
    \E[Z_{L+1}] = c_0\, \frac{I}{\dN} + c_1 \left( \dyad{\psi_L} - \frac{I}{\dN} \right).
\end{equation*}
All the dependence on the gates sits in the ideal state. Indeed, the two multipliers from $\E[\cT_j]$ depend only on $P_j^B$ and $P_j^A$, and $\gamma_j/\dN$ depends only on the public layout, also when a $\CCZ$ position is idle. Thus, $c_0$ and $c_1$ depend neither on $D$ nor on the readout.

\emph{The final readout.} The compiled circuit leaves the $t$ extra wires at zero. So the diagonal entry at $(v, w)$ of the ideal projector is $\Dt_{D(u)}(v)\,\ind\{w = 0^t\}$. Hence, the diagonal entry of the mean matrix is
\begin{equation*}
    c_1\, \Dt_{D(u)}(v)\, \ind\{w = 0^t\} + (c_0 - c_1)\, 2^{-N},
\end{equation*}
where the traceless component gives the whole ideal coefficient and a part of the uniform one. We sum over the Pauli tuples and over the labels that precede $(v, w)$, with the weights $\dN^{-2(L+1)}\,\Lambda_u(\bP)$. We let $\alpha_u$ be the weighted sum of $c_1$ and $\beta_u$ the weighted sum of $c_0 - c_1$. These coefficients are real, with no guarantee on their sign. However, the form, the basis tuples and the ranges of the labels do not depend on the computation. Thus, the coefficients are common to all $D$.

\emph{The error.} Summing out the earlier labels does not increase the sum of the absolute errors. The sampler contributes $2^{-\lambda - 5}$ and the multilinear approximation contributes $2^{-\lambda - 5}$, which gives $\|e_D\|_1 \leq 2^{-\lambda - 4}$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:9}}{the Comparison Theorem}}\label{sec:12-3}
In this section, we prove \cref{thm:9} from \cref{lem:7} and the hiding clause of \cref{def:6}.

\paragraph{Overview of the Proof.} For \cref{eq:compare-accepted}, we first bound the uniform coefficients $\beta_u$ by the probability of the readouts that fail the zero check. We then compare the accepted masses, in which the ideal terms cancel and only a $2^{-t}$ fraction of the uniform terms remains. \Cref{eq:compare-view} follows directly from the hiding of the adaptive protocol.

\begin{proof}[Proof of \cref{thm:9}]
The computations $D$ and $D'$ have the same specification, prover, view test and advice. Thus, \cref{lem:7} gives common coefficients $\alpha_u$ and $\beta_u$ for both.

\emph{Controlling the uniform contribution by rejection.} At each valid index $u$, the ideal term vanishes on all $2^N - 2^n$ readouts with $w \neq 0^t$, so that
\begin{equation*}
    \sum_v \sum_{w \neq 0^t} p_D(u, v, w) = \left( 1 - 2^{-t} \right) \beta_u + \sum_v \sum_{w \neq 0^t} e_D(u, v, w).
\end{equation*}
The left-hand side is a probability. We take absolute values at this index and then sum over the indices, which gives
\begin{equation*}
    \left( 1 - 2^{-t} \right) \sum_u |\beta_u| \leq \sum_{u, v} \sum_{w \neq 0^t} p_D(u, v, w) + \|e_D\|_1 \leq 1 + \epsav,
\end{equation*}
because the events at different indices are disjoint. Note that we take the absolute value per index before summing, since otherwise coefficients $\beta_u$ of opposite signs could cancel.

\emph{Comparing the accepted masses.} Given a well-formed message at a valid index $u$, the verifier of \cref{con:1} accepts exactly when the calibration succeeds and $w = 0^t$. Hence, restricting $p_D$ to $w = 0^t$ counts exactly the accepted executions in which the view test is positive, and it keeps a $2^{-t}$ fraction of the uniform term. Let $R_u$ be the law that is obtained by projecting a uniform string of $n$ bits onto the designated outputs of $D(u)$. Projecting $v$ onto these outputs for $D$, and summing out all $n$ computational bits for $D'$, we obtain
\begin{align*}
    a_D^B(u, o) &= \alpha_u\, \cD_{D(u)}(o) + 2^{-t} \beta_u\, R_u(o) + e'_D(u, o), \\
    a_{D'}^B(u) &= \alpha_u + 2^{-t} \beta_u + e''_{D'}(u),
\end{align*}
with remainders of $\ell_1$ norm at most $\epsav$ each. Multiplying the second line by $\cD_{D(u)}(o)$ preserves the $\ell_1$ norm of its remainder. So together the remainders cost at most $(\epsav + \epsav)/2 = \epsav$ in \cref{eq:compare-accepted}.

When we subtract $a_{D'}^B(u)\,\cD_{D(u)}(o)$ from $a_D^B(u, o)$, the two copies of $\alpha_u\,\cD_{D(u)}(o)$ cancel at every $(u, o)$. The remaining uniform discrepancy at $u$ is $2^{-t}\,|\beta_u| \cdot \SD(R_u, \cD_{D(u)}) \leq 2^{-t}\,|\beta_u|$. Therefore, the left-hand side of \cref{eq:compare-accepted} is at most
\begin{equation*}
    2^{-t} \sum_u |\beta_u| + \epsav \leq \frac{1 + \epsav}{2^t - 1} + \epsav \leq 2^{-\lambda},
\end{equation*}
where we used $t = \lambda + 4$ and $\epsav = 2^{-\lambda - 4}$.

\emph{The unconditional view test.} For fixed tuples $G$ and $G'$ of hidden real Cliffords, the private inputs $(D, G)$ and $(D', G')$ are both admissible for the public instruction circuits of \cref{con:4}. The prover and the view test use one advice state in both branches. The test receives the view and nothing else, on all submissions, including malformed messages and all rejections. Thus, the hiding clause of \cref{def:6}, which holds by \cref{thm:7}, bounds the difference of the unconditional test probabilities by $2^{-\lambda}$. The average over the actual choices of $G$ and $G'$ keeps the bound, which proves \cref{eq:compare-view}.
\end{proof}

\clearpage
\section{Privacy of the Computation}\label{sec:13}
In this section, we prove that our sampling protocol keeps the computation of the verifier private, in the sense of \cref{def:4}. We consider the privacy experiment of \cref{exp:8}, in which the computation $D$ assigns a sampling circuit to every valid index, and the prover picks the index once it has the public key.

\begin{theorem}[Private Verification of Sampling]\label{thm:10}
Assume the hypotheses of \cref{thm:5}, and fix a polynomial size bound and a common public output length $\ell$. Then \cref{con:1}, run at the internal parameter $\lpriv = \lambda + \ell + 4$ with the common internal specification of \cref{eq:private-size}, is a private verification protocol for quantum sampling (\cref{def:4}), with the single simulator of \cref{con:5} for all admissible computations. More precisely, the following hold.
\begin{enumerate}
    \item The protocol satisfies simultaneous completeness as in \cref{thm:8}.
    \item For each polynomial bound on the size of the adversary and all sufficiently large $\lambda$, the adaptive soundness error of \cref{def:3} is at most $2^{-\lambda}$, and the distinguishing advantage in \cref{exp:8} is at most $2^{-\lambda}$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Private Verification of Sampling from $\LWE$ and Obfuscation]\label{cor:9}
Under the $\LWE$ assumption of \cref{sec:3-4}, and assuming indistinguishability obfuscation as in \cref{exp:2}, the private verification guarantees of \cref{thm:10} hold.
\end{corollary}
\begin{proof}
This follows from \cref{cor:2,thm:10}.
\end{proof}

Note that the released sample can by itself leak information on $D$. \Cref{thm:10} accounts for this by comparing the real execution with one in which the challenger adds a fresh sample from the real circuit to the simulated view and verdict, in case of acceptance. Thus, the output test may use this sample when it measures $R$.

The section is organized as follows. We first give the simulator (\cref{con:5}). In \cref{sec:13-1}, we prove \cref{thm:10}, with separate comparisons for every accepted sample and for rejection.

\paragraph{Main Idea.} For privacy, we change the computation that is used for the setup and the verification to a dummy computation $D_0$. Only the challenger needs $D$, in order to draw a fresh sample on acceptance. The comparison theorem (\cref{thm:9}) then relates the execution with $D$ to the execution with $D_0$. To apply it, both computations must be admissible for the same specification, and the error must be small enough to be summed over all possible samples.

\paragraph{The Dummy Computation.} The simulator builds $D_0$ from $\spec$ alone. Recall that $\ell \leq n$. The dummy sampling circuit has all $n$ wires initialized to zero, identity gates at all padded positions, and its first $\ell$ wires designated as outputs. The computation $D_0$ is the classical circuit that ignores the index and hard-wires each bit of the description of this one circuit. Thus, at each valid index, it gives a circuit inside the sampling bounds with the constant output $0^\ell$.

\paragraph{A Common Internal Specification.} The constant classical map $D_0$ can be larger than the public size bound for $D$ allows, whereas \cref{thm:9} needs both maps to be admissible for the same specification. Therefore, both setups use the specification that is obtained from $\spec$ by replacing the bound on the classical map with
\begin{equation}\label{eq:private-size}
    \max\left\{ \text{public bound on the size of the map},\ \text{size of } D_0 \right\},
\end{equation}
where the size of $D_0$ is that of the classical circuit that writes the description, for a fixed implementation of $D_0$. The universal circuit of \cref{sec:5} reserves that many bits for the padded description of the map. So both setups use the same width, which is polynomial and computable from $\spec$ alone. The private computations that are accepted as inputs, with their size bound, the index set, the bounds on the sampling circuits and the output length are all unchanged.

\paragraph{The Internal Parameter.} With a common public output length $\ell$, the proof has one error term for each of the $2^\ell$ pairs $(1, o)$, plus one for the pair $(0, \bot)$ of a rejection. To pay for the sum, both setups run \cref{con:1} at the internal parameter
\begin{equation*}
    \lpriv = \lambda + \ell + 4,
\end{equation*}
where $\ell$ bits account for the number of accepted strings and four bits for the constants and the rejection. Both public keys contain the security parameter of the adaptive protocol in unary, as $1^{\lpriv}$.

\paragraph{How the Verdict Is Simulated.} In \cref{exp:6}, the prover receives $\pk$ and sends one classical message, whose initial field is the index and whose remainder is the proof. The verifier rejects if the index is incomplete or invalid, or if the proof is malformed. For a valid index and a well-formed proof, its decision uses the matching secret key. Now, an output test is able to check that a malformed message $M$ or an invalid index leads to rejection, and even a well-formed $M$ can be correlated with $R$. Therefore, the simulator verifies the very message in $V$, with the secret key that matches the public key of that view.

\begin{constructionbox}{Simulating the view and verdict}{con:5}{\Sim^{\prv}(1^\lambda, \spec)}
\begin{boxsteps}
    \item Using the common internal specification, generate $(\pk, \sk)$ by the setup of \cref{con:1} at the parameter $\lpriv$ with the computation $D_0$.
    \item Invoke the prover $\prv(\pk)$ once to obtain $(M, R)$, and keep $V = (\pk, M, R)$.
    \item If $M$ is malformed or its index is invalid, set $d = 0$. Otherwise, run the classical verifier with $\sk$ on $M$ and keep only its verdict $d$.
    \item \kw{Return} $(V, d)$ without acting on $R$.
\end{boxsteps}
\end{constructionbox}

\paragraph{Efficiency and Output.} The setup and the verification are efficient, and the prover is invoked once. The simulator outputs exactly the joint state of $(V, d)$ in \cref{exp:6} with the computation $D_0$. Indeed, it uses the matching setup and verification on the message from a single invocation, and it leaves $R$ untouched. Any sample that the dummy verifier computes is discarded.

\paragraph{The Challenger.} The challenger of \cref{exp:8} parses $U$ from the initial index field of $M$, where it keeps even an invalid index and sets $U = \bot$ only for an incomplete field. If the verifier rejects, the challenger sets $O = \bot$ without evaluating $D$, which covers missing and invalid indices. On acceptance, $U$ is valid, and $O$ is drawn afresh from $\cD_{D(U)}$, independently of the view given $U$ and $d$. In the real execution, the verifier uses $D$ throughout.

\subsection{Proof of Privacy}\label{sec:13-1}
In this section, we prove \cref{thm:10}.

\paragraph{The Two Tests.} Recall that \cref{thm:9} gives two bounds, and we use both. The bound of \cref{eq:compare-accepted} controls the change in the joint probabilities of a positive test, acceptance, the index and the sample. The bound of \cref{eq:compare-view} controls how much the unconditional probability of a positive test changes. The view test $B$ of \cref{sec:12} and the output test $\Tout$ of \cref{def:4} may each share quantum advice with $\prv$, which is fixed before the setup. The view test $B$ receives only $V = (\pk, M, R)$, whereas the output test also sees $d$ and $O$, and its measurement of $R$ may depend on both.

\paragraph{Overview of the Proof.} The proof has the following steps.
\begin{enumerate}
    \item \emph{Completeness and soundness.} We observe that the increased parameter keeps the sampling guarantees.
    \item \emph{A test for each accepted sample.} For one value of $(d, O)$, say acceptance with a particular sample string $o$, we define a view test that runs the output test on the given view, the verdict $1$ and this fixed string. Whenever acceptance occurs with exactly this sample, both tests measure $R$ in the same way. Hence, \cref{eq:compare-accepted} controls the change in the probability that the view test returns $1$ \emph{and} the output is $o$.
    \item \emph{One threshold for all strings.} We show that these bounds hold for all strings beyond a single threshold on $\lambda$.
    \item \emph{Rejection.} We treat the event of a rejection with one more view test, using both bounds of \cref{thm:9}.
    \item \emph{The total.} The events above partition each execution, and we sum the errors.
\end{enumerate}

\begin{proof}[Proof of \cref{thm:10}]
Let $p = \lpriv$. Since $\ell$ is bounded by the polynomial width of the circuits, $p$ is polynomial in $\lambda$. Since $p \geq \lambda$, all public bounds and the sizes of the prover, the test and the advice are polynomial in $p$.

\emph{Step 1: Completeness.} The computation $D$ is admissible for the common internal specification. By \cref{thm:8} at the parameter $p$, with all but negligible probability over the setup, a single key pair is good for all valid indices $u$. That is, the honest rejection probability and the distance of the sample from $\cD_{D(u)}$ given acceptance are negligible. These quantities are negligible in $\lambda$, because $p \geq \lambda$.

\emph{Step 1, continued: Adaptive soundness.} Consider any efficient quantum prover with the same advice in both branches of \cref{exp:7}. We apply \cref{thm:9} at the parameter $p$ with $D' = D$ and $B \equiv 1$. The tested masses become $a_u(o) = \Pr[U = u,\ d = 1,\ O = o]$ and $a_u = \sum_o a_u(o)$, and resampling preserves every rejected index and the output $\bot$. Hence, the distance of \cref{def:3} equals
\begin{equation*}
    \frac{1}{2} \sum_{u, o} \left| a_u(o) - a_u\, \cD_{D(u)}(o) \right| \leq 2^{-p} \leq 2^{-\lambda}.
\end{equation*}

\emph{Step 2: A test for each accepted sample.} Fix an arbitrary efficient prover $\prv$ and an efficient output test $\Tout$ with joint quantum advice, for both executions. We stress that, even if the advice depends on $D$, the very same state is used in the run on $D_0$. This is allowed, since the advice does not depend on the setup coins. Moreover, changing the advice could tell the test the branch before any message is exchanged.

For each $o \in \zo^\ell$, we compare $D$ and $D_0$ in \cref{exp:13} with the fixed view test
\begin{equation*}
    B_o(V) = \Tout(V, 1, o).
\end{equation*}
On the event that $d = 1$ and $O = o$, this is exactly the measurement that the output test chooses. The verification involves only the classical message and the key, and so it commutes with this fixed test of the view. In the simulated execution, given the accepted index, the sample is drawn independently of the view. Hence, the difference between the real and the simulated probability of the event that the output test returns $1$, $d = 1$ and $O = o$ is
\begin{equation*}
    \sum_u \left( a_D^{B_o}(u, o) - a_{D_0}^{B_o}(u)\, \cD_{D(u)}(o) \right),
\end{equation*}
where the sum is over the valid indices $u$. Its absolute value is at most the sum of the absolute values over $u$. Now, \cref{eq:compare-accepted} for this \emph{one} test bounds the sum of the absolute discrepancies over all indices and all sample strings by $2 \cdot 2^{-p}$. Restricting to the string $o$, we get a contribution of at most $2^{1-p}$.

\emph{Step 3: One threshold for all strings.} To sum these estimates, we need a single threshold on $\lambda$ beyond which they hold for every output string. With the prover, the output test and the advice fixed, we pick at each parameter a string $o^* \in \zo^\ell$ for which the displayed difference is largest in absolute value. This string is chosen before the setup, and it is the same in both branches. By the non-uniformity convention of \cref{sec:3-2}, the $\ell$ bits of $o^*$ are hard-wired into $\Tout$ together with the verdict $1$. So there is no need to find a maximizer efficiently. The test $B_{o^*}$, the prover and the shared advice obey one polynomial size bound in $p$. Thus, \cref{thm:9} bounds the largest absolute contribution by $2^{1-p}$ for all sufficiently large parameters, and hence it bounds the contribution of every string.

We emphasize that the sum over the strings exists in the proof only. In every comparison of \cref{exp:13}, the test $B_o$ is fixed in advance and applied to the view, whatever the output is. Only the joint probability that the test returns $1$ and $(d, O) = (1, o)$ is counted, because there the output test of \cref{exp:8} makes the same measurement. Probabilities from separate runs are summed, and several tests are never applied to the same register $R$. The simulator returns only $(V, d)$ and never enumerates strings.

\emph{Step 4: Rejection.} Consider the view test $B_\bot(V) = \Tout(V, 0, \bot)$, which we apply to every view, also to one that is accompanied by acceptance. In each execution,
\begin{equation*}
    \Pr\left[ d = 0,\ b_{B_\bot} = 1 \right] = \Pr\left[ b_{B_\bot} = 1 \right] - \Pr\left[ d = 1,\ b_{B_\bot} = 1 \right].
\end{equation*}
The unconditional term must include malformed messages, since they contribute to rejection. We compare the two terms separately.
\begin{itemize}
    \item By \cref{eq:compare-view} for $B_\bot$, the first terms differ by at most $2^{-p}$.
    \item For the second terms, we use the accepted-mass bound of \cref{eq:compare-accepted} for the same test $B_\bot$, summed over every sample string. At each valid index $u$, the target probabilities sum to $1$, and so the simulated contribution is $a_{D_0}^{B_\bot}(u)$. By the triangle inequality and the factor $2$ from the half-sum, the second terms differ by at most $2^{1-p}$.
\end{itemize}
In total, the contributions of rejection differ by at most $2^{1-p} + 2^{-p}$.

\emph{Step 5: The total.} The $2^\ell$ events $\{d = 1,\ O = o\}$ and the event $\{d = 0\}$ partition each execution. Therefore, the distinguishing advantage in \cref{exp:8} is at most
\begin{equation*}
    2^\ell \cdot 2^{1-p} + 2^{1-p} + 2^{-p} = 2^{\ell + 1 - p} + 3 \cdot 2^{-p} \leq 2^{-\lambda},
\end{equation*}
where we used $p = \lambda + \ell + 4$.
\end{proof}

\clearpage
\bibliography{111-THIS-PROJECT/refs}
\clearpage
\appendix
\phantomsection
\addcontentsline{toc}{part}{Appendix}
\part*{Appendix}
\section{Short Lossy Encryption from Learning with Errors}\label{sec:A}
In this section, we construct a short lossy encryption scheme (\cref{def:2}) from the $\LWE$ assumption of \cref{sec:3-4}. For a parameter $h \geq 2$, the dimension of the secret is $k = \lceil h^{2/3} \rceil$.

\begin{theorem}[Short Lossy Encryption]\label{thm:11}
Suppose that the advantage in \cref{exp:5} is bounded by $2^{-k^{\alsec}}$ as in the $\LWE$ assumption of \cref{sec:3-4}. Then \cref{con:6} satisfies \cref{def:2} with a key advantage of at most $2^{-h^{\beta}}$ for any fixed $0 < \beta < (2/3) \cdot \min(1, \alsec)$.
\end{theorem}

Recall the requirements of \cref{def:2}. The parameter $h$ is a cap in bits on the length of a ciphertext. Under a real key, decryption must be correct for every choice of the encryption coins. Under a lossy key, the encryptions of $0$ and of $1$ with fresh coins must be within statistical distance $2^{-h^2}$ in expectation over the key. Finally, real and lossy keys must be hard to distinguish in \cref{exp:4}, and we call the advantage there the \emph{key advantage}. As in \cref{sec:3-2}, the distinguishers are non-uniform quantum circuits of polynomial size. Their advice is counted in the size, is the same in both branches and is independent of the fresh coins.

\paragraph{Main Idea: Subset Sums, Twice.} In the encryption scheme of Regev~\cite{Reg05}, the sender picks a random subset of the public columns, adds them up, and shifts the result by the message. More columns give more subsets, while the length of the ciphertext is unchanged. Now, the lossiness bound that we need requires more than $2h^2$ columns, whereas \cref{exp:5} at this dimension gives only $O(h^{2/3}\log h)$ samples. For this reason, we take subset sums twice.
\begin{itemize}
    \item Each public column is itself a fresh random subset sum of the same matrix of $\LWE$ samples.
    \item The sender takes a second subset sum of the public columns.
\end{itemize}
Both steps use one estimate, which bounds the distance from uniform of a random subset sum of the columns of a matrix, on average over a uniform matrix (\cref{lem:8}).
\begin{itemize}
    \item \emph{Key hiding.} The $\LWE$ assumption turns the sample matrix into a uniform matrix. Conditioned on this matrix, the selectors of the public columns are independent. So the individual distances add before we average over the shared matrix.
    \item \emph{Lossiness.} The matrix of the estimate is the lossy public key itself.
\end{itemize}

\paragraph{The Role of the Ciphertext Length.} We recall why the ciphertexts must be short and why the advantage is stated in terms of $h$. In \cref{con:3}, the address of a query after the first measurement contains an encryption of the outcomes so far. The prefix is padded to $\lseq$ outcome bits and encrypted bit by bit, and the final re-encryption has the smallest parameter $h_0$. Padding each ciphertext to $h_0$ bits gives a block of length $\lseq \cdot h_0$ in the next address. In \cref{sec:9-2}, the parameter $h_0$ is therefore chosen first, large enough for a small key advantage. This fixes the length of the address, and thus the number of addresses in the sum of the query hiding errors. The precision that is needed to hide the instruction then fixes the length of the reply of the prover.

The section is organized as follows. In \cref{sec:A-1}, we give the two key generators, the encryption and the decryption. In \cref{sec:A-2}, we prove correctness for every encryption tape, and we bound the error of sampling the noise with bounded coins. In \cref{sec:A-3}, we prove the subset-sum estimate, and we apply it to the key generator for key hiding and to the sender for lossiness.

\subsection{The Encryption Scheme}\label{sec:A-1}
In this section, we describe the scheme (\cref{con:6}) and fix its parameters.

\paragraph{Parameters.} Let $k = \lceil h^{2/3} \rceil$, and let $q = 2^{\ell_q}$ with $\ell_q = \lceil 10\log_2 k \rceil$, as in \cref{exp:5}. At $h = 1$, we use the parameters for $h = 2$, so that the decoding centers $0$ and $q/2$ are distinct, and we give guarantees only for sufficiently large $h$. The scheme has the following dimensions.
\begin{itemize}
    \item Each public column lies in $\Z_q^{k+1}$, and there are $\Nkey = k^4$ columns.
    \item A ciphertext is a shifted sum of columns. So it consists of $k + 1$ residues, that is, of $(k + 1)\,\ell_q$ bits, whatever the number of columns is.
    \item The binary selector $\renc$ of the sender has one bit per column.
\end{itemize}
Since $\Nkey \geq h^{8/3}$ and $(k + 1)\,\ell_q = O(h^{2/3}\log h) = o(h)$, for all sufficiently large $h$ we have
\begin{equation*}
    (k + 1)\,\ell_q \leq h \qquad \text{and} \qquad \Nkey - (k + 1)\,\ell_q \geq 2h^2.
\end{equation*}
The first inequality is the cap on the ciphertext length. The second is what \cref{lem:8} needs with $\dcol = \Nkey$ for the sum of the sender, since then $\sqrt{q^{k+1}\, 2^{-\Nkey}} = 2^{((k+1)\ell_q - \Nkey)/2} \leq 2^{-h^2}$. A real key needs the same number of columns, but only $\mlwe = (2k + 1)\,\ell_q + 4k + 1$ samples are available. Hence, each column uses a separate random subset of the samples.

\paragraph{Sampling the Errors.} In order to obtain correctness for every selector, each integer error $z$ is restricted to $[-k^4, k^4]$ before it is reduced modulo $q$. We approximate the renormalized law by a law $\chihat$ that can be sampled with bounded coins, as follows.
\begin{enumerate}
    \item There are $T = 2k^4 + 1$ retained integers. Each weight $\exp(-\pi z^2/k^4)$ is approximated by a rational number up to an absolute error of $2^{-2k}/(16T)$ and clipped to $[0, 1]$, where the weight at zero is kept exactly $1$.
    \item For each retained $z$, the threshold of $z$ is the sum of the weights through $z$ divided by the total, rounded down to the grid of step $2^{-2k}$. The thresholds lie in $[0, 1]$, are non-decreasing and end at $1$.
    \item To sample, we draw a uniform integer $\omega \in \{0, \dots, 2^{2k} - 1\}$ and output the least $z$ whose threshold exceeds $\omega \cdot 2^{-2k}$. Finally, the output is reduced modulo $q$.
\end{enumerate}
Thus, each integer receives a mass that equals its threshold minus the preceding one, where the first preceding threshold is $0$.

\paragraph{Generating the Columns.} Let $\Alwe$ be the matrix of sample rows, $\slwe$ the secret and $\elwe$ the error vector, which is drawn from the rounded law. The augmented samples, each consisting of a row and its inner product with the secret plus the error, are the columns of a matrix $\Bkey$. Right multiplication by a binary matrix $\Rkey$ takes one subset sum per column of $\Rkey$. The real generator returns a public encryption key and a secret decryption key, whereas the lossy generator returns only a public key. Both receive the cap $h$ in unary.

\begin{constructionbox}{Generating a real key}{con:6}{\gen(1^h)}
\begin{boxsteps}
    \item Sample $\Alwe \samp \Z_q^{\mlwe \times k}$ and $\slwe \samp \Z_q^{k}$ independently, and independently draw $\elwe \samp \chihat^{\mlwe}$.
    \item Set $\Bkey = \left( \Alwe \mid \Alwe \slwe + \elwe \right)^\tp$.
    \item Draw an independent uniform binary matrix $\Rkey$ of size $\mlwe \times \Nkey$.
    \item \kw{Return} $(\ek, \dk) = (\Bkey \Rkey,\ \slwe)$.
\end{boxsteps}
\end{constructionbox}

\begin{continuationbox}{con:6}{Generating a lossy key}{\LossyGen(1^h)}
\begin{boxsteps}
    \item Draw $\Nkey$ independent uniform columns in $\Z_q^{k+1}$.
    \item \kw{Return} the matrix $\ek$ with these columns.
\end{boxsteps}
\end{continuationbox}

\begin{continuationbox}{con:6}{Encrypting one bit}{\enc_{\ek}(b)}
\begin{boxsteps}
    \item Draw a uniform selector $\renc \samp \zo^{\Nkey}$.
    \item \kw{Return} $\ek \cdot \renc + b\,(q/2)\, \mathbf{e}_{k+1} \bmod q$, where $\mathbf{e}_{k+1}$ is the last unit vector.
\end{boxsteps}
\end{continuationbox}

\begin{continuationbox}{con:6}{Recovering the bit}{\dec_{\slwe}(\act, \tct)}
\begin{boxsteps}
    \item For a ciphertext with first $k$ entries $\act$ and last entry $\tct$, compute $\tct - \slwe^\tp\, \act \bmod q$.
    \item \kw{Return} the bit $b$ whose center $b\,q/2$ is nearer in circular distance, with ties in favor of $0$.
\end{boxsteps}
\end{continuationbox}

We note three points about \cref{con:6}.
\begin{itemize}
    \item Conditioned on $\Bkey$, the independent columns of $\Rkey$ give $\Nkey$ independent draws from one distribution of subset sums.
    \item Decryption is correct whenever the residual $\tct - \slwe^\tp\,\act$ stays within a circular distance strictly less than $q/4$ of $b\,q/2$.
    \item The matrices have polynomially many entries of polynomial bit length. For efficiency, only the sampling of the errors needs an argument, which we give in \cref{sec:A-2}.
\end{itemize}

\subsection{Proof of Correctness}\label{sec:A-2}
In this section, we prove that decryption is correct on every encryption tape. We also bound the distance between the rounded error law $\chihat$ and the error law $\chi$ of \cref{exp:5}.

\paragraph{Why Every Tape.} In \cref{con:3}, the next address is rebuilt by the verifier from the submission, and the encryption tape of every update is a deterministic function of its input. With correctness only on average over fresh coins, a submitted path could exist on which decryption does not return the prefix.

\paragraph{Worst-Case Displacement.} Under a real key, we have $\act = \Alwe^\tp \Rkey\, \renc$ and
\begin{equation*}
    \tct - \slwe^\tp\, \act \equiv b\,q/2 + \elwe^\tp \Rkey\, \renc \pmod q.
\end{equation*}
Since both selectors are binary, for every supported real key and \emph{any} selector $\renc$,
\begin{equation*}
    \left| \elwe^\tp \Rkey\, \renc \right| \leq \mlwe \cdot \Nkey \cdot k^4 = O(k^9 \log k) < q/4
\end{equation*}
for all sufficiently large $k$, because $q \geq k^{10}$. Hence, decryption is correct for every encryption tape.

\paragraph{Sampling with Bounded Coins.} We now bound the distance between $\chihat$ and $\chi$, in five steps.
\begin{enumerate}
    \item \emph{Truncation.} Beyond $k^4$, the ratio of consecutive weights is at most $e^{-2\pi}$, and the weight at zero is $1$. A geometric series on each side shows that the discarded probability is at most $2e^{-\pi k^4}/(1 - e^{-2\pi})$.
    \item \emph{Approximate weights.} On the retained interval, the exact cumulative probabilities and the approximate ones are both of the form of a partial sum divided by the total. The errors of at most $2^{-2k}/(16T)$ per weight change each sum by at most $2^{-2k}/16$. The totals are at least $1$, and the partial sums are at most the totals. Thus, changing the numerator and then the denominator changes each ratio by at most $2 \cdot 2^{-2k}/16$.
    \item \emph{Rounding.} Rounding down adds at most $2^{-2k}$, so each rounded threshold is within $2 \cdot 2^{-2k}$ of the exact cumulative probability. The mass at a retained integer is a difference of consecutive cumulative probabilities, and hence its error is at most $4 \cdot 2^{-2k}$. Taking half the sum over the $T$ integers, the statistical distance is at most $2T \cdot 2^{-2k}$.
    \item \emph{The error vector.} Together with the discarded probability, the distance is $2^{-\Omega(k)}$ for one integer, and the reduction modulo $q$ does not increase it. Replacing the $\mlwe = O(k \log k)$ independent coordinates one at a time gives a distance of $\mlwe \cdot 2^{-\Omega(k)} = 2^{-\Omega(k)}$ for the full error vector.
    \item \emph{Running time.} Each of the $T$ exponential weights is computed by a Taylor expansion whose order is a large constant multiple of $k^4 + k + \log T$, which suffices because the arguments have magnitude at most $\pi k^4$ and the remainder is bounded through the factorial. Rational approximations of $\pi$ with polynomially many guard bits suffice, since the derivative of the exponential is at most $1$ on negative arguments. The sums and the comparisons with the thresholds involve polynomially many bits. Hence, the sampler runs in polynomial time.
\end{enumerate}

\subsection{Key Hiding and Lossiness}\label{sec:A-3}
In this section, we prove the subset-sum estimate (\cref{lem:8}), and we complete the proof of \cref{thm:11}.

\paragraph{The Subset-Sum Estimate.} Both key hiding and lossiness compare, conditioned on a uniform matrix, the sum of a uniformly random subset of its columns with a uniform vector. We let $\dcol$ be the number of columns, which is the length of the binary selector. For key hiding, $\dcol = \mlwe$, and for lossiness, $\dcol = \Nkey$.

\begin{lemma}[Random Subset Sum]\label{lem:8}
For the modulus $q$ and the dimension $k$ of \cref{sec:A-1} and any positive integer $\dcol$, let $\Uhash$ be uniform in $\Z_q^{(k+1) \times \dcol}$ and let $\vhash$ be independently uniform in $\zo^{\dcol}$. If $\cU$ denotes the uniform distribution on $\Z_q^{k+1}$, then
\begin{equation*}
    \E_{\Uhash}\ \SD\left( \cL(\Uhash \vhash \mid \Uhash),\ \cU \right) \leq \frac{1}{2} \sqrt{q^{k+1}\, 2^{-\dcol}},
\end{equation*}
where $\cL$ denotes the conditional law.
\end{lemma}
\begin{proof}
Write $U = \Uhash$, let $p_U$ be the conditional law of the subset sum given $U$, and let $M = q^{k+1}$. We first compute the probability that two independent selectors give equal sums, on average over the matrix. This probability is
\begin{equation*}
    \E_U \sum_v p_U(v)^2 = 2^{-\dcol} + \left( 1 - 2^{-\dcol} \right) \frac{1}{M}.
\end{equation*}
Indeed, the two selectors coincide with probability $2^{-\dcol}$. Otherwise, their difference has a coordinate $\pm 1$, and the corresponding uniform column makes the difference of the sums uniform, even after all other columns are fixed. This is valid for the composite modulus $q$, because both signs are units. Next, we have $\|p_U - \cU\|_2^2 = \sum_v p_U(v)^2 - 1/M$, whose expectation is at most $2^{-\dcol}$. Finally, by the Cauchy--Schwarz inequality over the $M$ outputs and then over the matrix, we obtain
\begin{equation*}
    \E_U\, \SD(p_U, \cU) \leq \frac{1}{2}\sqrt{M} \cdot \E_U \|p_U - \cU\|_2 \leq \frac{1}{2}\sqrt{M \cdot \E_U \|p_U - \cU\|_2^2} \leq \frac{1}{2}\sqrt{q^{k+1}\, 2^{-\dcol}},
\end{equation*}
which proves the lemma.
\end{proof}

\paragraph{Completing the Proof.} We now prove the theorem.

\begin{proof}[Proof of \cref{thm:11}]
The length bound was shown in \cref{sec:A-1} and correctness in \cref{sec:A-2}. It remains to prove key hiding and lossiness.

\emph{Key hiding.} Fix a polynomial bound in $h$ and a distinguisher for \cref{exp:4} within it, with advice included. We pass from a real key to a lossy key in three steps.
\begin{enumerate}
    \item \emph{The error law.} We replace the rounded errors by the original law $\chi$, which costs at most $2^{-\Omega(k)}$ by \cref{sec:A-2}.
    \item \emph{The sample matrix.} We reduce to \cref{exp:5}. Given the challenge $(\Alwe, \vlwe{b})$, the test forms $(\Alwe \mid \vlwe{b})^\tp$, multiplies it by an independent $\Rkey$ that is sampled as in \cref{con:6}, and gives the product to the key distinguisher. The noisy branch is the key after the replacement of the errors, and the uniform branch is the key in which $\Bkey$ is replaced by a uniform matrix. Since $h$ is polynomially bounded in $k$, the test has size polynomial in $k$. Its advice is common to both branches and independent of the coins of the challenge and of the selector. Hence, this step costs at most $2^{-k^{\alsec}}$.
    \item \emph{The columns.} With $\Bkey$ uniform and fixed, we replace the public columns one by one with independent uniform vectors of $\Z_q^{k+1}$. Conditioned on $\Bkey$, every other column has its own independent selector. So adjoining those columns does not change the distance for the column that is replaced. We sum the conditional distances and average over $\Bkey$, where \cref{lem:8} with $\dcol = \mlwe$ bounds each of them.
\end{enumerate}
For the third step, we obtain
\begin{equation*}
    \frac{k^4}{2}\sqrt{q^{k+1}\, 2^{-\mlwe}} = \frac{k^4}{2} \cdot 2^{-(k\ell_q + 4k + 1)/2} = 2^{-\Omega(k)}.
\end{equation*}
After the last replacement, we have exactly the distribution of the lossy key. Thus, the total advantage is at most $2^{-k^{\alsec}} + 2^{-\Omega(k)}$. Since $k \geq h^{2/3}$, this is at most $2^{-h^\beta}$ for any fixed $0 < \beta < (2/3)\min(1, \alsec)$ and all sufficiently large $h$.

\emph{Lossiness.} Under a lossy key, $\ek$ is uniform and $\renc$ is independently uniform, and so \cref{lem:8} applies with $\dcol = \Nkey$. A shift by a fixed vector preserves uniformity. Hence, by the triangle inequality through the uniform distribution, the mean distance between the two laws of the ciphertext is at most
\begin{equation*}
    \sqrt{q^{k+1}\, 2^{-\Nkey}} = 2^{((k+1)\ell_q - k^4)/2} \leq 2^{-h^2},
\end{equation*}
where we used that $h^2 \leq k^3$ and that $k^4 - (k + 1)\,\ell_q \geq 2k^3$ eventually.
\end{proof}

\fi

\ifconference

\fi

\ifeprint
\vspace{-0.5em}
\begingroup
\setlength{\fboxsep}{6pt}%
\setlength{\fboxrule}{0.45pt}%
\noindent\makebox[\linewidth][c]{%
  \fcolorbox{black!42}{black!3}{%
    \parbox{\dimexpr\linewidth-4em-2\fboxsep-2\fboxrule\relax}{%
      \centering\small\textbf{Work-in-progress draft}\par
      The results were obtained through extended interaction with ChatGPT 6.2 and 6.3 Astra.\par
      ChatGPT and Claude were also used for drafting the text.}}}%
\par\endgroup

\begin{abstract}
  In classical verification of quantum sampling, an untrusted quantum prover convinces a classical verifier that a string is a sample from the output distribution of a quantum circuit. Chung, Lee, Lin and Wu (Eurocrypt'22) gave an interactive protocol with inverse polynomial computational error. The concurrent and independent works of Chung, Cojocaru, Lee, Lin and Malavolta (2026) and of Kalai, Khurana and Raizes (2026) gave interactive protocols with negligible computational error for a prescribed sampler. In the non-interactive setting, where the prover sends a single classical proof, the protocol of Cakan (2026) has inverse polynomial statistical error.

  In this work, we construct non-interactive classical verification protocols for quantum sampling ($\SampBQP$) in the plain model with negligible statistical error. We assume subexponentially secure two-round oblivious state preparation, short lossy encryption, and indistinguishability obfuscation for classical circuits.
  \begin{itemize}
    \item \emph{Verification.} The verifier publishes a key. The prover then chooses the circuit and sends one classical proof, and the verifier either rejects or outputs a sample. Our protocol satisfies adaptive soundness. That is, if every accepted output is replaced by a fresh sample of the circuit, the joint distribution of the chosen circuit, the verdict and the output changes only by a negligible statistical distance.
    \item \emph{Privacy.} We extend our protocol to the setting in which the prover chooses an index into a collection of circuits that the verifier keeps private. The collection stays computationally hidden, even though the prover learns the verdict and the accepted sample.
  \end{itemize}
  Oblivious state preparation and short lossy encryption both follow from the subexponential hardness of learning with errors with a polynomial modulus. Thus, our protocols can be instantiated from this assumption together with indistinguishability obfuscation.

  As our main technical tool, we show how to hide a sequence of adaptive quantum measurements inside the public key. As a result, the register that is checked is the same register that gives the sample.

  \ifproceedings
  \keywords{Quantum cryptography \and Classical verification of quantum computation \and Quantum sampling.}
  \fi
\end{abstract}
\ifeprint
\vfill\par\textbf{Keywords:} Quantum cryptography, classical verification of quantum computation, quantum sampling.
\fi

\clearpage
\tableofcontents
\clearpage

\fi

\bibliographystyle{alpha}
\end{document}